\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage[margin=25mm]{geometry}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\usepackage{xcolor}
\usepackage{microtype}
\newcommand{\stepmarker}[1]{\hss\llap{#1}}
\newcommand{\compactspacing}{%
  \setlength{\labelwidth}{\dimexpr\leftmargin-\labelsep\relax}%
  \let\makelabel\stepmarker
  \setlength{\itemsep}{0pt}\setlength{\parsep}{0pt}%
  \setlength{\topsep}{0pt}\setlength{\partopsep}{0pt}}
\newenvironment{steps}[1]
  {\begin{list}{\textup{(#1)}}{\usecounter{enumi}\compactspacing}}
  {\end{list}}
\newenvironment{points}
  {\begin{list}{\labelitemi}{\compactspacing}}
  {\end{list}}
\newenvironment{overview}
  {\begin{list}{\textup{(\alph{enumi})}}{\usecounter{enumi}%
    \settowidth{\labelwidth}{\textup{(m)}}%
    \setlength{\leftmargin}{\dimexpr\labelwidth+\labelsep\relax}%
    \let\makelabel\stepmarker\setlength{\itemsep}{3pt}}}
  {\end{list}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\RR}{\mathbb R}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\NN}{\mathbb N}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ee}{\mathrm e}
\newcommand{\dd}{\,\mathrm d}
\DeclareMathOperator{\supp}{supp}

\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\adj}{adj}
\DeclareMathOperator{\act}{act}
\DeclareMathOperator{\Rot}{Rot}
\newcommand{\fq}{\mathfrak q}
\newcommand{\fc}{\mathfrak c}
\newcommand{\Uu}{\mathcal U}
\newcommand{\bZ}{\mathbf Z}

\newcommand{\ww}{\mathsf w}
\newcommand{\vr}{\varrho}

\newcommand{\ve}{\varepsilon}
\newcommand{\iin}{\mathrm{in}}
\newcommand{\oout}{\mathrm{out}}
\newcommand{\inn}{\mathrm{int}}
\newcommand{\ext}{\mathrm{ext}}

\newcommand{\Up}{\Upsilon}
\newcommand{\dm}{\varsigma}
\newcommand{\vk}{\varkappa}
\newcommand{\cT}{\mathfrak e}
\DeclareMathOperator{\loss}{loss}
\hypersetup{
 pdftitle={Spectral weights and damping in the Kirchhoff equation},
 pdfauthor={Jianuo Xu},
 pdfsubject={Global solvability and finite-time blow-up for the Kirchhoff equation}
}
\title{Spectral weights and damping\\
in the Kirchhoff equation}
\author{Jianuo Xu}
\date{26 December 2026}
\begin{document}
\maketitle

\begin{abstract}
We characterize the nondecreasing weights $\varphi\ge0$ for which
all weighted initial data give global solutions on the Dirichlet
string with Kirchhoff law $m(s)=1+s$ and damping $2\gamma(A^{1/2})u'$.
Assume $\gamma\ge0$ is nondecreasing
and $\lambda^\theta/(1+\gamma(\lambda))$ is nondecreasing for
$\lambda\ge1$ and some $\theta<1$. The criterion is the divergence of
\[
 \int_1^\infty (1+\gamma(\lambda))(\varphi(\lambda)+\gamma(\lambda))
              \lambda^{-2}\dd\lambda .
\]
Divergence gives a unique global spectral solution for every
nonnegative self-adjoint operator $A$ and every locally Lipschitz
Kirchhoff law bounded below by a positive constant. For some $r>0$ we require
the squared initial displacement and velocity to be integrable at high
frequencies $\lambda$ of $A^{1/2}$ with weights $\lambda^3\ee^{r\varphi(\lambda)}$ and
$\lambda\ee^{r\varphi(\lambda)}$, respectively.
When the integral is finite, we construct a smooth real string solution
with squared wave speed $1+\int_0^\pi u_x^2\dd x$. Both initial
Fourier sequences are square summable with weight
$n^q\ee^{\Theta\varphi(n)}$ for every $\Theta,q>0$. All higher energy
norms tend to infinity at the same finite time, and the solution has no
strong energy trace. The construction tracks the dissipation during
successive transfers to higher frequencies. Both the lifetime and the
total dissipation can be arbitrarily small.

At zero damping we obtain a converse to the known quasi-analytic
existence theorem and a dichotomy for odd periodic Denjoy--Carleman
classes. For each positive constant friction coefficient, there are
smooth string data admitting no global strong solution. For $\gamma(\lambda)=\delta\lambda^{2\sigma}$,
$\delta>0$, $0\le\sigma\le1/2$, the transition for spectrally smooth data occurs at $\sigma=1/4$.
Below this threshold the critical Gevrey order $1/(1-2\sigma)$ gives
global existence, while a single blow-up pair belongs to every
larger Gevrey order.
For the law $m(s)=1+s$ the counterexamples extend to real Hilbert spaces
where the spectrum of $A^{1/2}$ is relatively dense at high frequencies,
including purely continuous spectra. Applications cover nonempty open
subsets of Euclidean space and smooth Riemannian manifolds without
boundary in positive finite dimension.
\end{abstract}

\vfill
\noindent\begin{minipage}{\linewidth}
\footnotesize
\textcopyright\ 2026 Jianuo Xu.
Original material is licensed under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.
Adaptations of the author's earlier work \cite{X,Xv2,X2} are
identified in the text. Third-party material retains its attribution.
\end{minipage}

\clearpage
\tableofcontents
\clearpage
\section{Results and proof strategy}\label{sec:intro}\label{sec:results}

\subsection{The equation and the integral test}
In Kirchhoff's model the tension of the entire string responds to its
elongation \cite[Lecture~XXIX, \S7, (23)]{K}. The total energy bounds
the wave speed but allows energy to move to high frequencies.
We ask how the decay of the initial Fourier coefficients and the
damping at those frequencies jointly constrain this transfer.
We first give the integral criterion. We then identify its consequences
for power damping, constant friction and quasi-analyticity.

Let $A$ be a nonnegative self-adjoint operator on a Hilbert space $H$.
We consider the unforced equation
\begin{equation}\label{eq:main}
 u''+2\gamma(A^{1/2})u'+m\bigl(\norm{A^{1/2}u}^2\bigr)Au=0,\qquad
 (u(0),u'(0))=(u_0,u_1).
\end{equation}
Here $m:[0,\infty)\to[\mu_0,\infty)$ is locally Lipschitz,
$\mu_0>0$ and $\gamma:[0,\infty)\to[0,\infty)$ is Borel.
The frequency $\lambda$ is the spectral variable of $A^{1/2}$.
Write $\mathsf E$ for its projection-valued measure and
$\mu_z(B)=\norm{\mathsf E(B)z}^2$. All power domains carry graph
norms. By a solution we mean a spectral solution in the sense of
Section~\ref{sec:global}. In particular, with
$\mathcal D=D(A^{3/4})\times D(A^{1/4})$, the pair $(u,u')$ is
continuous into $\mathcal D$ and satisfies the modal equations,
including the displacement equation at frequency zero.
At $t=0$ derivatives are taken from the right.

For the \emph{classical string}, $m(s)=1+s$ and $A=-\partial_{xx}$
is the Dirichlet Laplacian in real $L^2(0,\pi)$.
The basis $e_n(x)=\sqrt{2/\pi}\sin(nx)$ gives the frequencies $n\ge1$
and coefficients $\hat f(n)=\int_0^\pi f(x)e_n(x)\dd x$.
With $\gamma=0$ the problem is
\begin{equation}\label{eq:string}
 \begin{aligned}
 u_{tt}-\Bigl(1+\int_0^\pi u_x(t,x)^2\dd x\Bigr)u_{xx}&=0,
 & u(t,0)=u(t,\pi)&=0,\\
 u(0,x)&=u_0(x),&u_t(0,x)&=u_1(x).
 \end{aligned}
\end{equation}
The doubled energy $\norm{u'}^2+\norm{A^{1/2}u}^2+
\frac12\norm{A^{1/2}u}^4$ is conserved for \eqref{eq:string}
and nonincreasing with damping.
In this paper \emph{blow-up} means that at some $0<T<\infty$ we have
\begin{equation}\label{eq:blow}
 \lim_{t\uparrow T}\bigl(\norm{A^{1/2+q}u(t)}^2
       +\norm{A^q u'(t)}^2\bigr)=+\infty
 \qquad\text{for every }q>0 .
\end{equation}
We ask separately whether $(u,u')$ has a strong limit in the
energy space $D(A^{1/2})\times H$.

Throughout, $\varphi:[1,\infty)\to[0,\infty)$ is nondecreasing.
We allow bounded weights, flat intervals and jumps of arbitrary size.
Set
\begin{equation}\label{eq:dini}
 \mathcal I=\int_1^\infty
 \frac{(1+\gamma(\lambda))(\varphi(\lambda)+\gamma(\lambda))}
      {\lambda^2}\dd\lambda,\qquad
 J(\varphi)=\int_1^\infty\frac{\varphi(\lambda)}{\lambda^2}\dd\lambda .
\end{equation}
Both integrals take values in $[0,\infty]$.

\begin{theorem}[Integral criterion]\label{thm:dich}
Suppose that $\gamma$ is nondecreasing on $[0,\infty)$ and that
$\lambda^\theta/(1+\gamma(\lambda))$ is nondecreasing on
$[1,\infty)$ for some $\theta<1$.
\begin{steps}{\alph{enumi}}
\item If $\mathcal I=\infty$, then for every $A$ and $m$ as above,
all data $(u_0,u_1)\in\mathcal D$ satisfying
\begin{equation}\label{d-eq:classa}
 \int_{[1,\infty)}\ee^{r\varphi(\lambda)}
 \bigl(\lambda^3\dd\mu_{u_0}(\lambda)+\lambda\dd\mu_{u_1}(\lambda)\bigr)
 <\infty
 \qquad\text{for some }r>0
\end{equation}
give a unique global solution of \eqref{eq:main}.
\item If $\mathcal I<\infty$, the classical string with this $\gamma$
admits, for some $0<T<\infty$, a real solution
$u\in C^\infty([0,T)\times[0,\pi])$ whose initial pair satisfies
\begin{equation}\label{eq:data}
 \sum_{n\ge1}\ee^{\Theta\varphi(n)}\,n^q
   \bigl(\abs{\hat u_0(n)}^2+\abs{\hat u_1(n)}^2\bigr)<\infty
 \qquad\text{for all }\Theta,q>0 .
\end{equation}
This solution satisfies \eqref{eq:blow}, and $(u,u')$ has no strong
limit in the energy space as $t\uparrow T$.
Given any $\tau,\eta>0$, we may require $T<\tau$ and a total
decrease of the doubled energy less than $\eta$.
\end{steps}
\end{theorem}

The ratio hypothesis says that $1+\gamma(b\lambda)\le
b^\theta(1+\gamma(\lambda))$ for $b,\lambda\ge1$.
It implies continuity of $\gamma$ on $[1,\infty)$.
Theorem~\ref{thm:global} in Section~\ref{sec:global} gives a more
general sufficient condition for part~(a) using a lower bound on the
damping. Part~(b) gives \emph{one} pair, time and solution for
all the exponents in \eqref{eq:data} and \eqref{eq:blow}.
By local uniqueness (Lemma~\ref{lem:local}) this rules out a
global spectral solution with the same data. We make no claim about
continuation in a weaker class.

\subsection{The undamped string}
For $\gamma=0$ we have $\mathcal I=J(\varphi)$. It is useful to
spell out the two assertions in Fourier coordinates.

\begin{theorem}\label{thm:main}
For the Dirichlet problem \eqref{eq:string} the assertions are as follows.
\begin{steps}{\alph{enumi}}
\item \textup{(Known global direction.)}
If $J(\varphi)=\infty$, all real initial pairs in $L^2(0,\pi)^2$ with
\begin{equation}\label{eq:classa}
 \sum_{n\ge1}\ee^{r\varphi(n)}\,n
   \bigl(n^2\abs{\hat u_0(n)}^2+\abs{\hat u_1(n)}^2\bigr)<\infty
 \qquad\text{for some }r>0
\end{equation}
give global solutions in
$C^0([0,\infty);D(A^{3/4}))\cap C^1([0,\infty);D(A^{1/4}))$.
The equation holds in the dual of $D(A^{1/4})$ with pivot $L^2$.
\item \textup{(Converse.)}
If $J(\varphi)<\infty$, a single real pair satisfying
\eqref{eq:data} gives a real solution
$u\in C^\infty([0,T)\times[0,\pi])$ for some $0<T<\infty$
with the blow-up property \eqref{eq:blow}.
The pair $(u,u_t)$ has no strong limit in $D(A^{1/2})\times L^2$
as $t\uparrow T$.
\end{steps}
\end{theorem}

\paragraph{The global direction.}
Bernstein treated string data with analytic odd periodic extensions
\cite{Bernstein}.
Poho\v{z}aev studied an abstract problem and Dirichlet problems
\cite{Pohozaev}, and Nishihara obtained global existence beyond
analyticity \cite[Theorem~3, (46) and Remark~3]{N}.
Part~(a) follows from Ghisi and Gobbino
\cite[Theorem~2.1 and its proof]{GG}.
For the order of the time regularities see also
\cite[Definition~2.4 and Theorem~B(1)]{GGagain}.
Their squared norm at index $\alpha$ has the polynomial factor
$n^{4\alpha}$, which gives precisely \eqref{eq:classa} at indices
$3/4$ and $1/4$.

We give the weight reduction, including $\varphi(1)=0$.
Extend $\varphi$ by zero to the left of $1$, calling the extension $b$.
Take $\rho\in C_c^\infty(0,1)$ nonnegative with integral one and set
\[
 g(x)=\frac{x}{1+x}+\int_0^1\rho(s)b(x-s)\dd s\qquad (x\ge0).
\]
The convolution is smooth and nondecreasing since $b$ is locally
bounded and nondecreasing. Thus $g(0)=0$ and $g$ is strictly increasing.
For $x\ge1$ we have $g(x)\le1+\varphi(x)$, while for $x\ge2$ we have
$g(x)\ge\varphi(x/2)$. It follows that
\[
 J(g)\ge\tfrac12 J(\varphi),\qquad
 \ee^{rg(n)}\le\ee^r\ee^{r\varphi(n)}.
\]
Apply the cited theorem with $g$ and the same radius $r$, using the
smooth law $m(s)=1+s\ge1$.

The stronger requirement with $n^3$ on \emph{both} components
can exclude data even if one allows a smaller radius. For instance,
let $N_1=2$, $N_{j+1}=\lceil\ee^{N_j}\rceil$ and take $\varphi=\log N_1$
on $[1,N_1]$ and $\varphi=\log N_{j+1}$ on $(N_j,N_{j+1}]$.
Each of the latter intervals contributes at least $1-N_j/N_{j+1}$
to $J(\varphi)$, so $J(\varphi)=\infty$.
Set $u_0=0$ and take the only nonzero velocity coefficients to be
$\hat u_1(N_j)=N_j^{-3/2}$. Then \eqref{eq:classa} at $r=1$
is $\sum_j N_j^{-1}<\infty$, whereas the stronger sum contains
$N_j^r$ for each $j$ and every $r>0$.

For $p\in\RR$ take $\varphi(x)=x/(\log x\,(\log\log x)^p)$
for $x\ge b_p=\exp(\exp(\max\{1,p\}))$ and extend it by a constant
below $b_p$. On the tail its logarithmic derivative with respect to
$\log x$ is $1-(1+p/\log\log x)/\log x\ge 1-2/\ee>0$.
With $y=\log\log x$ the tail integral is
$\int_{\max\{1,p\}}^\infty y^{-p}\dd y$.
Thus $p\le1$ gives global existence for all data in \eqref{eq:classa},
while each $p>1$ gives a blow-up example satisfying \eqref{eq:data}.

\subsection{Power damping and constant friction}
Write $D(A^\infty)=\bigcap_{q\ge0}D(A^q)$. We call a pair of data
\emph{spectrally smooth} if both components belong to $D(A^\infty)$.
For $\delta>0$ set $\gamma(\lambda)=\delta\lambda^{2\sigma}$, with
$\gamma\equiv\delta$ for $\sigma=0$. Thus the damping term in
\eqref{eq:main} is $2\delta A^\sigma u'$.

\begin{corollary}[Power threshold]\label{cor:thr}
For $0\le\sigma\le1/2$ the classical string with this damping has
global solutions for all spectrally smooth data if and only if
$\sigma\ge1/4$. For $1/4\le\sigma\le1/2$ there is a unique global
solution of \eqref{eq:main} for every $A$ and $m$ as above and all
data in $\mathcal D$.
\end{corollary}

The endpoint $\sigma=1/2$ lies outside the ratio hypothesis of
Theorem~\ref{thm:dich}. The lower bound $\gamma(\lambda)\ge
\delta\sqrt{\lambda}$ for $\lambda\ge1$ suffices in
Theorem~\ref{thm:global}. When $A\ge I$, Corollary~\ref{cor:decay}
also addresses decay at each frequency.

For $s\ge1$ put $G^s=\bigcup_{r>0}D(\ee^{rA^{1/(2s)}})$.
On the string this is precisely the requirement
$\sum_{n\ge1}\ee^{2rn^{1/s}}\abs{\hat f(n)}^2<\infty$ for some $r>0$,
or Gevrey regularity of order $s$ of the odd $2\pi$-periodic extension
\cite[\S8, (8.7)]{X2}. For $0\le\sigma<1/4$ write
$s_c=s_c(\sigma)=1/(1-2\sigma)$.

\begin{corollary}[Gevrey threshold]\label{cor:gevrey}
Let $\delta>0$ and $0\le\sigma<1/4$. Then
$\mathcal I=\infty$ if and only if
$\int_1^\infty\varphi(\lambda)\lambda^{2\sigma-2}\dd\lambda=\infty$.
For every $A$ and $m$ as above all data in $G^{s_c}\times G^{s_c}$
give global solutions of \eqref{eq:main}. For the classical string
one real pair, both components in
$\bigcap_{s>s_c}\bigcap_{r>0}D(\ee^{rA^{1/(2s)}})$,
gives a smooth solution satisfying \eqref{eq:blow} with no strong
limit of $(u,u')$ in the energy space.
\end{corollary}

\paragraph{Constant friction.}
Ghisi and Gobbino \cite[\S7, Open problem~1]{GGs} ask whether
$\varepsilon u''+u'+m(\norm{A^{1/2}u}^2)Au=0$ has a global solution
for every $\varepsilon>0$. They assume a separable real Hilbert
space, $m\in C^\infty$ with $m\ge1$ and spectrally smooth data.
The question does not specify a separate solution class. We use
the one in \cite[Theorem~5.1, (4.3)]{GGs}, namely
\begin{equation}\label{d-eq:friction}
 C^2([0,\infty);H)\cap C^1([0,\infty);D(A^{1/2}))
    \cap C^0([0,\infty);D(A)).
\end{equation}
For each fixed pair of these data that theorem gives a unique global
solution in this class for all sufficiently small $\varepsilon>0$.

\begin{corollary}[Constant friction]\label{cor:open}
For each $\varepsilon>0$ there is a real pair, depending on
$\varepsilon$, with both components in
$\bigcap_{s>1}\bigcap_{r>0}D(\ee^{rA^{1/(2s)}})$, for which
\[
 \varepsilon u''+u'+(1+\norm{A^{1/2}u}^2)Au=0,\qquad
 A=-\partial_{xx}\quad\text{on }(0,\pi)
\]
with Dirichlet conditions has a smooth solution satisfying
\eqref{eq:blow}. The pair $(u,u')$ has no strong limit in the
energy space. There is no global solution in \eqref{d-eq:friction}
for these data.
\end{corollary}

Section~\ref{sec:powers} derives these three corollaries and considers
two logarithmic examples. With appropriate low-frequency extensions,
$\gamma(\lambda)=\sqrt\lambda/(1+\log\lambda)^p$ and $\varphi=0$
give divergence precisely for $p\le1/2$. For the powers in
Corollary~\ref{cor:gevrey}, the weight
$\lambda^{1-2\sigma}/(b+\log\lambda)^p$ with $b=\max\{4,2p\}$
gives divergence precisely for $p\le1$.

\subsection{Undamped Gevrey and Denjoy--Carleman classes}
Return to \eqref{eq:string}. For $s=1$ a decrease of radius absorbs
the powers of $n$ in \eqref{eq:classa} with $\varphi(\lambda)=\lambda$,
so analytic data in the above sense give global solutions.

\begin{corollary}[Known Gevrey cases {\cite[Theorem~1]{X2}}]\label{cor:G}
\textup{(G1)} For every $s>1$ there are data in $G^s\times G^s$
whose smooth solution satisfies \eqref{eq:blow} at a finite positive time.
\textup{(G2)} A single pair in $\bigcap_{s>1}(G^s\times G^s)$
has this property.
\end{corollary}

In fact one pair works for every $s>1$ at every radius $r>0$
\cite[(1.4)]{X2}. We include these cases as checks on the argument.

For Denjoy--Carleman classes fix $M_0=1$, $M_k>0$ with
$M_k^2\le M_{k-1}M_{k+1}$ for $k\ge1$ and $M_k^{1/k}\to\infty$.
A function $f:[0,\pi]\to\RR$ belongs to the Roumieu class
$\mathcal E\{M\}$ if it has a smooth odd $2\pi$-periodic extension
$\tilde f$ and there are $B,C>0$ such that
\[
 \sup_{x\in\RR}\abs{\tilde f^{(k)}(x)}\le CB^kM_k\qquad(k\ge0).
\]
The Beurling class $\mathcal E(M)$ requires this bound for every $B>0$
with some $C=C(f,B)>0$ independent of $k$.
The class $\mathcal E\{M\}$ is \emph{quasi-analytic} if simultaneous
vanishing of all derivatives of $\tilde f$ at one point, including
the derivative of order zero, forces $f=0$. For this odd periodic
subspace the criterion is again $\sum_{k\ge1}M_{k-1}/M_k=\infty$.
Section~\ref{sec:data} gives the reduction to the full-line criterion
\cite[Theorems~19.10 and~19.11]{R}.

\begin{corollary}[Denjoy--Carleman consequence of Theorem~\ref{thm:main}]\label{cor:DC}
If $\mathcal E\{M\}$ is quasi-analytic, every initial pair in
$\mathcal E\{M\}\times\mathcal E\{M\}$ gives a global solution of
\eqref{eq:string}. Otherwise there is one pair in
$\mathcal E(M)\times\mathcal E(M)$ with a smooth real solution on
$[0,T)\times[0,\pi]$, $0<T<\infty$, satisfying \eqref{eq:blow}.
The pair $(u,u_t)$ has no strong limit in $D(A^{1/2})\times L^2$
as $t\uparrow T$.
\end{corollary}

The deduction from Theorem~\ref{thm:main}(b) uses a single weight
that dominates all integer dilates of the associated function up to
additive constants. Section~\ref{sec:data} treats those constants
uniformly in the derivative order.

For bounded $\gamma$ satisfying the hypotheses of Theorem~\ref{thm:dich},
$\mathcal I=\infty$ if and only if $J(\varphi)=\infty$.
Section~\ref{sec:data} also explains how the same argument applies
to such damping, including constant friction.

\subsection{Operators and domains}
We next fix $m(s)=1+s$ and take $H$ real. The equation is
\begin{equation}\label{eq:abstract}
 u''+2\gamma(A^{1/2})u'+\bigl(1+\norm{A^{1/2}u}^2\bigr)Au=0,\qquad
 (u(0),u'(0))=(u_0,u_1).
\end{equation}
We call the spectrum of $A^{1/2}$ \emph{relatively dense at high
frequencies} if there are $C_0,\lambda_0>0$ such that
\[
 [\lambda-C_0,\lambda+C_0]\cap\operatorname{spec}(A^{1/2})
 \ne\varnothing\qquad(\lambda\ge\lambda_0).
\]
This allows purely continuous spectrum.

\begin{theorem}[Relatively dense spectra]\label{thm:ops}\label{thm:opsd}
Suppose that the spectrum of $A^{1/2}$ is relatively dense at high
frequencies, $\gamma$ and $\varphi$ satisfy the assumptions of
Theorem~\ref{thm:dich} and $\mathcal I<\infty$. There are
$u_0,u_1\in\mathsf E([1,\infty))H$, a time $0<T<\infty$ and a solution
$u\in\bigcap_{q\ge0}C^\infty([0,T);D(A^q))$ of \eqref{eq:abstract}
such that
\begin{equation}\label{eq:dataops}
 \int_{[1,\infty)}\ee^{\Theta\varphi(\lambda)}\lambda^q
   \bigl(\dd\mu_{u_0}(\lambda)+\dd\mu_{u_1}(\lambda)\bigr)<\infty
 \qquad\text{for all }\Theta,q>0 .
\end{equation}
The same solution satisfies \eqref{eq:blow} and $(u,u')$ has no
strong limit in $D(A^{1/2})\times H$ as $t\uparrow T$.
The total decrease of the doubled energy can be made less than
any prescribed $\eta>0$.
\end{theorem}

In particular this includes the undamped problem for every weight
with $J(\varphi)<\infty$. Conversely, \eqref{eq:dataops} with
$\Theta=1$ and $q=3,1$ implies \eqref{d-eq:classa}. If the
integral diverges, Theorem~\ref{thm:dich}(a) and uniqueness
therefore rule out such a solution. This direction needs no
density assumption.

\begin{corollary}[Laplacians on open sets and manifolds]\label{cor:domains}
Let $\Omega$ be a nonempty open subset of $\RR^d$, $d\ge1$, or a
nonempty smooth Riemannian manifold without boundary of fixed
finite dimension $d\ge1$. We take manifolds to be Hausdorff and
second countable. Write $\dd V$ for volume. Let $A$ be the nonnegative
self-adjoint operator in $H=L^2(\Omega;\RR)$ associated with the form
$\int_\Omega\abs{\nabla z}^2\dd V$ on either $H^1_0(\Omega)$ or
$H^1(\Omega)$. These are the Dirichlet and variational Neumann
realizations, respectively. The same convention applies on
incomplete manifolds.

For each such $A$ and each $\gamma,\varphi$ as in
Theorem~\ref{thm:ops} with $\mathcal I<\infty$, there are real data
in $\mathsf E([1,\infty))H$ satisfying \eqref{eq:dataops} for which
\[
 u_{tt}+2\gamma(A^{1/2})u_t-
 \Bigl(1+\int_\Omega\abs{\nabla u}^2\dd V\Bigr)\Delta u=0
\]
has a solution in
$C^\infty([0,T)\times\Omega)\cap
 \bigcap_{q\ge0}C^\infty([0,T);D(A^q))$
for some $0<T<\infty$. It satisfies \eqref{eq:blow}, and
$(u,u_t)$ has no strong limit in $D(A^{1/2})\times L^2(\Omega)$
as $t\uparrow T$. On a bounded Euclidean domain with smooth boundary
the solution is smooth on $[0,T)\times\overline\Omega$.

In particular, for $\gamma(\lambda)=\delta\lambda^{2\sigma}$,
$0\le\sigma<1/4$ and $\delta\ge0$, including zero damping,
one pair for each realization and damping can be chosen with both
components in
$\bigcap_{s>1/(1-2\sigma)}\bigcap_{r>0}D(\ee^{rA^{1/(2s)}})$.
When $\delta=0$ one can take all $s>1$ and $r>0$ simultaneously.
\end{corollary}

For the undamped Dirichlet problem on smooth bounded Euclidean
domains, Theorem~D of \cite{Xv2} gives blow-up from data in
$\bigcap_{k\ge0}D(A^k)$. Its abstract counterpart
\cite[Theorem~5]{Xv2} assumes an orthonormal eigenfamily whose
positive frequencies are relatively dense. Section~\ref{sec:domains}
adapts the interior plane-wave test of \cite[\S7]{Xv2} to spectral
measures. The step from eigenvectors to narrow spectral intervals
in Section~\ref{sec:clusters} is needed even for $\Omega=\RR^d$.

\subsection{Related work and scope}
\paragraph{Previously known undamped examples.}
For $\varphi(\lambda)=\log\lambda$, \eqref{eq:data} asks for all
polynomial moments. The smooth example of \cite[Theorem~1]{X}
already gives this case. For
$\varphi_p(\lambda)=\lambda/\log^p(\ee+\lambda)$, $p>1$,
one can modify the weight on a bounded initial interval to make it
nondecreasing. Theorem~1 and Corollary~2 of \cite{X2} give a solution
with a positive \emph{finite} radius at the prescribed logarithmic
order $p$ and determine the critical order. They also give a two-sided
growth estimate for the logarithm of the expression in \eqref{eq:blow}.

To deduce \eqref{eq:data} for a given $p>1$ from that result, fix
$1<p'<p$ once and take its data for $p'$. For some $r>0$ the
modal energies $n^2\abs{\hat u_0(n)}^2+\abs{\hat u_1(n)}^2$ are
summable with weight $\ee^{2r\varphi_{p'}(n)}$. For every $\Theta,q>0$,
\[
 \Theta\varphi_p(n)+q\log n=o(\varphi_{p'}(n)).
\]
This gives all the required weights on the same pair.

The related paper \cite{XR} studies the rate of blow-up at prescribed
spectral regularity. Its Theorems~5 and~12 also cover every fixed
finite depth of iterated logarithms. In particular, for
$\varphi(x)=x/(\log x\,(\log\log x)^2)$ at large $x$, one may first
replace the exponent $2$ by any fixed $p'\in(1,2)$ in those theorems
and then use the same comparison. Theorem~22 of \cite{XR} also gives
the necessity of $J(\varphi)<\infty$ for a smooth singular string
with a positive initial radius at an eventually positive nondecreasing
weight. Our aim here is sufficiency for every nondecreasing weight.
For example, the increasing Lipschitz weight in
\cite[Proposition~10]{XR} has finite $J$ but fails the quadratic
phase test there. Theorem~\ref{thm:main}(b) gives a singular solution
for that weight. We make no claim about a prescribed finite radius
or an optimal growth rate.

\paragraph{A weight with sparse jumps.}\label{par:sparse}
The distinction persists even if one tries to dominate the desired
weight by a larger one from \cite{XR}. For $k\ge0$ set
$N_k=2^{2^k}$ and put
\[
 \varphi(x)=\sum_{N_k\le x}\frac{N_k}{2^k}.
\]
This is a nonnegative nondecreasing step function. By Tonelli,
\[
 J(\varphi)=\sum_{k\ge0}\frac{N_k}{2^k}
             \int_{N_k}^\infty\frac{\dd x}{x^2}=2,
 \qquad
 \frac{\varphi(N_k)\log N_k}{N_k}\ge\log 2.
\]
For any positive weight $\psi$ satisfying the realization criterion
of \cite[Theorem~6 and Corollary~8]{XR}, fixing $x=1$ in
\cite[(2.9)]{XR} gives $\psi(y)\log y/y\to0$. Hence even on the
integer spectrum no fixed multiple of such a $\psi$ dominates
$\varphi$ eventually. Theorem~\ref{thm:main}(b) applies directly.

\paragraph{Energy transfer.}
Ghisi and Gobbino \cite[Theorem~2.3]{GGforce} showed how to concatenate
pieces of a two-mode heteroclinic orbit in the presence of an external
force. Their Remark~2.5 already connects the length of the passages
with the integral $J$ for weights on the force, under the extra
requirement that $\varphi(\lambda)/\lambda^2$ be nonincreasing.
Their Remark~2.8 discusses multiplication operators with a prescribed
geometric sequence in the spectral support.
A smooth strictly positive law realizing the required connection is
constructed in \cite[Theorem~1.1, Corollary~8.1]{GGbilliards}.
The application there uses an external force and gives an infinite
upper limit of each higher energy norm.
For \eqref{eq:string} the law and spectrum are fixed, and an
initially absent mode stays absent. The infinite cascade therefore
has to amplify modes present in one pair of initial data.

\paragraph{Structural damping.}
Ghisi and Gobbino \cite[Theorems~2.1 and~2.2, Remarks~2.3 and~2.7]{GG16}
consider $\delta>0$ on separable real Hilbert spaces. For
$\sigma>1/2$ they obtain a global solution for every energy datum,
even for continuous $m\ge0$. The linear equation along such a
solution also propagates higher regularity, in particular in
$D(A^{q+1/2})\times D(A^q)$ for $q\ge0$.
For $0<\sigma\le1/2$ they relate the
data space to a modulus of continuity of $m$. For the strictly positive
locally Lipschitz laws considered here, their result gives local
existence and small-data global existence in
$D(A^{1/2+\alpha})\times D(A^\alpha)$, $\alpha=(1-2\sigma)/4$.
Their Theorem~D treats smoothing for the linear equation with
a prescribed coefficient.

There is also a large-data weak theory at $\sigma=1/2$.
For positive operators with compactly embedded form domain,
Medeiros and Milla Miranda
\cite[Theorems~1.1 and~1.2, Corollary~1.1]{MM}
obtain global weak solutions for $0<\sigma\le1$, $2\delta=1$,
continuous $m\ge\mu_0>0$ and data in
$(D(A^{1/2})\cap D(A^\sigma))\times H$.
For $m\in C^1$ they obtain uniqueness when $1/2\le\sigma\le1$.
At the endpoint the embedding
$D(A^{\sigma/2})\subseteq D(A^{(1-\sigma)/2})$
used in their uniqueness proof \cite[p.~222, argument leading to (27)]{MM}
becomes an equality.
For smooth bounded Dirichlet domains in dimension $N\ge3$,
Li and Yang \cite[Assumption~2.1 and Theorem~2.6]{LY}
allow a state-dependent damping coefficient. With constant positive
coefficient, zero forcing and zero reaction, they obtain a unique
weak solution continuous in the energy space for $1/2\le\sigma<1$
under their $C^1$ assumptions on the stiffness.
Zhou and Yang \cite[Assumption~2.4 and Theorem~3.9]{ZY}
treat damping proportional to a power of the energy. For stiffness
$a+bs^r$ with $a,b>0$ and $r\ge1$, their weak uniqueness theorem
assumes $1/2\le\sigma<1$. The loss of regularity below $1/4$
is compatible with weak existence in \cite{MM}.

\paragraph{Linear friction.}
For constant positive friction, $m(s)=1+s$ and positive $A$ with
compact inverse on a separable real Hilbert space, Nishihara \cite[Theorems~1--3]{N89} recalls a
global result for a class of quasi-analytic data and proves stability
in $D(A)\times D(A^{1/2})$ near reference solutions decaying
exponentially in $D(A^{3/2})\times D(A)$. For affine stiffness with positive
slope and a restricted range of damping, Panizzi
\cite[Theorem~3.1]{Panizzi} gives a criterion involving the initial
energy, a weighted spectral tail and a gap in the occupied frequencies. On $\RR^N$ with $m\in C^1$ bounded
below by a positive constant, Manfrin
\cite[Theorem~1.2 and the paragraph following Corollary~1.4]{M10}
identifies an open dense subset of
$H^{3/2}(\RR^N)\times H^{1/2}(\RR^N)$ giving global solutions.
This set concerns the whole-space problem.

\paragraph{Other undamped global results and lifespan bounds.}
Other global existence criteria impose additional smallness on
frequency tails along a subsequence of cutoffs. Examples include
Hirosawa's classes on $\RR^d$ \cite[Definition~2.4, Theorem~2.1]{Hirosawa}
and the energy-conserving weak solutions for spectral-gap data in
\cite[Definition~2.2, Theorem~2.4]{GGgap}.
Our question concerns \emph{all} pairs subject only to \eqref{eq:classa}.

Matsuyama and Ruzhansky \cite[Theorem~1]{MRshort} give a
whole-space existence theorem up to a prescribed $T>0$.
The same conditions appear in \cite[arXiv v3, Theorem~1.1]{MR}.
For $L^2$-Gevrey data of order $s>1$ they require that,
for some $M>2$ and $R>0$, the initial doubled energy is less than
$M^2/4-1$ and
\[
 \int_{\RR^d}\ee^{\eta|\xi|^{1/s}}
  \bigl(|\xi|^3\abs{\hat u_0(\xi)}^2+|\xi|\abs{\hat u_1(\xi)}^2\bigr)
  \dd\xi\le R,\qquad
 \eta>4M^2+2sM^2\ee^{4M^2}RT^{1+1/s}.
\]
Here the hats denote the unitary Fourier transform. For nonzero
$L^2$ data some set $|\xi|\ge b>0$ contributes at least
$c\ee^{\eta b^{1/s}}$ with $c>0$. Hence
$T^{1+1/s}\le C\eta\ee^{-\eta b^{1/s}}$, uniformly in $M>2$.
The right-hand side is bounded as $\eta$ varies. Thus even infinite
Gevrey radius does not suffice for these conditions at arbitrarily
large $T$.
The boundary results in \cite[arXiv v3, Theorems~4.1 and~4.2]{MR}
are stated on an infinite time interval under $T$-dependent
hypotheses. We do not invoke those results.
Matsuyama and Neyt \cite[Theorem~1.1]{MN} give another lifespan bound.
Their separate preprint claiming global solvability for Sobolev data
was withdrawn because of an error in the proof of its Theorem~2.2
\cite{MNwithdrawn}.

For small data, Baldi, Giuliani, Guardia and Haus
\cite[Theorem~1.1 and Remark~1.2]{BGGH} obtain timed oscillations on
four Fourier radii over long finite intervals on tori.
Liu and Xiang \cite[Theorems~1.1 and~1.2]{LX} prove long-time stability
on sets of asymptotically full measure for the Dirichlet string.
The construction has fixed positive energy and does not
address the small-amplitude question discussed in \cite[\S1]{BGGH}.

\subsection{How the integral enters the argument}
For a given coefficient $c(t)=m(\norm{A^{1/2}u(t)}^2)$ each
frequency solves a linear oscillator equation. In the argument of
Section~\ref{sec:global} the energy at frequency $\lambda\ge1$
is bounded by its initial value times
$C\exp(C\int_0^t\abs{c'(s)}\dd s-\kappa\gamma(\lambda)t)$.
A second estimate controls the time integral of the modal energy
weighted by $\gamma$. The frequency splitting and inverse function
argument of \cite[Lemmas~3.1--3.2 and Proposition~3.3]{GG}
then lead to an Osgood estimate involving both the initial weight
and the damping.

To understand the converse, let $\lambda_j=Ra^j$ with $a>1$.
Over $H_j$ periods near frequency $\lambda_j$, an unstable mode
can grow by an exponential factor in $H_j$. The time needed is of
order $H_j/\lambda_j$. At the frequency $\lambda_j$ the loss per
unit of energy is at most of order $\gamma(\lambda_j)H_j/\lambda_j$. The initial weight and
the damping experienced before activation suggest a growth exponent
of order $\varphi(\lambda_j)+\gamma(\lambda_j)$. Put
$F=(1+\gamma)(\varphi+\gamma)$. Monotonicity gives
\[
 (1-a^{-1})\frac{F(\lambda_j)}{\lambda_j}
 \le\int_{\lambda_j}^{\lambda_{j+1}}\frac{F(\lambda)}{\lambda^2}
       \dd\lambda
 \le (a-1)\frac{F(\lambda_{j+1})}{\lambda_{j+1}}.
\]
Thus $\mathcal I<\infty$ is equivalent to summability of
$F(\lambda_j)/\lambda_j$. To reach all radii at once,
Section~\ref{sec:data} enlarges the weight while preserving
integrability. A fixed index shift accommodates rounding of
frequencies and jumps anywhere in a spectral interval.

\subsection{The cascade}\label{sec:new}
Proposition~\ref{prop:chain} recalls the four transverse connections
of \cite[Propositions~2 and~3, Appendix~A]{X}. One circuit moves the
active frequencies from $(f,g)$ to $(af,ag)$, with $a=1+\varepsilon^2$.
The corresponding Lean theorem in \cite{X} is
\texttt{Kirchhoff.Slow.\allowbreak Chain.Pattern.\allowbreak certified\_connections}.
Its statement does not include the three additional passive-oscillator
properties in Lemma~\ref{lem:slow}. We need these properties on the
\emph{same} orbits and use the interval enclosures in the proof of
\cite[Proposition~2]{X} for that purpose.

The construction uses the three sequences in
\eqref{H1}--\eqref{H3}. Here $\Up_j$ bounds one plus the damping at
the active frequencies, and $S_j\le H_j$ are the short and long waits.
The perturbation scale is $\vr_j=\Up_j/\lambda_j$. The time scale
remains $1/\lambda_j$. The sum $\sum_j H_j\vr_j$ tends to zero as
$R\to\infty$ without a bound on $H_{j+1}/H_j$.
Four issues arise.
\begin{overview}
\item \emph{Drift.}
A variation of order $\vr_j$ per return can produce a cumulative
phase error of order $H_j^2\vr_j$, which may be large.
The reference orbit in Lemma~\ref{lem:ref} follows two parameters,
the effective stiffness and the available energy.
Section~\ref{sec:induct} tracks the energy $\cT$ and the loss along
each arc when choosing phases.

\item \emph{Chronological choices.}
Later phases depend on earlier motion. We extend a finite solution
one edge at a time and choose the next return count from the
previous solution. A localized inverse in Section~\ref{sec:inverse}
and summable bounds on the changes to earlier edges are needed to
preserve the tests in Proposition~\ref{prop:extend}.

\item \emph{Old modes.}
The estimate in \cite[(6.2)]{X2} relies on
$\sum_{j>l}\min\{1,\lambda_l H_j/\lambda_j\}$ being small
compared with $H_l$. For $H_j/\lambda_j\sim1/(j(\log j)^2)$
at fixed $R$, splitting at $j\asymp\lambda_l/(\log\lambda_l)^2$
gives a sum of order $\lambda_l/\log\lambda_l$, too large as
$l\to\infty$. The quadratic phase estimate in \cite[(2.2),
Theorem~12]{XR} overcomes this difficulty for the iterated logarithms.
Here only mark $4j$ has a long wait. The other
three have waits on the scale $S_j$. The fixed ratio of the two
ideal active frequencies makes the periodic mean at all long
waits the same function of the parameters. The invariant quadratic
forms for a slow mode then agree to leading order.
We factor out the scalar decay due to the damping $\dm_i$.
The quotient $\vk_i=\dm_i/\rho_i$ is independent of the generation.
The required exponent in Lemma~\ref{lem:old} is at most
\[
 C\lambda_l\sum_{j\ge j_0}\frac{S_j}{\lambda_j}
 +C\Up_l\sum_{j\ge j_0}\frac{H_j}{\lambda_j}.
\]
The second term is $o(S_l)$ by $\Up_l\le S_l$ and \eqref{H3}.

\item \emph{New modes.}
The mode $G_l$ is introduced after a short wait. It is already
hyperbolic during the preceding long wait at mark $4l-4$.
The prepared lines in Section~\ref{sec:lines} are used to obtain
exponential smallness at the earlier end of that wait.
The initial labels and the exceptional $F_1$ are handled separately.
\end{overview}

Section~\ref{sec:limit} passes from finite stages to a common solution
and tests the high-frequency energy throughout each generation.
For continuous spectrum, Section~\ref{sec:clusters} reconstructs
the variation inside each spectral interval from the history of
its central coordinates. The fixed point still uses only finitely
many real coordinates at each stage.

\paragraph{Conventions.}
In the cascade estimates in Sections~\ref{sec:input}--\ref{sec:limit},
unless otherwise indicated, constants $C$ depend on the finite chain
and the neighborhoods $\mathcal Q,\mathcal X$ in Lemma~\ref{lem:ref}.
Constants $C_K$ may
also depend on the band width $K$ and the frequency factors fixed in
Section~\ref{sec:setup}. Both may vary from line to line.
For a fixed family of waits, $o(1)$ refers to $R\to\infty$ uniformly
in the number of edges, the labels and admissible return counts.
The scale at which the time sum is small may depend on the family.
We write $\Rot(\theta)$ for the rotation of the plane by $\theta$.
Where the bibliography lists an arXiv version, numbered citations
refer to that version.

\section{Global solutions}\label{sec:global}

The coefficient can change quickly only if the first frequency
moment of the energy is large. We estimate this moment by splitting
the spectrum at a cutoff chosen from the accumulated variation.
Below the cutoff we combine the energy bound with the dissipation
integral. Above it the data weight and the damping over a positive
time interval absorb the growth caused by the varying coefficient.

\subsection{Spectral solutions and a more general criterion}
We allow any nonnegative self-adjoint $A$. In the spectral model for
$A^{1/2}$ the frequency is a measurable function $\lambda\ge0$ on a
measure space $(Y,\nu)$, and $\hat u$ denotes the image of $u$ in
$L^2(Y,\nu)$. Thus for Borel $B\subset[0,\infty)$,
$\mu_u(B)=\int_{\{\lambda\in B\}}\abs{\hat u}^2\dd\nu$.
Set $x=\lambda\hat u$ and write $v$ for the velocity in this model.
The squared graph norm in $\mathcal D=D(A^{3/4})\times D(A^{1/4})$
is equivalent to
\[
 \int_Y\bigl(\abs{\hat u}^2+(1+\lambda)(\abs x^2+\abs v^2)\bigr)\dd\nu .
\]
We omit $Y$ when integrating over the whole space.

A \emph{spectral solution} of \eqref{eq:main} on a forward interval
$J$ starting at zero has $(u,u')\in C(J;\mathcal D)$.
It admits representatives $(\hat u,v)$ such that, outside a single
$\nu$-null set, the following equations hold classically throughout
$J$, with one-sided derivatives at included endpoints.
\begin{equation}\label{d-eq:modal}
 \begin{aligned}
  \hat u'&=v,\qquad x'=\lambda v,\qquad
  v'=-\lambda c\,x-2\gamma(\lambda)v,\\
  c(t)&=m(S(t)),\qquad
  S(t)=\norm{A^{1/2}u(t)}^2=\int\abs{x(t)}^2\dd\nu,\\
  \hat u(0)&=\hat u_0,\qquad v(0)=\hat u_1 .
 \end{aligned}
\end{equation}
At $\lambda=0$, $x$ vanishes, $v(t)=\ee^{-2\gamma(0)t}\hat u_1$
and $\hat u(t)=\hat u_0+\int_0^t v(s)\dd s$.

\begin{theorem}\label{thm:global}
Let $m\colon[0,\infty)\to[\mu_0,\infty)$ be locally Lipschitz with
$\mu_0>0$. Let $\gamma\colon[0,\infty)\to[0,\infty)$ be Borel with
$\gamma(\lambda)\le G(1+\lambda)$. On $[1,\infty)$ let
$\gamma_*,\varphi$ be continuous, nonnegative and nondecreasing,
with $\gamma_*\le\gamma$. Put
\[
 W=\varphi+\gamma_*,\qquad
 n(\lambda)=\max_{1\le\mu\le\lambda}\frac{\mu}{1+\gamma_*(\mu)} .
\]
Suppose that the Lebesgue--Stieltjes integral satisfies
\begin{equation}\label{eq:osgood}
 \int_{(1,\infty)}\frac{\dd W(\lambda)}{n(\lambda)}=\infty .
\end{equation}
For all $(u_0,u_1)\in\mathcal D$ such that
\[
 \int_{\{\lambda\ge1\}}\lambda\,\ee^{\varphi(\lambda)}
  \bigl(\lambda^2\abs{\hat u_0}^2+\abs{\hat u_1}^2\bigr)\dd\nu<\infty ,
\]
equation \eqref{eq:main} has a unique spectral solution on $[0,\infty)$.

If in addition the spectrum of $A$ is contained in $[1,\infty)$ and
$\gamma_*\ge\gamma_1>0$, one may choose
$\kappa_1=\kappa_1(\mu_0,G)>0$ so that, for each such solution,
there exists $C>0$ with the following bound for almost every
point of $Y$ and all $t\ge0$
\begin{equation}\label{eq:decay}
 \abs{x(t)}^2+\abs{v(t)}^2\le C\,\ee^{-\kappa_1\gamma(\lambda)t}
 \bigl(\abs{x(0)}^2+\abs{v(0)}^2\bigr).
\end{equation}
\end{theorem}

\begin{proof}[Deduction of Theorem~\ref{thm:dich}(a)]
Fix a radius $r>0$ in \eqref{d-eq:classa}. The hypothesis on
$\lambda^\theta/(1+\gamma(\lambda))$ makes
$\lambda/(1+\gamma(\lambda))$ nondecreasing. Thus for $1\le x\le z$,
\[
 0\le\gamma(z)-\gamma(x)
 \le\frac{1+\gamma(x)}x(z-x)
 \le (1+\gamma(1))(z-x).
\]
In particular $\gamma$ is continuous on $[1,\infty)$, and monotonicity
on $[0,1]$ gives the required global linear bound. Take
$\gamma_*=\gamma$ on $[1,\infty)$, so $n(x)=x/(1+\gamma(x))$.
For the continuous weight in Theorem~\ref{thm:global} take
\[
 \psi(x)=r\int_{x-1}^x\varphi(\max\{1,t\})\dd t,\qquad x\ge1 .
\]
This difference of continuous primitives is nondecreasing by translation
of the interval. We have $0\le\psi(x)\le r\varphi(x)$ and
$\psi(2x)\ge r\varphi(x)$, including when $\varphi(1)=0$.
The first bound gives the data condition, including any atom at $1$.
The second gives $W(2x)\ge\min\{r,1\}(\varphi(x)+\gamma(x))$ for
$W=\psi+\gamma$. Dilation and monotonicity of $\gamma$ now give
\[
 \int_2^\infty \frac{(1+\gamma(z))W(z)}{z^2}\dd z
 \ge \frac{\min\{r,1\}}2\,\mathcal I=\infty .
\]

Write $x_j=2^j$, $p_j=1/n(x_j)$ and $b_j=p_jW(x_j)$.
On $(x_j,x_{j+1}]$ for $j\ge1$ the last integral contributes at most
$b_{j+1}$ since $\int_{x_j}^{x_{j+1}}x^{-2}\dd x=1/x_{j+1}$.
Hence $\sum b_j=\infty$. The ratio hypothesis gives
$p_{j+1}\le 2^{\theta-1}p_j$, so
\[
 b_{j+1}\le 2^{\theta-1}b_j+
 p_{j+1}\bigl(W(x_{j+1})-W(x_j)\bigr).
\]
Since $2^{\theta-1}<1$, summation shows that the last terms have
divergent sum. They are lower bounds for the corresponding contributions
to \eqref{eq:osgood}, proving the claim.
\end{proof}

\subsection{Local existence and continuation}

Apply the spectral theorem to $A^{1/2}$
\cite[Theorems~2.3.16 and 2.3.19]{Fackler}. For a real space, first
complexify. Conjugation commutes with each spectral projection by
uniqueness of the resolution, so the projections restrict to the real
space. In either case one can take the disjoint union of the scalar
spectral models of a maximal orthogonal family of cyclic subspaces.
For a unit generator $h$, the map $\mathbf1_B\mapsto E(B)h$
extends from simple functions to an isometry from
$L^2([0,\infty),\mu_h)$ onto its cyclic subspace. It intertwines
the projections with multiplication by indicators.
The orthogonal complement of the closed sum is invariant under every
projection, hence zero by maximality. The frequency variable on each copy is
nonnegative, and each pair of data has nonzero components in at most
countably many copies. A mode initially at rest at zero displacement
stays there by linear uniqueness for the given coefficient. Hence we can
restrict all space--time integrations to a countable union of finite
measure spaces, even if $H$ is nonseparable.

For the rest of this section suppose $\gamma(\lambda)\le G(1+\lambda)$.
On a compact time interval, abbreviate $\gamma(\lambda)$
to $\gamma$ and put $e=\abs v^2+c\abs x^2$. We have
\[
 S'=2\int\lambda\,\mathrm{Re}(x\bar v)\dd\nu,\qquad
 \frac{\mathrm d}{\mathrm dt}\int\abs v^2\dd\nu
   =-c S'-4\int\gamma\abs v^2\dd\nu .
\]
Indeed, representatives measurable in the spectral variable and
continuous in time off a common null set are jointly measurable after
setting them to zero on that set. First restrict to $\lambda\le N$,
where the evolution matrices are bounded uniformly in the spectral
variable and time. The equations
hold there in $L^2$, by the integrated modal equations and continuity
in $L^2$. When $N\to\infty$, the discarded parts of the derivatives
are bounded by a constant times
$\int_{\lambda>N}(1+\lambda)(\abs x^2+\abs v^2)\dd\nu$.
These tails vanish uniformly because the trajectory is compact in
$\mathcal D$ and the tail projections are contractions in the graph
norm and converge strongly to zero. This proves both differentiation
formulas with continuous right sides. The same truncation, or the
integrated equation for $\hat u$, gives $u'=v$ in spectral coordinates
in the graph norm of $D(A^{1/4})$, since the velocity is continuous in
that norm. This includes the kernel. Consequently $c=m(S)$ is locally
Lipschitz. At each time where $c$ is differentiable,
\begin{equation}\label{eq:eprime}
 e'=c'\abs x^2-4\gamma\abs v^2 .
\end{equation}

The equation in this class also holds in
$V'=D(A^{1/4})'$ with pivot $H$. For duality we use the underlying
real Hilbert spaces and the norm $\norm{z}_V^2=\norm z^2+\norm{A^{1/4}z}^2$.
In spectral coordinates the squared dual norm is the integral of the
squared modulus divided by
$1+\lambda$. On any compact time interval the bound
$\gamma(\lambda)\le G(1+\lambda)$ therefore gives continuity of
$-\lambda cx-2\gamma v$ in $V'$. First integrating on
$\{\lambda\le N\}$ and then letting $N\to\infty$ yields the velocity
equation in $V'$. Conversely, for a trajectory in the same graph
class satisfying the equation in $V'$, the cutoffs give bounded linear
systems in $L^2$ for the given $c$. Their solutions agree by uniqueness
with the modewise evolution of the cutoff data. Taking integer cutoffs
and a countable exhaustion by compact time intervals gives the spectral
representatives in \eqref{d-eq:modal}.

\begin{lemma}\label{lem:local}
Under the assumptions on $m$ and $\gamma$ in Theorem~\ref{thm:global},
each pair of data in $\mathcal D$ has a unique maximal spectral
solution on $[0,T_*)$ with $T_*>0$. If $T_*<\infty$, then
$\int_0^{T_*}\abs{S'(t)}\dd t=\infty$.
\end{lemma}
\begin{proof}
\emph{Linear equations.}
Write $B\ge1$ for an upper bound on
$\int Q\dd\nu$, where $Q=(1+\lambda)D_0$,
$D_0=\abs{x(0)}^2+\abs{v(0)}^2$, and put $c_0=m(S(0))$.
On $[0,T]$ use the closed subset of $C([0,T])$ consisting of the
functions $c\ge\mu_0$ with $c(0)=c_0$ and Lipschitz constant at most
$k$. This subset is nonempty and complete in the uniform metric.

For each such $c$, the linear equations for $(\hat u,v)$ with
$x=\lambda\hat u$ have a unique solution for every mode on this
interval. The solution depends continuously on the independent parameters
$(\lambda,\gamma,\hat u_0,\hat u_1)$ and time, as follows by subtracting
the integral equations and using Gronwall's inequality on bounded
parameter sets. Composing with the measurable parameters gives jointly
measurable representatives even when $\gamma(\cdot)$ is merely Borel.
The function $e$ is absolutely continuous and \eqref{eq:eprime} holds
almost everywhere. If $T\le1$ and $kT\le\mu_0$, then
\[
 e(t)\le e(0)\exp(kt/\mu_0),\qquad
 \abs{x(t)}^2+\abs{v(t)}^2\le C D_0,\qquad
 \abs{\hat u(t)}^2\le 2\abs{\hat u_0}^2+2CT^2D_0 ,
\]
where $C$ depends only on $m,\mu_0,B$ since $S(0)\le B$. The last estimate uses
$\hat u(t)=\hat u_0+\int_0^t v(s)\dd s$. Dominated convergence in
the squared graph norm now gives continuity in $\mathcal D$. The
differentiation argument above applies to the prescribed coefficient as
well. Thus $0\le S_c\le CB$ and $\abs{S_c'}\le CB$. Let $L\ge 1$
be a Lipschitz constant of $m$ on $[0,CB]$. Choosing $k=1+LCB$
makes $\Psi(c)=m(S_c)$ a self-map.

\emph{A difference estimate.}
For two prescribed coefficients $c,d$ and the same data, use subscripts
for the corresponding solutions and $\Delta$ for their difference. Put
\[
 F(t)=\int_0^t\abs{c(s)-d(s)}^2\dd s,\qquad
 N(t)=\frac{\abs{\Delta v(t)}^2+c(t)\abs{\Delta x(t)}^2}{1+\lambda} .
\]
The extra force in the velocity equation is $-\lambda(c-d)x_d$.
Young's inequality gives, almost everywhere in time,
\[
 N'\le (k/\mu_0+1)N+\frac{\lambda^2\abs{x_d}^2}{1+\lambda}F'
 \le (k/\mu_0+1)N+CQF' .
\]
As $N(0)=0$ and $(k/\mu_0+1)T\le2$, we have $N(t)\le C_1QF(t)$.
Since
$\mu_0(\abs{x_c}^2-\abs{x_d}^2)^2\le4CQN$,
taking square roots before integration yields
\[
 \abs{S_c(t)-S_d(t)}
 \le C_2\left(\int Q\dd\nu\right)\sqrt{F(t)}
 \le C_2 B\sqrt{T}\,\norm{c-d}_\infty .
\]
The constants are independent of $k,T$ under the two restrictions.
Decreasing $T>0$ until $LC_2B\sqrt T<1$ gives a contraction in the
uniform metric. The fixed point provides a spectral solution on an
interval of length depending only on $m,\mu_0,B$.

\emph{Uniqueness and continuation.}
For two solutions on any common compact interval $[0,b]$ the
coefficients are Lipschitz. The same estimate applies with constants
depending also on $b$ and the Lipschitz constants of the two coefficients.
Indeed, \eqref{eq:eprime} gives a common bound $C D_0$ by retaining the
factor $\exp(kb/\mu_0)$ with $k$ a common Lipschitz bound.
As $m$ is Lipschitz on the compact range of both strains,
$F'=\abs{m(S_c)-m(S_d)}^2\le C F$. Thus $F=0$, and linear uniqueness
identifies both $\hat u$ and $v$ outside one null set for all
times in the interval, including on the kernel of $A$.

Take $T_*$ to be the supremum of the right endpoints attained by
solutions starting at zero. A countable cofinal family of these
intervals gives a solution on $[0,T_*)$ by uniqueness, since the union
of the exceptional sets on pairwise overlaps is null.
If $T_*<\infty$ and $\int_0^{T_*}\abs{S'}<\infty$,
then $S$ is bounded and $\abs{c'}\le C\abs{S'}$ almost everywhere.
Integrating \eqref{eq:eprime} gives
$e(t)\le e(0)\exp(\mu_0^{-1}\int_0^t\abs{c'})\le C e(0)$.
Hence the same bound $B$ in the existence argument, enlarged by a
fixed factor, works at every restart time $t<T_*$. Also
$\norm{u(t)}\le\norm{u_0}+T_*\sup_{s<T_*}\norm{u'(s)}<\infty$.
Restarting closer to $T_*$ than the uniform existence time and using
uniqueness on the overlap contradicts maximality.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:global}}

Consider the solution of Lemma~\ref{lem:local}. By the differentiation
formulas above and the chain rule,
$\mathcal E(t)=\norm{u'(t)}^2+\int_0^{S(t)}m(s)\dd s$ satisfies
\begin{equation}\label{eq:energy}
 \mathcal E'(t)=-4\int\gamma\abs v^2\dd\nu\le0 .
\end{equation}
One may extend $m$ constantly to negative arguments when differentiating
its primitive at zero. Hence $S\le\mathcal E(0)/\mu_0$, $c$ is bounded
and $\int e\dd\nu\le C$. Here constants $C$ may depend on the profiles
and data, and are independent of time and the maximal lifetime.
Fix a Lipschitz constant $L\ge1$ of $m$ on $[0,\mathcal E(0)/\mu_0]$.
The function
\[
 y(t)=L\int_0^t\abs{S'(s)}\dd s
 \quad\text{satisfies}\quad
 \abs{c'}\le y'\le2L\int\lambda\abs x\abs v\dd\nu
       \le\frac L{\sqrt{\mu_0}}\int\lambda e\dd\nu
\]
almost everywhere, with the upper bounds for $y'$ holding everywhere.

\emph{Step 1. A single frequency.}
For $\lambda\ge1$ put $X=(\gamma/\lambda)\mathrm{Re}(x\bar v)$
and $G_1=2G$, so $0\le\gamma/\lambda\le G_1$.
By \eqref{d-eq:modal},
\begin{equation}\label{eq:xv}
 X'=\gamma\abs v^2-\gamma c\abs x^2
        -\frac{2\gamma^2}\lambda\mathrm{Re}(x\bar v).
\end{equation}
The last term is at most
$\tfrac12\gamma c\abs x^2+(2G_1^2/\mu_0)\gamma\abs v^2$.
Rearranging gives the bound
\[
 \gamma e\le R_1\gamma\abs v^2-2X',
 \qquad R_1=3+4G_1^2/\mu_0 .
\]
Choose $\kappa\in(0,1]$ with
$\kappa G_1\le\tfrac12\sqrt{\mu_0}$ and $\kappa R_1\le4$.
For example, $\min\{1,\sqrt{\mu_0}/(2+2G_1),4/R_1\}$
depends only on $\mu_0$ and $G$.
Since $2\abs x\abs v\le e/\sqrt{\mu_0}$, the modified energy
$\mathcal F=e+2\kappa X$ lies between $e/2$ and $3e/2$.
Almost everywhere, by \eqref{eq:eprime},
\[
 \mathcal F'\le\frac{y'}{\mu_0}e
   -(4-\kappa R_1)\gamma\abs v^2-\kappa\gamma e
 \le\left(\frac{2}{\mu_0}y'-\frac{2\kappa}{3}\gamma\right)\mathcal F .
\]
Local absolute continuity gives, with $C_1=2/\mu_0$ and $\kappa_1=2\kappa/3$,
\begin{equation}\label{eq:onefreq}
 e(t)\le 3e(0)\exp\bigl(C_1 y(t)-\kappa_1\gamma(\lambda)t\bigr)
 \qquad(\lambda\ge1).
\end{equation}

Equivalently one can use a right upper bound at each fixed time $t$.
In $\mathcal F(s)$ alone replace $c(s)$ by $c(t)+y(s)-y(t)$ for
$s\ge t$, keeping the true trajectory $x,v$. This gives an upper
support with equality at $t$ and coefficient derivative $y'(t)$ there.
The same cancellation gives the differential inequality at $t$ for
the support. Applying the integrating factor to $\mathcal F$ then
gives a continuous function with nonpositive upper right derivative.

\emph{Step 2. Dissipation of the full modal energy.}
Write $D(t)=\int_{\{\lambda\ge1\}}\gamma e\dd\nu$.
Integrate the bound for $\gamma e$ in Step 1 over this same set
and $[0,b]$ for $b<T_*$. The integrands, including $X'$, are
bounded in absolute value by a constant times the graph density
$(1+\lambda)(\abs x^2+\abs v^2)$, integrable on every such product.
By \eqref{eq:energy},
\[
 \int_0^b D(t)\dd t
 \le \tfrac14R_1\mathcal E(0)
    +2\int_{\{\lambda\ge1\}}\bigl(\abs{X(b)}+\abs{X(0)}\bigr)\dd\nu
 \le C ,
\]
because $\abs X\le G_1 e/(2\sqrt{\mu_0})$.
Thus $\int_0^{T_*}D(t)\dd t\le C$ even when $T_*=\infty$.

\emph{Step 3. Controlling the variation.}
We use a partition argument to allow $W$ to be constant on intervals.
For $1\le x\le z\le 2x$ we have $n(x)\le n(z)\le 2n(x)$.
Indeed, for $x\le u\le z$,
$u/(1+\gamma_*(u))\le 2x/(1+\gamma_*(x))$.
Consequently the Stieltjes integral over $(2^i,2^{i+1}]$ lies between
\[
 \frac{W(2^{i+1})-W(2^i)}{n(2^{i+1})}
 \quad\text{and}\quad
 2\,\frac{W(2^{i+1})-W(2^i)}{n(2^{i+1})}.
\]
In particular, \eqref{eq:osgood} is equivalent to unboundedness of the sums
$\sum_{i<N}(W(p_{i+1})-W(p_i))/n(p_{i+1})$ over finite partitions
$1=p_0\le\dots\le p_N$. Each such sum is bounded above by the integral
because $1/n$ is nonincreasing.

Suppose $T_*<\infty$. Set $a=T_*/2$, $k=\min\{1,\kappa_1a\}$ and
$z(p)=k(W(p)-W(1))/C_1$. For every $t\in[a,T_*)$ and $p\ge1$ such that
$y(t)\le z(p)$, split the integral of $\lambda e$ at $1$ and $p$.
The part below $1$ is bounded by $C$. On $[1,p]$ use
$\lambda\le n(p)(1+\gamma(\lambda))$ to bound the contribution by
$n(p)(C+D(t))$. For $\lambda>p$,
\[
 C_1y(t)\le kW(p)\le kW(\lambda)\le
 \varphi(\lambda)+\kappa_1a\gamma(\lambda).
\]
By \eqref{eq:onefreq} the last part is at most
$3\int_{\{\lambda\ge1\}}\lambda e(0)\exp(\varphi)\dd\nu$.
As $n(p)\ge n(1)>0$, we have proved
\begin{equation}\label{eq:yode}
 y(t)\le z(p)\quad\Longrightarrow\quad
 y'(t)\le n(p)g(t),\qquad g(t)=C(1+D(t)).
\end{equation}

If $y$ were unbounded, fix any partition as above and put
$z_i=z(p_i)$. Let $t_i$ be the first time in $[a,T_*)$ at which $y$
reaches $\max\{y(a),z_i\}$. Continuity and monotonicity of $y$ give
$a=t_0\le\dots\le t_N<T_*$. If $t_i<t_{i+1}$, then $y\le z_{i+1}$
on $[t_i,t_{i+1}]$, so \eqref{eq:yode} gives
$(y(t_{i+1})-y(t_i))/n(p_{i+1})\le\int_{t_i}^{t_{i+1}}g$.
This inequality also holds for coincident times.
Since $z_i=y(t_i)-y(a)+\min\{y(a),z_i\}$, summing yields
\[
 \frac{k}{C_1}\sum_{i<N}\frac{W(p_{i+1})-W(p_i)}{n(p_{i+1})}
 \le \frac{y(a)}{n(1)}+\int_a^{T_*}g(t)\dd t<\infty,
\]
uniformly in the partition. This contradicts \eqref{eq:osgood}.
Thus $y$ is bounded, contrary to Lemma~\ref{lem:local}, since $L\ge1$.
This proves global existence.

\emph{Step 4. Uniform decay.}
Suppose now that $\sigma(A)\subset[1,\infty)$ and
$\gamma_*\ge\gamma_1>0$. The spectral projection $\mathsf E([0,1))$
vanishes. Both data therefore vanish almost everywhere on
$\{\lambda<1\}$, and uniqueness for the linear modal equations keeps
these modes zero for all time. We can restrict the estimates to
$\lambda\ge1$. Use $a=1$ and $k=\min\{1,\kappa_1\}$ in the
preceding argument. On $[1,p]$ the
bound $1+\gamma\le(1+\gamma_1^{-1})\gamma$ gives a contribution at most
$C n(p) D(t)$. For $\lambda>p$ we retain the factor
$\exp(-\kappa_1\gamma(\lambda)(t-1))\le\exp(-\kappa_1\gamma_1(t-1))$.
Thus \eqref{eq:yode} holds with
$g(t)=C(D(t)+\exp(-\kappa_1\gamma_1(t-1)))$, whose integral over
$[1,\infty)$ is finite by Step 2. The same partition estimate bounds $y$
on $[1,\infty)$. Since $c$ is bounded above and below by positive
constants, \eqref{eq:onefreq} now implies \eqref{eq:decay}. \qed

\begin{corollary}\label{cor:decay}
Let $m$ be as in Theorem~\ref{thm:global}. Suppose that the
spectrum of $A$ lies in $[1,\infty)$, $\delta>0$ and
$\tfrac14\le\sigma\le\tfrac12$. For all data in $\mathcal D$
the solution of
\[
 u''+2\delta A^\sigma u'+m(\norm{A^{1/2}u}^2)Au=0
\]
exists for all $t\ge0$ and satisfies \eqref{eq:decay} with
$\gamma(\lambda)=\delta\lambda^{2\sigma}$. In particular,
$u(t),u'(t)\in D(A^q)$ for every real $q$ and every $t>0$.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{thm:global} with $\varphi=0$ and the minorant
$\gamma_*(\lambda)=\delta\sqrt\lambda\ge\delta$ on $[1,\infty)$.
The integral diverges by \eqref{eq:power-osgood}. For fixed $t>0$
and $q\in\RR$, $\lambda^{4q}\exp(-\kappa_1\delta t\lambda^{2\sigma})$
is bounded on $[1,\infty)$ because $2\sigma>0$. Multiply
\eqref{eq:decay} by $\lambda^{4q}$ and integrate, using
$\abs{\hat u(t)}\le\abs{x(t)}$ on this spectral support.
\end{proof}

\section{The finite-dimensional input}\label{sec:input}

\subsection{Ideal systems}
Let $I$ be a finite set of labels with positive frequencies $\Omega=(\Omega_i)_{i\in I}$ and let
$\fq=(\beta',E')\in(0,\infty)^2$. Put $M_{\beta'}(r)=\beta' r+r^2/2$. The ideal system
with parameter $\fq$ is
\begin{equation}\label{eq:ideal}
 \dot x_i=\Omega_iv_i,\qquad \dot v_i=-\Omega_i\,c\,x_i,\qquad
 c=\beta'+\sum_{k\in I}x_k^2,\qquad
 \sum_iv_i^2+M_{\beta'}\Bigl(\sum_ix_i^2\Bigr)=E' .
\end{equation}
The left side of the last relation is conserved. We write $Z_i=(x_i,v_i)$. The following simple properties will be used without comment. A pair which vanishes at one time vanishes at all times. A reflection
$Z_i\mapsto-Z_i$ of one pair maps solutions to solutions and does not change $c$. Multiplication
of all frequencies by the same number only changes the unit of time. A pair with $Z_i=0$ can be
omitted or added freely. The \emph{support} of a solution is the set of its nonzero pairs.

Let
\[
 \beta=\tfrac1{2000},\qquad E=\tfrac{1001}{2000},\qquad f=1,\qquad g=\tfrac{18}5,\qquad
 \fq^0=(\beta,E),
\]
and consider four labels $F,G,F',G'$ with frequencies $f,g,af,ag$.

\begin{proposition}[{\cite[Proposition 3 and Section 4]{X}}]\label{prop:chain}
For every sufficiently small $\varepsilon>0$ the following holds with $a=1+\varepsilon^2$. There are periodic orbits $\gamma_0,\dots,\gamma_4$ of ideal systems with parameter
$\fq^0$ and supports
\[
 \{F,G\},\quad\{F',G\},\quad\{F',G\},\quad\{F',G'\},\quad\{F',G'\}
\]
with the following properties.
\begin{steps}{\roman{enumi}}
\item As a set, $\gamma_4$ is the image of $\gamma_0$ under $F\to F'$, $G\to G'$ followed by a
reflection $r=(r_F,r_G)\in\{\pm1\}^2$ of the two pairs.
\item For $e=0,1,2,3$ let $I_e=\supp\gamma_e\cup\supp\gamma_{e+1}$. In the ideal system with labels
$I_e$, on its energy surface, $\gamma_e$ and $\gamma_{e+1}$ are hyperbolic periodic orbits, and there is an orbit
$\Gamma_e$ in the unstable manifold of $\gamma_e$ and in the stable manifold of $\gamma_{e+1}$ along which these two manifolds
intersect transversally.
\end{steps}
\end{proposition}

The edges $e=0$ and $e=2$ involve three labels. They replace $F$ by $F'$ and $G$ by $G'$ respectively, and we call them
\emph{switches}. The edges $e=1,3$ are planar, with two labels.

\subsection{Passive oscillators with nearly equal frequencies}\label{sec:near}
Let $c(\tau)$ be the coefficient along a solution of an ideal system. The \emph{passive oscillator} with frequency $\rho>0$ along this solution is the linear equation
\begin{equation}\label{eq:passive}
 \dot x=\rho v,\qquad \dot v=-\rho\,c\,x .
\end{equation}
Its transfer matrices have determinant one. A pair of the solution itself solves \eqref{eq:passive} with its own frequency. Along a periodic orbit we call the passive oscillator \emph{hyperbolic} if its transfer over one period has real eigenvalues with moduli different from one, and
\emph{elliptic} if the eigenvalues are not real. For $\rho$ equal to the frequency of a pair of the orbit one is an eigenvalue. The next lemma treats frequencies nearby.

\begin{lemma}\label{lem:slow}
If $\varepsilon$ in Proposition~\ref{prop:chain} is small enough, the chain can be taken such that also the following holds.
\begin{steps}{\roman{enumi}}\setcounter{enumi}{2}
\item The passive oscillator with frequency $ag$ is hyperbolic along $\gamma_0$ and along $\gamma_1$.
\item No nonzero passive oscillator with frequency $ag$ along $\Gamma_0$ tends to zero for $\tau\to-\infty$ and for $\tau\to+\infty$.
\item The passive oscillator with frequency $f$ is elliptic along $\gamma_2$.
\end{steps}
\end{lemma}
\begin{proof}
We use precisely the two switches and the two planar splices constructed in
\cite[Sections~1 and~2, Appendix~A]{X}. These tests concern undamped ideal motions. The first switch has the
unchanged pair $G$ of frequency $g$. At its incoming end the word is
$\mathsf A$. At its outgoing end the code repeats a finite sequence of
copies of $\mathsf B$ and $\mathsf A$. The incoming end of the second
switch is the continuation of $\mathsf B$ with frequencies $af,g$.
These choices follow from $K_f(\mathsf A)<K_f(\mathsf B)$ and
$K_g(\mathsf B)<K_g(\mathsf A)$ in \cite[Proposition~2]{X}.

\emph{Uniform signs on complete words.}
For a nonzero active pair $q=(x,v)$ of frequency $h$ and an arc $I$ put
\[
 C(I)=\int_I h(1-c)\frac{x^2-v^2}{(x^2+v^2)^2}\dd\tau,\qquad
 D(I)=\int_I h(v^2+cx^2)\dd\tau .
\]
For $G$ on the first switch, including both its periodic ends, and for
$F'$ on the incoming end of the second switch, every complete word satisfies
\begin{equation}\label{eq:signs}
 C(I)\le -d,\qquad D(I)\ge d
\end{equation}
with one $d>0$ for all sufficiently small $\varepsilon$. Here and below
a word consists of one elementary return for $\mathsf A$ and ninety for
$\mathsf B$, in the sections used to construct the switches.

To see this, take the planar itinerary at the original frequencies $f,g$
used in the construction of the particular switch. At a visit to node $i$
its section point lies in the certified rectangle of that node. The arc
enclosures of \cite[Section~1.2 and Appendix~B]{X} apply throughout each
input box. They bound both integrals up to the actual first return.
Adding the row intervals over the node list of either word gives a strictly
negative interval for $C$ and a strictly positive one for $D$, for either
mode.\footnote{In the Lean sources accompanying \cite{X} these are
\texttt{Certificate.Symbolic.AllRows.arc\_bounds} and the four tests
\texttt{Certificate.Table.word\_A\_f},
\texttt{word\_A\_g}, \texttt{word\_B\_f}, \texttt{word\_B\_g}
in the namespace \texttt{Kirchhoff}.}
This addition requires no periodicity of the input points.

The split label is $F$ on the first switch and $G$ on the second.
The unchanged pair on the second has frequency $af$.
The lifted fast coordinates differ from the planar ones by
$O(\varepsilon^2)$ at each hit, uniformly over the entire itinerary, and
the slow coordinates stay in a fixed compact set
\cite[Sections~2.1, 2.3, 2.4 and Appendix~A]{X}. In the limit of
zero detuning, splitting a pair into its cosine and sine multiples
leaves $c$ and the unchanged pair exactly as in the planar arc. This
applies to $G$ in the first switch and to the low pair in the second.
The initial pairs of interest are bounded away from zero on the
closed rectangles, and so are the pairs during an elementary flight,
by the bounded flight times and the linear equations. The first
return time is smooth in these coordinates near the compact
zero-detuning set. Thus the integrals differ by $o(1)$ on each
elementary flight, uniformly, using local time on each flight.
The prescribed reflections leave both integrands unchanged. As a word
has at most ninety flights, this proves \eqref{eq:signs} after decreasing
$d$. This argument also applies immediately on either side of every
change of word.

\emph{An exact transfer identity.}
On a complete word keep the actual active orbit fixed and let the
passive frequency be $(1+\delta)h$. Write a passive pair as
\[
 w=\theta q-\eta Jq/\abs q^2,\qquad J(x,v)=(-v,x),\qquad
 \eta=-\det(q,w).
\]
Use the physical pair $q$ continuously across all hits, without resetting
its signs. Its moving frame has determinant $-1$. Thus the transfer
$M(\delta)=(m_{ij})$ in $(\theta,\eta)$ has determinant one.
At $\delta=0$ the determinant $\det(q,w)$ is constant, and differentiating
$\theta=q\cdot w/\abs q^2$ gives
$\dot\theta=-\eta h(1-c)(x^2-v^2)/\abs q^4$. Hence
\[
 M(0)=\begin{pmatrix}1&-C(I)\\0&1\end{pmatrix}.
\]
For all $\delta$, direct differentiation gives
\begin{equation}\label{eq:phase}
 \dot\eta=\delta h(vw_v+cxw_x).
\end{equation}
Let $D_i(\delta)$ denote the integral of $h(vw_v+cxw_x)$ for the
solution starting at the $i$-th coordinate vector of the moving frame.
Then $D_1(0)=D(I)$, $m_{21}=\delta D_1(\delta)$ and
$m_{22}=1+\delta D_2(\delta)$. The determinant gives
\begin{equation}\label{eq:copy}
 \operatorname{tr} M(\delta)-2
 =\delta\big[m_{12}D_1(\delta)+(1-m_{11})D_2(\delta)\big].
\end{equation}
These entries and integrals are uniformly continuous in $\delta$
near zero, uniformly over the words in question. Indeed the initial
states, frequencies and word durations range in a compact set and the
frame and its inverse are uniformly bounded. By \eqref{eq:signs}
the bracket in \eqref{eq:copy} is bounded below by a positive constant
for small $\abs\delta$.

To compare with the slow phase convention, set
$\delta=\varsigma\varepsilon^2$ and $\eta=-\varepsilon\ell$.
For bounded $\varsigma$ and on a single complete word the integral
equations give
\[
 \begin{pmatrix}\theta\\ \ell\end{pmatrix}_{\rm out}
 =\left[I+\varepsilon
 \begin{pmatrix}0&C(I)\\-\varsigma D(I)&0\end{pmatrix}
 +O(\varepsilon^2)\right]
 \begin{pmatrix}\theta\\ \ell\end{pmatrix}_{\rm in}.
\]
Indeed the first row of $M(\delta)$ differs from $(1,-C(I))$
by $O(\delta)$, and $D_1(\delta)=D(I)+O(\delta)$ by variation of
constants over the bounded word. For $\varsigma>0$ the expanding
direction of the displayed generator has $\theta\ell<0$ and the
contracting one has $\theta\ell>0$. We can check the actual signs
without multiplying this approximation over long intervals.

\emph{The first switch.}
Here $h=g$ and $\delta=\varepsilon^2$. All four entries of
$M(\delta)$ are strictly positive on every complete word. The period
at either end is taken to be two copies of the corresponding signed
code period as in \cite[Section~2.4]{X}. The frame returns to itself.
The physical period transfer is therefore conjugate to a product of
strictly positive matrices of determinant one. The product has trace
greater than two, proving \textup{(iii)}.

For each such matrix $\left(\begin{smallmatrix}a_0&b_0\\c_0&d_0
\end{smallmatrix}\right)$ the increment of $Q(\theta,\eta)=\theta\eta$
is
\[
 a_0c_0\theta^2+2b_0c_0\theta\eta+b_0d_0\eta^2 .
\]
This form is positive definite since its determinant is $b_0c_0>0$.
Any nonzero passive solution therefore has strictly increasing $Q$ at
the successive word boundaries. These times go to both infinities,
since elementary durations are bounded below. Decay at both ends
would force both limits of $Q$ to be zero, proving \textup{(iv)}.

\emph{The incoming end of the second switch.}
Here $h=af$ and $\delta=1/a-1<0$. By \eqref{eq:copy} the trace
of the one-word transfer lies strictly between zero and two for small
$\varepsilon$. After one word the active pairs return up to signs, so
$c$ is repeated and the frame is repeated up to a common sign.
The two successive moving-frame matrices coincide. Thus the physical
period transfer is conjugate to $M(\delta)^2$, whose trace is
$(\operatorname{tr} M(\delta))^2-2\in(-2,2)$. This proves \textup{(v)}.
The period used here is a specified sign-restoring period. An arbitrary
multiple of it would require a further check for resonance.
\end{proof}

From now on $\varepsilon$ and hence $a\in(1,2)$ are fixed such that Proposition~\ref{prop:chain} and Lemma~\ref{lem:slow} hold.

\subsection{Marks, sections and reference orbits}
The \emph{low label} of $\gamma_e$ is $F$ for $e=0$ and $F'$ for $e\ge1$. The \emph{high label} is
$G$ for $e\le2$ and $G'$ for $e\ge3$. The first component of the low pair solves
$\ddot x=-\Omega^2cx$ with $c\ge\beta'$. It therefore has zeros, and all of them are simple. On each of $\gamma_0,\dots,\gamma_3$ choose a point $P_e$ at which
$x_{\rm low}=0$. Let $P_4\in\gamma_4$ be the point corresponding to $P_0$ in (i). We call $P_e$ the
\emph{mark} on $\gamma_e$ and denote by $T_e$ a period of $\gamma_e$.
We use the sign-restoring periods from the construction above, with
$T_4=T_0/a$. A change of starting phase conjugates the period matrix.

Near $P_e$ we use the section $x_{\rm low}=0$. There $v_{\rm low}\neq0$ is a smooth function
of the other coordinates, by the energy relation and the sign of $v_{\rm low}$ at
$P_e$. So the coordinates on the section are the pairs of all other labels. The pair $u\in\RR^2$ of the high label is called
\emph{internal}. On a switch there is one more pair $z\in\RR^2$, called \emph{external}.
Near $P_e$ it belongs to the label in $I_e\setminus\supp\gamma_e$, which is about to be introduced, and
near $P_{e+1}$ to the label in $I_e\setminus\supp\gamma_{e+1}$, which has just been removed. The section coordinate
is $y=u$ on a planar edge and $y=(u,z)$ on a switch.

We vary the parameter $\fq$ near $\fq^0$, and we multiply the
frequencies of $F,G,F',G'$ by independent factors $\chi=(\chi_F,\chi_G,\chi_{F'},\chi_{G'})$ near one.

\begin{lemma}[Reference orbits]\label{lem:ref}
There are a compact neighborhood $\mathcal Q$ of $\fq^0$, a compact interval $\mathcal X$
containing $1$ in its interior and constants $\mu\in(0,1)$, $C$ such that the following holds for each edge $0\le e\le3$ and its incident marks,
$\fq\in\mathcal Q$ and $\chi\in\mathcal X^4$. All objects are $C^2$ functions of
$(\fq,\chi)$, although we often suppress $\chi$ in the notation.
\begin{steps}{\roman{enumi}}
\item There is a hyperbolic periodic orbit with the same support as $\gamma_e$, period $T_e(\fq)$ and
mark $P_e(\fq)$, equal to $\gamma_e,T_e,P_e$ for $\fq=\fq^0$ and $\chi=1$.
\item There are section points $P_{e,k}(\fq)$, $k\in\ZZ$, on an orbit of the ideal system with labels
$I_e$, and maps $F_{e,k}(\cdot;\fq)$ defined in a fixed neighborhood of $P_{e,k}(\fq^0)$, with
\[
 F_{e,k}(P_{e,k}(\fq);\fq)=P_{e,k+1}(\fq).
\]
For $k\le-1$ the map $F_{e,k}$ is the return map near $P_e$ after a time close to $T_e$. For $k\ge1$ it is the
return map near $P_{e+1}$ after a time close to $T_{e+1}$. The map $F_{e,0}$ is the flight from the
section near $P_e$ to the section near $P_{e+1}$. The flow time $D_{e,k}(\fq)$ from $P_{e,k}$ to $P_{e,k+1}$ lies in a fixed
compact subinterval of $(0,\infty)$. We call the orbit through these points the \emph{complete ideal connection} $e$.
\item With $P_{e,\infty}:=P_{e+1}$ and $P_{e,-\infty}:=P_e$ (both with external pair zero),
\begin{equation}\label{eq:refdecay}
 \abs{P_{e,k}(\fq)-P_{e,\pm\infty}(\fq)}+\abs{\partial_\fq(P_{e,k}-P_{e,\pm\infty})(\fq)}
 \le C\ee^{-\mu\abs k}\qquad(\pm k\ge0).
\end{equation}
\item The derivative of the return map at $P_e(\fq)$, in each incident system, is block
diagonal in $(u,z)$. Each $2\times2$ block has determinant one and real eigenvalues with
moduli outside $[\ee^{-2\mu},\ee^{2\mu}]$.
\item If $\xi_{k+1}=DF_{e,k}(P_{e,k}(\fq^0);\fq^0)\,\xi_k$ for all $k\in\ZZ$ and
$\sup_k\ee^{-\mu\abs k}\abs{\xi_k}<\infty$, then $\xi=0$.
\item The passive oscillator with the frequency $ag\chi_{G'}$ along both periodic orbits with marks $P_0(\fq)$ and $P_1(\fq)$ has multipliers with moduli outside $[\ee^{-2\mu},\ee^{2\mu}]$. Along the complete ideal connection $e=0$ no nonzero passive oscillator with this frequency tends to zero at both infinities. The passive
oscillator with the frequency $f\chi_F$ along the periodic orbit with mark $P_2(\fq)$ is elliptic.
\end{steps}
\end{lemma}

\begin{proof}
Consider first $\fq=\fq^0$ and $\chi=1$. The system \eqref{eq:ideal} is Hamiltonian with
Hamiltonian $\frac12[\sum v_i^2+M_{\beta'}(\sum x_i^2)]$ and symplectic form
$\sum_i\Omega_i^{-1}\dd x_i\wedge\dd v_i$. On the section $x_{\rm low}=0$ in an
energy surface this form restricts to the sum over the other pairs, and return maps preserve
it. In the two-mode system the return map at $P_e$ therefore has a derivative of determinant one.
It is hyperbolic, so its eigenvalues are real with moduli different from one. In a three-mode
system the external pair satisfies $\dot x=\Omega v$, $\dot v=-\Omega cx$, where $c$ depends on
the external pair only through $x^2$. Hence the external output of a return is a matrix depending on
$(u,z)$ applied to $z$, and the internal output is even in $z$. At $z=0$ both off-diagonal blocks of the
derivative vanish. The external block is the transfer matrix of the linear equation along
$\gamma_e$ over one period, which has determinant one. Its eigenvalues have moduli different from
one because $\gamma_e$ is hyperbolic in the system $I_e$ or $I_{e-1}$. This is (iv).

The orbit $\Gamma_e$ approaches $\gamma_e$ with an asymptotic phase as $\tau\to-\infty$ and
$\gamma_{e+1}$ as $\tau\to+\infty$. It therefore crosses the section near $P_e$ along a sequence of
points tending to $P_e$ backward in time, at time differences tending to $T_e$, and similarly near $P_{e+1}$ forward in
time. Choose one such crossing on each side, far enough in the tails, call them $P_{e,0}$ and
$P_{e,1}$, and number the others consecutively. Hyperbolicity gives the exponential
convergence.

For nearby $(\fq,\chi)$ the periodic orbits persist inside their own two-mode systems by the
implicit function theorem, since $1$ is not an eigenvalue of the return derivative. They remain
periodic orbits of the incident systems with zero external pair when present. The local stable and
unstable manifolds at the marks are $C^2$ in $(\fq,\chi)$, by the usual theorem on invariant manifolds of maps depending on a parameter. By transversality the intersection
along the flight persists and depends on $(\fq,\chi)$ in a $C^2$ way. To get \eqref{eq:refdecay} we use coordinates $w$ on the local stable manifolds in which the mark is $w=0$. The return map is $w\mapsto\phi_\fq(w)$ with $\phi_\fq(0)=0$, and $\abs{D\phi_\fq}\le\ee^{-\mu'}$ in a suitable norm. Hence
$\abs{w_k}\le C\ee^{-\mu'k}$, and
$\partial_\fq w_{k+1}=D\phi_\fq(w_k)\partial_\fq w_k+O(\abs{w_k})$ gives $\abs{\partial_\fq w_k}\le C(1+k)\ee^{-\mu'k}$. The same holds for the unstable manifolds. So \eqref{eq:refdecay} holds after decreasing $\mu$ and shrinking $\mathcal Q,\mathcal X$.

To prove (v), put $A_k=DF_{e,k}(P_{e,k}(\fq);\fq)$.
First fix the original parameters. A bounded solution of
$\xi_{k+1}=A_k\xi_k$ is tangent to the stable manifold on the
positive tail. Indeed, flatten this manifold to $\{s=0\}$ in local
coordinates $(r,s)$ at the mark. Along it the normal component of
the variational equation evolves independently of the tangential
component. The limiting normal block is expanding. In an adapted
norm its inverse, and hence the inverse of every sufficiently late
normal block, has norm at most some $\lambda<1$. Iteration backwards
from arbitrarily late indices forces the normal component to vanish.
Apply the same argument to the inverse return on the negative tail.
After transport to the same section, the two tangent spaces have
trivial intersection by transversality and their complementary
dimensions. Thus the bounded solution vanishes.

There is consequently a constant $D$ such that every bounded
sequence $z$ satisfies
\[
 \norm{z}_\infty\le D\sup_{k\in\ZZ}\abs{z_k-A_{k-1}z_{k-1}} .
\]
Otherwise take sequences of norm one with residuals tending uniformly
to zero and choose an index in each where the norm exceeds $1/2$.
For bounded indices, a diagonal subsequence would give a nonzero
bounded solution of the original recursion. For indices tending
to either infinity, translate each chosen index to zero before
extracting. The limiting recursion then has a constant hyperbolic
matrix, which also excludes a nonzero bounded two-sided solution.
By \eqref{eq:refdecay} and continuity of the return derivatives,
the matrices vary continuously in the supremum norm over $k$.
Absorbing the perturbation gives the estimate with $2D$ throughout
a smaller parameter neighborhood, for all four edges.

Finally take $w_k=\ee^{-\mu\abs k}$ and $z_k=w_k\xi_k$. The residual
is $(w_k-w_{k-1})\xi_k$, of norm at most
$(\ee^\mu-1)\abs{z_k}$. Decrease $\mu$ so that
$2D(\ee^\mu-1)<1$. The estimate forces $z=0$, proving (v).

For $(\fq^0,1)$ the statements in (vi) are contained in Lemma~\ref{lem:slow}. The transfer over a period depends continuously on $(\fq,\chi)$, and hyperbolicity and ellipticity are open conditions. The passive oscillator with frequency $ag\chi_{G'}$ is hyperbolic also along the orbit with mark $P_1(\fq)$. So its solutions along the complete ideal connection $e=0$ that tend to zero at one end form a line, and by \eqref{eq:refdecay} the two lines at the node
$P_{0,0}(\fq)$ depend continuously on $(\fq,\chi)$. They are different for $(\fq^0,1)$ and hence for nearby parameters. So (vi) holds after decreasing $\mu$ and shrinking $\mathcal Q,\mathcal X$ again.
\end{proof}

\subsection{Passive oscillators along reference orbits}
Let $c_{e,k}(\tau;\fq)$, $0\le\tau\le D_{e,k}(\fq)$, be the coefficient $c$ along the ideal arc from $P_{e,k}(\fq)$ to
$P_{e,k+1}(\fq)$. For $\rho>0$ let $\Uu_{e,k}(\rho;\fq)$ be the transfer matrix of the passive oscillator \eqref{eq:passive} over
this arc. Let $U_e(\rho;\fq)$ be the
transfer over one period of the periodic orbit with mark $P_e(\fq)$. By \eqref{eq:refdecay},
for $\rho$ in a compact subset of $[0,\infty)$,
\begin{equation}\label{eq:Udecay}
 \abs{\Uu_{e,k}(\rho;\fq)-U_e(\rho;\fq)}\le C\rho\,\ee^{-\mu\abs k}\ (k\le-1),\qquad
 \abs{\Uu_{e,k}(\rho;\fq)-U_{e+1}(\rho;\fq)}\le C\rho\,\ee^{-\mu k}\ (k\ge1),
\end{equation}
with $C$ depending on the compact set. Indeed the section times and the coefficients pulled back to $[0,1]$
differ from their periodic limits by $O(\ee^{-\mu|k|})$ by smooth
dependence and \eqref{eq:refdecay}. Subtract the integral equations for
the two fundamental matrices on $[0,1]$. Their generators differ by
$O(\rho\ee^{-\mu|k|})$, and Gronwall's inequality gives the same bound
for the matrices. The same argument at fixed period index gives a
Lipschitz bound $C\rho|\fq-\tilde\fq|$ for a change in the parameters. The external block of a switch at a mark is the matrix $U$ for the external label.

\section{The infinite chain}\label{sec:setup}

\subsection{Modal form of the equation}
For $\omega\in\NN$, $\omega\ge1$, let $x_\omega=\omega\hat w(\omega)$ and $v_\omega=\dot{\hat w}(\omega)$. Then
$w$ solves $w_{tt}+2\sqrt\beta\,\gamma(A^{1/2})w_t+(\beta+\norm{A^{1/2}w}^2)Aw=0$ if and only if
\begin{equation}\label{eq:modal}
 \dot x_\omega=\omega v_\omega,\qquad \dot v_\omega=-\omega\,c\,x_\omega-2\sqrt\beta\,\gamma(\omega)v_\omega,\qquad
 c(t)=\beta+\sum_\omega x_\omega(t)^2 .
\end{equation}
For a finite set of modes the energy satisfies
\[
 \cT=\sum_\omega v_\omega^2+M_\beta\Big(\sum_\omega x_\omega^2\Big),
 \qquad \dot{\cT}=-4\sqrt\beta\sum_\omega\gamma(\omega)v_\omega^2.
\]
The change $u(t)=\beta^{-1/2}w(\beta^{-1/2}t)$ gives \eqref{eq:main}
with $m(s)=1+s$. Thus the two initial coefficients are multiplied by
$\beta^{-1/2}$ and $\beta^{-1}$ respectively, and the lifetime by
$\sqrt\beta$. At $\gamma=0$ we recover \eqref{eq:string}.
Only the frequencies introduced below are used. All other modes are zero.

\subsection{Labels, edges and frequencies}
Let $R\ge1$ be a large parameter and put
\[
 \lambda_j=Ra^j\qquad(j\ge0).
\]
The labels are $i=(l,d)$ with $l=0,1,2,\dots$ and $d\in\{F,G\}$. We also write $F_l,G_l$ for
them. The edges are numbered by $m=0,1,2,\dots$ and we write
\[
 m=4j(m)+e(m),\qquad e(m)\in\{0,1,2,3\}.
\]
The number $j(m)$ is called the generation of $m$. Edge $m$ is a copy of the connection $\Gamma_{e}$, $e=e(m)$,
in which $F,G,F',G'$ are replaced by $F_j,G_j,F_{j+1},G_{j+1}$, $j=j(m)$, reflected by the $j$-th power $r^j$ of the
reflection in Proposition~\ref{prop:chain}(i), acting on $F_j,F_{j+1}$ by $r_F^j$ and on
$G_j,G_{j+1}$ by $r_G^j$. Mark $m$ is the mark at the start of edge $m$. By
Proposition~\ref{prop:chain}(i) and the choice of $P_4$, the mark at the end of edge $m$ is mark
$m+1$, also when $m+1$ is divisible by four. By uniqueness of the persisting orbits in Lemma~\ref{lem:ref}(i) this remains true for all parameters
$\fq\in\mathcal Q$ and for frequencies multiplied by factors in $\mathcal X$, if each label has one factor.
Let $\act(m)$ be the set of the two or three labels of edge $m$. Thus
\begin{equation}\label{eq:act}
\begin{array}{c|cccc}
 m&4j&4j+1&4j+2&4j+3\\\hline
 \text{orbit at mark }m&F_j,G_j&F_{j+1},G_j&F_{j+1},G_j&F_{j+1},G_{j+1}\\
 \act(m)&F_j,G_j,F_{j+1}&F_{j+1},G_j&F_{j+1},G_j,G_{j+1}&F_{j+1},G_{j+1}
\end{array}
\end{equation}
and $F_l\in\act(m)$ if and only if $4l-4\le m\le4l$, while $G_l\in\act(m)$ if and only if $4l-2\le m\le4l+2$.
A label $i=(l,d)$ with $l\ge1$ is \emph{introduced} on the edge $m_i^{\iin}$, equal to $4l-4$ for $F_l$ and to
$4l-2$ for $G_l$. Every label is \emph{removed} on the edge $m_i^{\oout}$, equal to $4l$ for $F_l$ and to $4l+2$ for
$G_l$. On all other edges with $i\in\act(m)$ it belongs to both end orbits. The label is
\emph{passive} on the edges $m<m_i^\iin$ (its past) and $m>m_i^\oout$ (its future).

The frequencies are chosen as follows. Take numbers $\varpi$ and $\chi_l$, $l\ge0$, near one, which will be fixed in
Lemma~\ref{lem:factors}, such that $\chi_l,\varpi\chi_l\in\mathcal X$, and put
\begin{equation}\label{eq:Omega}
 \Omega_{F_l}=a^lf\chi_l,\qquad \Omega_{G_l}=a^lg\varpi\chi_l,\qquad
 \omega_i=\text{the integer nearest to }R\,\Omega_i .
\end{equation}
Choose the continuations in Lemma~\ref{lem:ref} using only the
frequencies of the corresponding support for a periodic orbit and
those of $I_e$ for a connection. The equations in those subsystems
do not involve the other frequencies, and local uniqueness holds
in the fixed sections, also for the continued transverse intersection.
At the mark $4j$ the two frequencies in generation-$j$ time are
$\chi_j(f,\varpi g)$. Up to reflection the continued marked orbit is
therefore the one with frequencies $(f,\varpi g)$ evaluated at
$\chi_j\tau$. This follows first for the nominal orbit and then
throughout a sufficiently small parameter box by local uniqueness.
Writing $c_*(\cdot;\fq),T_*(\fq)$ for the coefficient and period
of the latter orbit, we have
\begin{equation}\label{eq:cbar}
 \frac{\chi_j}{T_*(\fq)}
 \int_0^{T_*(\fq)/\chi_j}c_*(\chi_j\tau;\fq)\dd\tau
 =\frac1{T_*(\fq)}\int_0^{T_*(\fq)}c_*(s;\fq)\dd s
 =:\bar C(\fq).
\end{equation}
This mean is independent of $j$ and Lipschitz in $\fq$, uniformly
over the factor box. The identity concerns the ideal active
frequencies. The change in the active dynamics due to rounding will
be included in \eqref{eq:Tframe}.

On the edges of generation $j$ we use the time $\tau=\lambda_jt$. The relative frequencies there are
\begin{equation}\label{eq:rho}
 \rho_i=\omega_i/\lambda_j,\qquad \rho_i^0=\Omega_i/a^j,\qquad \abs{\rho_i-\rho_i^0}\le 1/(2\lambda_j),\qquad
 C^{-1}a^{l-j}\le\rho_i\le C\,a^{l-j}.
\end{equation}
Objects of Lemma~\ref{lem:ref} for $e=e(m)$ and the factors of $F_j,G_j,F_{j+1},G_{j+1}$, reflected
by $r^j$, are denoted by $P_{m,k}(\fq)$, $F_{m,k}(\cdot;\fq)$, $D_{m,k}(\fq)$, $c_{m,k}(\cdot;\fq)$,
$\Uu_{m,k}(\rho;\fq)$, and those at the marks by $P_m(\fq)$, $U_m(\rho;\fq)$. At a mark incident with an edge of generation $j$ we always express
the period, coefficient and passive frequency in the time unit of
that edge. For $m=4j+4$, with superscripts recording the time unit,
\[
 T_m^{[j]}=T_m^{[j+1]}/a,\qquad
 c_m^{[j]}(\tau)=c_m^{[j+1]}(a\tau),\qquad
 U_m^{[j]}(a\rho;\fq)=U_m^{[j+1]}(\rho;\fq).
\]
This convention applies to $U_{m+1}$ on edge $m$ as well as to the
two matrices in a hyperbolicity test. Both the period transfer
and $T\rho$ are independent of the choice of time unit.
The internal block is unchanged under the simultaneous coordinate
changes associated with a reflection, since the high pair transforms
by a scalar sign. The superscripts $\inn$ and $\ext$ denote internal and external components.

\subsection{Waiting times and the construction target}\label{sec:waits}
Fix $\alpha=\mu/4$. Choose constants $0<L<U$ with
$La^l\le\Omega_i\le Ua^l$ uniformly on the factor box for $i=(l,d)$.
Fix $C_a\ge 2+aU$ so that all frequencies of generation $l$ are at most
$C_a\lambda_l$, and all frequencies active on an edge of generation $j$
are at most $C_a\lambda_j$. The slack includes the rounding and the
spectral intervals used later.

\begin{definition}\label{def:adm}
Let $\gamma:[0,\infty)\to[0,\infty)$ be a function and let $\theta\in(0,1)$. \emph{Admissible sequences} for $\gamma$ are numbers $\Up_j,S_j,H_j\ge1$, $j\ge0$, given for every large $R$, such that
\begin{align}
 &\Up_j\le\Up_{j+1}\le a\Up_j,\qquad S_j\le S_{j+1}\le a^\theta S_j,\qquad S_j\le H_j\le H_{j+1},\label{H1}\tag{H1}\\
 &\Up_j\ge1+\sup\{\gamma(\lambda):0\le\lambda\le C_a\lambda_j\},\qquad S_j\ge\Up_j+(\log\lambda_j)^2,\label{H2}\tag{H2}\\
 &\textstyle\sum_jH_j\Up_j/\lambda_j=o(1)\quad(R\to\infty).\label{H3}\tag{H3}
\end{align}
\end{definition}

Write
\begin{equation}\label{eq:vr}
 \vr_j=\Up_j/\lambda_j,\qquad
 D_R=\sum_{j\ge0} H_{j+1}\vr_j .
\end{equation}
Here $\vr_j$ bounds perturbations. The physical time unit is $\lambda_j^{-1}$.
For each fixed family satisfying \eqref{H1}--\eqref{H3}, as $R\to\infty$,
\begin{equation}\label{eq:cons}
 \lambda_j^{-1}\le\vr_j,\qquad a^{-1}\vr_j\le\vr_{j+1}\le\vr_j,\qquad
 D_R\le a\sum_{j\ge1}H_j\vr_j=o(1).
\end{equation}
Consequently
\begin{equation}\label{eq:Hsmall}
 \Up_j\le S_j\le H_j\le\lambda_j,\qquad
 \sup_j H_j\vr_j\le D_R,\qquad
 H_{l+K+1}\vr_l\le a^K D_R\quad(l,K\ge0)
\end{equation}
for large $R$. The threshold may depend on the fixed family of waits.
It is independent of the number of stages.

\begin{proposition}\label{prop:blow}
Fix a family satisfying \eqref{H1}--\eqref{H3} for $\gamma$ and
fix $\varepsilon>0$. There is $R_0$ such that for every $R\ge R_0$
there are pairwise distinct integers $\omega_{l,d}$, $l\ge0$, $d\in\{F,G\}$, with
$(L/2)\lambda_l\le\omega_{l,d}\le C_a\lambda_l$ and real data $u_0,u_1$ on $(0,\pi)$ with
\begin{equation}\label{eq:coeff}
 \abs{\hat u_0(n)}+\abs{\hat u_1(n)}\le C\ee^{-\mu H_{l-1}}\quad\text{for }n=\omega_{l,d},\ l\ge1,\ (l,d)\ne(1,F),
\end{equation}
and $\hat u_0(n)=\hat u_1(n)=0$ if $n$ is none of the numbers $\omega_{l,d}$, such that the real Dirichlet solution for $m(s)=1+s$ is smooth on
$[0,T)\times[0,\pi]$ for some $0<T<\infty$ and satisfies
\eqref{eq:blow} for every positive excess order. For every such damping
there is no strong limit in $D(A^{1/2})\times L^2$ at $T$.
The same solution can be taken to satisfy
\[
 T<\varepsilon,\qquad
 4\int_0^T\sum_{n\ge1}\gamma(n)\abs{\partial_t\hat u(n,t)}^2\dd t
 <\varepsilon .
\]
\end{proposition}

Here $R_0$ may depend on the family and on $\varepsilon$. In particular,
\eqref{H3} prescribes no common rate over different families.
Only the values of $\gamma$ at positive integers enter the equation
on the string. For this proposition we may extend those values by zero
off the positive integers to obtain a Borel multiplier. The bound in
\eqref{H2} remains valid and no monotonicity of $\gamma$ is required.

The proof takes us through Section~\ref{sec:limit}.
At zero damping take $\Up_j=1$, $\theta=1/2$ and $S_j=\sqrt{\lambda_j}$.
The only requirements on the long waits are then
\begin{align}
 &S_j\le H_j\le H_{j+1}\qquad(j\ge0),\label{W1}\tag{W1}\\
 &\textstyle\sum_jH_j/\lambda_j=o(1).\label{W2}\tag{W2}
\end{align}
Indeed $1+(\log\lambda)^2\le\sqrt\lambda$ eventually. In this case
$D_R=a\sum_{j\ge1}H_j/\lambda_j$. In both versions the successive
ratios $H_{j+1}/H_j$ may be unbounded. At mark zero the solution
starts halfway through the stay, with about $H_0$ periods left.
At the later marks $4j$, $j\ge1$, it spends about $2H_j$ periods
near the orbit, and at the other three marks of each generation
about $2S_j$ periods each. We put
\begin{equation}\label{eq:hm}
 h_m=H_{j(m)}\ \text{ if }e(m)=0,\qquad h_m=S_{j(m)}\ \text{ if }e(m)\in\{1,2,3\}.
\end{equation}
Put
\begin{equation}\label{eq:eps}
 \ve_l=\ee^{-\alpha S_l/4}.
\end{equation}
Since $S_l\ge(\log\lambda_l)^2$, for each fixed $q\ge1$ the summands below are eventually bounded by $\lambda_l^{-2}$ and we have,
\begin{equation}\label{eq:epssmall}
 \sum_{l\ge0}\lambda_l^{\,q}\,\ve_l^{1/q}=o(1),\qquad
 \ee^{-(\alpha/q)S_j}\le\vr_j^{\,q}\ \text{ for all }j\ \text{ if }R\ge R(q).
\end{equation}
The number $\ve_l$ will bound the amplitude of the labels of generation $l$ while
they are passive. For the initial values we shall get the much smaller bound $\ee^{-\mu H_{l-1}}$, see Lemma~\ref{lem:zeta}.

\subsection{Nodes}
For each mark $m\ge0$ put $n_m^-=\lceil h_m\rceil$ and let
\[
 n_m^+\in\{n_m^-,\,n_m^-+1,\dots,n_m^-+W\},
\]
where the integer $W$ is fixed in Section~\ref{sec:bands}. The numbers $n_m^+$ are chosen one after the other during the
construction. We call the choices with these restrictions \emph{admissible}. The nodes of edge $m$ are the pairs $(m,k)$ with
\[
 -n_m^+\le k\le1+n_{m+1}^- .
\]
Node $(m,k)$ stands for the reference point $P_{m,k}$. For $m\ge1$
we identify the last node of edge $m-1$ with the first node of edge $m$.
This common node is the \emph{middle} $C_m$ of the stay at mark $m$.
It separates the incoming $n_m^-$ returns from the outgoing $n_m^+$
returns. We set $C_0=(0,-n_0^+)$ and retain only the outgoing half
there. The nodes $(m,0)$ and $(m,1)$ are the \emph{cuts} of edge $m$. We number all nodes chronologically by $s=0,1,2,\dots$,
write $s=(m,k)$, and denote the number of $C_m$ by $s_m$. We put $j(s)=j(m)$ for the nodes $s=(m,k)$ of
edge $m$ other than its last one, so that $j(s_m)=j(m)$. The step from $s$ to $s+1$ is called a return or a flight as in
Lemma~\ref{lem:ref}(ii). Let $d_s$ be the distance of $s=(m,k)$ from the nearest cut of its edge, namely
$d_s=-k$ for $k\le0$ and $d_s=k-1$ for $k\ge1$. At $C_m$ with $m\ge1$ there are two distances, one for each edge.

The incoming half of the long stay at the mark $4j+4$ belongs to the edge $4j+3$ of generation $j$. So for large $R$ the number of nodes in generation $j$ is at least $8S_j$ and at most $CH_{j+1}$. By \eqref{eq:Hsmall}
\begin{equation}\label{eq:sumrho}
 \sum_s\vr_{j(s)}\le C\sum_jH_{j+1}\vr_j=o(1),
\end{equation}
where the first sum extends over all nodes. The number of nodes in the generations $0,\dots,j$ is at most $C\sum_{j'\le j+1}\lambda_{j'}\le C\lambda_j$.

\subsection{Bands and the choice of the factors}\label{sec:bands}
Let $K\ge1$ be an integer. For $i=(l,d)$ the \emph{past band} is the set of edges
$m$ with $\max(0,4(l-K))\le m<m_i^\iin$ and the \emph{future band} is the set of edges with
$m_i^\oout<m<4(l+K+1)$. A band may be empty. The \emph{inner end} of a band is the middle $C_{m_i^\iin}$
or $C_{m_i^\oout+1}$ respectively, and the \emph{outer end} is the opposite end. The \emph{marks of a band} are the marks at both ends of its edges.
We fix $K\ge\max\{2,K_0\}$, with $K_0$ from Lemma~\ref{lem:far}, so large that
\begin{steps}{K\arabic{enumi}}
\item two labels whose generations differ by more than $K$ have a frequency ratio outside $[\frac12,2]$,
\item $C_1a^{-K}\le\alpha/64$, $C_2a^{-(1-\theta)(K+1)}\le(1-a^{-(1-\theta)})\,\alpha/32$, and $\rho_i\le\rho_*$ on all edges of generation $j>l+K$, where
$C_1$ and $\rho_*,C_2$ are the constants of Lemmas~\ref{lem:far} and \ref{lem:old} below.
\end{steps}
These constants depend only on the finite chain and on $\mathcal X$, not on the numbers $\varpi,\chi_l$ chosen next. Let $\mathcal X_1$ be a compact interval that contains $1$ in its interior and satisfies $\mathcal X_1\cdot\mathcal X_1\subset\mathcal X$.

\begin{lemma}[Factors]\label{lem:factors}
Let $p$ be an integer greater than $2K+6$. There are $\varpi\in\mathcal X_1$ and numbers $\chi_l\in\mathcal X_1$, periodic in $l$ with period $p$,
such that the following holds for the parameter $\fq^0$ and the frequencies \eqref{eq:Omega}.
\begin{steps}{F\arabic{enumi}}
\item There is $c_K>0$ with $\abs{\Omega_i-\Omega_{i'}}\ge c_K\Omega_i$ for all $i\ne i'$.
\item If $m$ is a mark of a band of $i$, then the trace of the period transfer
$U_m(\rho_i^0;\fq^0)$ is not in $\{2\cos(\pi q):q\in\mathbb Q\}$.
\item If $m$ is an edge of a band of $i$ and $U_m(\rho^0_i;\fq^0)$, $U_{m+1}(\rho_i^0;\fq^0)$ are both
hyperbolic, then no nonzero solution of the passive equation \eqref{eq:passive} along the
complete ideal connection $m$ tends to zero at both infinities.
\end{steps}
\end{lemma}
\begin{proof}
Use the open parameter box in logarithmic coordinates
$t_r=\log\chi_r$ ($0\le r<p$) and $v=\log\varpi$,
with subscripts of $t$ read modulo $p$. We use lines in this box
along which the active frequencies are fixed and $\rho_i^0$ is a
positive constant times the exponential of the line parameter.
At a mark we take only its two supported labels as active.
On an edge we take the union of the supports of its two ends.

We justify the exceptional-set argument. On each such line the
coefficient of the ideal periodic orbit or connection is fixed.
For a positive periodic coefficient $c$ of period $T$, successive
integration of \eqref{eq:passive} gives an entire series in $\rho$
for its transfer. The trace is
\[
 2-\rho^2 T\int_0^T c(\tau)\dd\tau+O(\rho^4).
\]
Indeed the two diagonal terms of order two are the negatives of the
integrals of $(T-\tau)c(\tau)$ and $\tau c(\tau)$, and odd products
of the off-diagonal generators have zero trace. Each exceptional
trace level thus has a discrete preimage, so (F2) excludes at most
countably many points on the line.

For (F3), a solution tending to zero at a hyperbolic end decays
exponentially there. To see this, diagonalize the limiting period
matrix in the direction towards that end. The consecutive matrices
converge to $\diag(g,g^{-1})$, $|g|>1$, by \eqref{eq:Udecay},
using inverse matrices at the negative end. Far enough out, the
cone $|z_1|\ge |z_2|$ is invariant and $|z_1|$ grows there by a
fixed factor greater than one. A decaying nonzero solution stays
outside that cone, where $|z_2|$ contracts by a fixed factor less
than one. The times between crossings are bounded above and below
and the transfers on each arc are bounded, giving exponential decay
in continuous time.

If $X_i$ are the first components of such two-sided solutions at
distinct positive frequencies $\rho_i$, then
\[
 (X_1\dot X_2-\dot X_1X_2)^{\cdot}
   =(\rho_1^2-\rho_2^2)cX_1X_2 .
\]
The boundary terms vanish at both ends, so these functions are
nonzero and orthogonal in the separable space $L^2(\RR,c\dd\tau)$.
Consequently (F3) also excludes at most countably many points
on the line.

For completeness, the trace exclusions are countable unions of
relatively closed sets. In (F3), normalize the passive data $z$ to
unit length at the first cut and write $L(\tau)$ for the transfer
from there, in either time direction. For each integer $N\ge1$,
the conditions
$|L(\tau)z|\le N\exp(-|\tau|/N)$ for all rational $\tau$ are
relatively closed in the product of the parameter box and the unit
circle. This follows by continuous dependence on every compact time
interval. The projection to the parameter box is relatively closed
by compactness of the circle. The union over $N$, intersected with
the open set of hyperbolicity at both ends, gives the bad set by
the preceding decay argument and continuity in time. We can thus
apply Fubini's theorem along every family of parallel lines above.

We now list the directions. For a band mark or edge of generation
$j$, the spectator generation $l$ satisfies $|l-j|\le K+1$.
Thus the residue of $l$ cannot equal that of a different generation
in $\{j,j+1\}$ since $p>2K+6$. If no active label has generation
$l$, vary $t_l$ alone. By \eqref{eq:act}, the remaining cases are
as follows.
\begin{points}
\item For $F_l$ the two exceptional marks are $4l+1,4l+2$ and the
two exceptional edges are $4l+1,4l+2$. The first mark is hyperbolic
by Lemma~\ref{lem:ref}(iv). At the second vary $t_l$ and $v$ at
rates $1$ and $-1$. The active factors $\chi_{l+1}$ and
$\varpi\chi_l$ are fixed. This mark is elliptic by
Lemma~\ref{lem:ref}(vi), so neither edge has two hyperbolic ends.
\item For $G_l$ with $l\ge1$ the exceptional marks are $4l-3,4l-2$
and the exceptional edges are $4l-4,4l-3$. Mark $4l-2$ is
hyperbolic by Lemma~\ref{lem:ref}(iv). At mark $4l-3$ and on
edge $4l-3$, vary $t_{l-1}$ and $v$ at rates $-1$ and $1$.
This fixes $\chi_l$ and $\varpi\chi_{l-1}$ and varies the
passive factor $\varpi\chi_l$. On edge $4l-4$ the required
nondecay is precisely Lemma~\ref{lem:ref}(vi).
\end{points}
Thus all the exclusions in (F2) and (F3) together have measure
zero. Coincidences of distinct frequencies in (F1) are possible
only for an index difference at most $K$ by (K1). For distinct
generations in that range the two logarithmic coordinates are
different. In a single generation the two letters have different
coefficients of $v$. Hence each coincidence lies in a proper affine
hyperplane. Choose one parameter vector outside the union of these
null sets. For a generation difference at most $K$ the normalized
gap $|\Omega_i-\Omega_{i'}|/\max(\Omega_i,\Omega_{i'})$ assumes
only finitely many positive values by periodicity. For larger
differences it is at least $1/2$ by (K1). This proves (F1).
\end{proof}

Recall the uniform constants $L,U$ in Section~\ref{sec:waits}. We can impose
(K1) uniformly for the ideal and perturbed frequencies by choosing
$K$ with $(L/2)a^{K+1}>4U$ and then taking $R$ large. Indeed, for
any fixed $D\ge1/2$ and $|\omega_i-R\Omega_i|\le D$,
\[
 (L/2)\lambda_l\le\omega_i\le 2U\lambda_l,\qquad
 |\omega_i-\omega_{i'}|\ge R c_K\max(\Omega_i,\Omega_{i'})-2D
 \quad(i\ne i').
\]
For $R c_K L>2D$ these frequencies are distinct. The relative
frequencies have an error at most $D/\lambda_j$ on generation $j$.
An ideal type records $e(m)$, $j(m)$ modulo $p$, the parity of
$j(m)$, $l-j(m)$ and $d$. Its range in the bands is finite.
Only the ideal objects are functions of the type. The rounding
errors are kept in the perturbation estimates.
By (F2) each mark of a band of $i$ is either \emph{hyperbolic} or \emph{elliptic}
for $i$. In the elliptic case the rotation angle at $\fq^0$ is not a rational multiple of $\pi$. The mark at the inner
end is always hyperbolic, by Lemma~\ref{lem:ref}(iv), because the period transfer there is the external block of the
adjacent switch. Moreover, by Lemma~\ref{lem:ref}(iv) and (vi),
\begin{equation}\label{eq:longhyp}
 \text{the multipliers of $F_l$ and of $G_l$ at the mark $4l-4$ have moduli outside $[\ee^{-2\mu},\ee^{2\mu}]$ for all }\fq\in\mathcal Q .
\end{equation}
Here $l\ge1$. This is the last long stay before these labels are introduced. Finally put
\[
 W=4K+6 .
\]
If a mark $m$ belongs to a band of $(l,d)$, then $\abs{l-j(m)}\le K+1$. Hence
at most $W$ labels have a band containing a given mark.

\section{Arcs of the full system}\label{sec:arcs}

\subsection{Equations on one edge}
Fix an edge $m$ of generation $j$. In the time $\tau=\lambda_jt$
the system \eqref{eq:modal} reads
\begin{equation}\label{eq:full}
\begin{aligned}
 x_i'&=\rho_i v_i,\qquad v_i'=-\rho_i c x_i-2\dm_i v_i,
       \qquad c=\beta+\sum_i x_i^2,\\
 \rho_i&=\omega_i/\lambda_j,\qquad
 \dm_i=\sqrt\beta\,\gamma(\omega_i)/\lambda_j .
\end{aligned}
\end{equation}
A duration $D$ in this equation corresponds to time $D/\lambda_j$
in \eqref{eq:modal}. The error scale is $\vr_j=\Up_j/\lambda_j$.
All reference systems of Section~\ref{sec:input} remain undamped.
By \eqref{H1}--\eqref{H3}, the choice of $C_a$ and \eqref{eq:rho},
for $i=(l,d)$ we have
\begin{equation}\label{eq:dm}
\begin{aligned}
 &0\le\dm_i\le\Up_l/\lambda_j,\qquad
 \dm_i\le\vr_j\quad(l\le j\ \text{or }i\in\act(m)),\\
 &\dm_i\le C_K\vr_j\quad(l\le j+K+1),\qquad
 \vk_i:=\dm_i/\rho_i=\sqrt\beta\,\gamma(\omega_i)/\omega_i
            \le C\vr_l=o(1).
\end{aligned}
\end{equation}
In particular $\vk_i$ is independent of the edge.
For a fixed coefficient $c$ and a pair of frequency $\rho$ and
damping $\dm$ in \eqref{eq:full}, the reduced pair
$(\xi,\upsilon)=\ee^{\dm\tau}(x,v)$ solves
\begin{equation}\label{eq:reduced}
 \xi'=\rho\upsilon+\dm\xi,\qquad
 \upsilon'=-\rho c\xi-\dm\upsilon .
\end{equation}
This system has trace zero. With $\vk=\dm/\rho$ and $Y=\upsilon+\vk\xi$
we obtain
\begin{equation}\label{eq:form}
 \xi'=\rho Y,\qquad Y'=-\rho(c-\vk^2)\xi,\qquad
 \bigl((c-\vk^2)\xi^2+Y^2\bigr)'=c'\xi^2 .
\end{equation}

\subsection{States and arcs}
A \emph{state} is a family $\bZ=(Z_i)$ of real pairs $Z_i=(x_i,v_i)$
of finite support. Its energy satisfies
\[
 \cT(\bZ)=\sum_i v_i^2+M_\beta\Bigl(\sum_i x_i^2\Bigr),\qquad
 \cT'=-4\sum_i\dm_i v_i^2\quad\text{along \eqref{eq:full}}.
\]
The labels in $\act(m)$ are active and the others are passive.
In sums over these sets we use the subscripts $\rm act$ and $\rm pas$.
Put
\begin{equation}\label{eq:q}
\begin{aligned}
 X&=\sum_{\rm pas}x_i^2,\qquad V=\sum_{\rm pas}v_i^2,\qquad
 \fq(\bZ)=\bigl(\beta+X,\cT(\bZ)-V-M_\beta(X)\bigr),\\
 \sigma(\bZ)&=\sum_{\rm pas}\rho_i\abs{Z_i}^2 .
\end{aligned}
\end{equation}
The identity $M_\beta(r+X)=M_{\beta+X}(r)+M_\beta(X)$ gives
the active energy relation in \eqref{eq:ideal} with
$\fq=(\beta',E')=\fq(\bZ)$.

A \emph{state at the node} $(m,k)$ lies on the section used at
$P_{m,k}$. It is specified by the active section coordinate $y$,
the passive pairs and the number $\cT(\bZ)$. Indeed $x_{\rm low}=0$ and
\[
 v_{\rm low}=\vartheta
 \left(E'-M_{\beta'}\Bigl(\sum_{\rm act}x_i^2\Bigr)
          -\sum_{i\in\act(m),\ i\ne{\rm low}} v_i^2\right)^{1/2},
\]
where $\vartheta$ is the sign at the reference crossing. The reference
low velocities are bounded away from zero by transversality,
\eqref{eq:refdecay} and compactness. Thus the root is a smooth
function of $(y,\fq)$ with uniform bounds in a fixed neighborhood.
At a middle the two sections use the same low label and sign.
They recover the same velocity from the full energy.

For $p=2,4$ write
$N_p(\bZ)=\sum_{i=(l,d)\notin\act(m)}\lambda_l^p\abs{Z_i}^2$.
We restrict attention to states with
\begin{equation}\label{eq:near}
 \abs{y-P_{m,k}(\fq^0)}\le r_0,\qquad
 \abs{\cT(\bZ)-E}\le r_0,\qquad N_4(\bZ)\le r_0^2 ,
\end{equation}
where $r_0>0$ is small enough that $\fq(\bZ)\in\mathcal Q$.
The \emph{arc} issued from such a state follows \eqref{eq:full}
until it reaches the next section at a time near $D_{m,k}(\fq^0)$.
Write $D$ for its duration, $c$ for its coefficient and
$G_{m,k}(\bZ)$ for the final section coordinate. Its energy loss is
\[
 \loss(\bZ)=4\int_0^D\sum_i\dm_i v_i(\tau)^2\dd\tau .
\]
For every passive label, including those with $Z_i=0$, let
$T_i(\bZ)$ be the transfer of \eqref{eq:reduced} along this arc
with parameters $\rho_i,\dm_i$. The actual passive output is
$\ee^{-\dm_iD}T_i(\bZ)Z_i$.

On a return of a switch ($k\ne0$), the external label is the same
at both ends. Write $T_\ext(\bZ)$ for its transfer in the original variables and
$\mathcal T_{m,k}(y;\fq)$ for the corresponding ideal transfer,
with the ideal external frequency. Then
\[
 G^\ext_{m,k}(\bZ)=T_\ext(\bZ)z,\qquad
 F^\ext_{m,k}(y;\fq)=\mathcal T_{m,k}(y;\fq)z .
\]
The external label changes on the flight ($k=0$).
All assertions about these two matrices refer to returns of switches.

\begin{lemma}[Arcs]\label{lem:arcs}
For $r_0$ sufficiently small and $R$ sufficiently large, every
state satisfying \eqref{eq:near} has an arc, with
$\beta\le c\le C$, $\abs{c'}+\abs{c''}\le C$ and
$C^{-1}\le D\le C$. The following estimates hold uniformly in
the support of the state.
\begin{steps}{\alph{enumi}}
\item For all passive labels,
$\det T_i(\bZ)=1$, $\abs{T_i(\bZ)}\le C$ and
$\abs{T_i(\bZ)-I}\le C\rho_i$.
\item With $\fq=\fq(\bZ)$ we have
\begin{align*}
 \abs{G_{m,k}(\bZ)-F_{m,k}(y;\fq)}
    &\le C\vr_j,\\
 \abs{T_\ext(\bZ)-\mathcal T_{m,k}(y;\fq)}
    &\le C\vr_j,\\
 \abs{T_i(\bZ)-\Uu_{m,k}(\rho_i;\fq)}
    &\le C\rho_i\bigl(\abs{y-P_{m,k}(\fq)}+\vr_j\bigr)+C\dm_i
         \quad(i\notin\act(m)).
\end{align*}
The parameter
\eqref{eq:q} at the end, read on the same edge, differs from
$\fq$ by at most $C\vr_j$. For $\rho>0$ and $\fq,\tilde\fq\in\mathcal Q$,
\[
 \abs{\Uu_{m,k}(\rho;\fq)-\Uu_{m,k}(\rho;\tilde\fq)}
 \le C\rho\abs{\fq-\tilde\fq}.
\]
\item At fixed passive pairs and fixed $\cT(\bZ)$, the first derivatives
in $y$ of $G_{m,k}(\bZ)$ and $T_\ext(\bZ)$ differ from those of
$F_{m,k}(y;\fq^0)$ and $\mathcal T_{m,k}(y;\fq^0)$, respectively,
by at most $C(\vr_j+\abs{\cT(\bZ)-E}+N_2(\bZ))$.
\item For two states at the same node satisfying \eqref{eq:near} put
\begin{equation}\label{eq:Delta}
 \begin{aligned}
 \Delta(\bZ,\tilde\bZ)={}&\abs{y-\tilde y}
    +\abs{\cT(\bZ)-\cT(\tilde\bZ)}\\
 &+\sum_{i=(l,d)\notin\act(m)}
        \lambda_l(\abs{Z_i}+\abs{\tilde Z_i})\abs{Z_i-\tilde Z_i}.
 \end{aligned}
\end{equation}
Writing $\delta$ for differences, we have
\[
 \abs{\delta\fq}+\sup\abs{\delta c}+\abs{\delta D}
 +\abs{\delta G_{m,k}}+\abs{\delta T_\ext}\le C\Delta,\qquad
 \abs{\delta T_i}\le C\rho_i\Delta\quad (i\notin\act(m)).
\]
The coefficients are compared at equal times up to the smaller
duration.
\item $0\le\loss(\bZ)\le C\vr_j$ and
$\abs{\loss(\bZ)-\loss(\tilde\bZ)}\le C\vr_j\Delta(\bZ,\tilde\bZ)$.
\end{steps}
\end{lemma}

\begin{proof}
\emph{Bounds on a fixed interval.}
The support remains finite. The nonincreasing energy bounds all
pairs and gives $\beta\le c\le C$. Thus the finite system continues
for all positive times. Fix $D_*$ strictly larger than all reference
durations, with room for a fixed neighborhood of each arrival time.
On $[0,D_*]$ we have
\[
 c'=2\sum_i\rho_i x_iv_i,\qquad
 c''=2\sum_i\rho_i^2(v_i^2-cx_i^2)-4\sum_i\rho_i\dm_i x_i v_i .
\]
The active terms are bounded by a constant $C_0$ by \eqref{eq:rho}
and \eqref{eq:dm}. As long as $\abs{c'}\le C_0+1$, any oscillator
with this coefficient and nonnegative damping satisfies
\[
 (cx^2+v^2)'=c'x^2-4\dm v^2
 \le (C_0+1)\beta^{-1}(cx^2+v^2).
\]
Thus all forward transfers in the original variables are bounded
independently of frequency. Since $\dm_i\le\rho_i$ for large $R$,
the passive contributions to $\abs{c'}+\abs{c''}$ are at most
\[
 C\sum_{\rm pas}(\rho_i+\rho_i^2)\abs{Z_i(0)}^2
 \le CN_2(\bZ)\le Cr_0^2 .
\]
Taking $r_0$ small closes the bound on $\abs{c'}$ by continuity
and bounds $\abs{c''}$ on $[0,D_*]$.

For the reduced equation, $c-\vk_i^2\ge\beta/2$ by \eqref{eq:dm},
so the form in \eqref{eq:form} is uniformly equivalent to
$\xi^2+\upsilon^2$. Its derivative bounds all reduced transfers in
both directions on this interval. They have determinant one, while
the determinant of the original transfer over time $D$ is
$\ee^{-2\dm_iD}$. The reduced generator has norm at most $C\rho_i$.
Its integral equation gives
$\abs{T_i(t,u)-I}\le C\rho_i\abs{t-u}$, proving (a) once the
crossing is established. The same estimate holds forward for the
original transfer.

For two matrix equations with generators $B,\tilde B$ and transfers
$T,\tilde T$, variation of constants at $b=\min(D,\tilde D)$ gives
\[
 T(b,0)-\tilde T(b,0)=\int_0^b T(b,t)
       (B(t)-\tilde B(t))\tilde T(t,0)\dd t .
\]
The same forward bounds hold for the ideal coefficients by their
uniform positive lower bound and bounded first derivative.
For the original and reduced transfers with \eqref{eq:dm}, and for
the ideal undamped ones, the generator norms are at most $C$ times
the frequency. Thus the transfer difference at the respective
terminal times is at most
\[
 C\sup_{[0,b]}\abs{B-\tilde B}
 +C\max(\rho,\tilde\rho)\abs{D-\tilde D}.
\]
The second term bounds the contribution of the remaining time
interval in the longer arc.

\emph{The section crossing and (b).}
On the fixed interval we have
\[
 X'=2\sum_{\rm pas}\rho_i x_i v_i,\qquad
 V'=-cX'-4\sum_{\rm pas}\dm_i v_i^2,\qquad
 \fq_2'=X'\sum_{\rm act}x_i^2-4\sum_{\rm act}\dm_i v_i^2 .
\]
The transfer bounds give
$\abs{X'}+\abs{V'}\le C\sigma(\bZ)\le C\lambda_j^{-1}N_2(\bZ)$.
Thus $\abs{\fq'}\le C\vr_j$ by \eqref{eq:dm}. Compare the active
trajectory with the ideal one issued from $y$ with parameter
frozen at $\fq(\bZ)$. Their initial active pairs agree. The active
frequency errors are $O(\lambda_j^{-1})$, the damping terms are
$O(\vr_j)$ and $\beta+X(\tau)$ differs from $\beta+X(0)$ by
$O(\sigma(\bZ))$. Gronwall's inequality bounds the differences of
the active pairs, their time derivatives and the two coefficients
by $C\vr_j$ on $[0,D_*]$.

At each reference arrival the derivative
$x_{\rm low}'=\rho^0_{\rm low}v_{\rm low}$ of the target
low position is bounded away from zero in modulus. The same bound,
with a smaller constant, holds throughout a uniform time neighborhood
by the bounds on the active equations. Since
$\abs{\fq-\fq^0}\le C(\abs{\cT(\bZ)-E}+N_2(\bZ))$ and
$\abs{y-P_{m,k}(\fq^0)}\le r_0$, both trajectories are close in
$C^1$ to the reference active trajectory. Thus both cross the target
section exactly once in this neighborhood, with the prescribed sign.
The mean value theorem bounds the difference of the two durations
by $C\vr_j$. Evaluation at these times gives the
claim for $G_{m,k}$, and the transfer comparison, including both
the frequency change and damping, gives the claim for $T_\ext$.

By the same flow and crossing estimates, the ideal coefficient
and duration are uniformly Lipschitz in the initial section
coordinates and parameter. Replacing $y$ by
$P_{m,k}(\fq)$ thus costs at most $C\abs{y-P_{m,k}(\fq)}$.
For a passive label we keep the same frequency $\rho_i$ in both
transfers. The reduced generator differs from the ideal one by
at most $C\rho_i\abs{c-c_{m,k}}+C\dm_i$ at equal times. The
transfer comparison proves the estimate for $T_i$. Varying only the
reference parameter and using the bound on $\partial_\fq P_{m,k}$
from \eqref{eq:refdecay} gives the last assertion of (b).

\emph{Differences, part (d).}
Use the union of the two finite supports. Expanding the squares in
\eqref{eq:q} gives
\[
 \abs{\delta\fq}\le\abs{\delta\cT}
 +C\sum_{\rm pas}(\abs{Z_i}+\abs{\tilde Z_i})\abs{\delta Z_i}
 \le C\Delta
\]
at the initial time. The initial differences of all active pairs are
therefore $O(\Delta)$ by the root formula. At a common time $t$
the only forcing in the difference equation in original variables
is $-\rho_i\delta c\,\tilde x_i$ in the second component. Hence
\[
 \abs{\delta Z_i(t)}
 \le C\abs{\delta Z_i(0)}
  +C\rho_i\abs{\tilde Z_i(0)}\int_0^t\abs{\delta c(r)}\dd r .
\]
Multiply by $C(\abs{Z_i(0)}+\abs{\tilde Z_i(0)})$ and sum, using
$\delta c=\sum_i(x_i+\tilde x_i)\delta x_i$ and the transfer bound.
The first terms cost $C\Delta$. The coefficient of the integral is
bounded by $C$ for the active labels and by $Cr_0^2$ for the passive
ones together. Hence $\sup_{[0,D_*]}\abs{\delta c}\le C\Delta$ by
Gronwall's inequality. This bounds the differences of active pairs
at equal times by $C\Delta$. The crossing estimate bounds
$\abs{\delta D}$ and $\abs{\delta G_{m,k}}$ by the same quantity.
The transfer comparison at unchanged frequencies proves (d).

\emph{Derivatives, part (c).}
All differentiations take place in finite systems with transverse
crossings. At fixed initial passive pairs and energy, (d) gives
$\sup\abs{\partial_y c}\le C$. The estimate for $\delta Z_i(t)$
then gives
\[
 \abs{\partial_y Z_i(t)}\le C\rho_i\abs{Z_i(0)}
       \quad(i\notin\act(m)),\qquad
 \abs{\partial_y X(t)}\le C\sigma(\bZ).
\]
Compare with the ideal trajectory from $y$ at $\fq^0$.
Write $L=\vr_j+\abs{\cT(\bZ)-E}+N_2(\bZ)$. By (b) and smooth dependence on the
frozen parameter, the active pairs, coefficients and durations
differ by $O(L)$. The initial derivatives of the pairs differ
by $O(L)$ by the smooth root formula, since the initial $\fq$
is independent of $y$. In the active variational equations use
\[
 \partial_y c=2\sum_{\rm act}x_i\partial_y x_i+\partial_y X .
\]
The coefficient matrices, including the terms
$-2\dm_i\partial_y v_i$, thus differ by $O(L)$, and the extra
forcing from $\partial_y X$ is $O(L)$. Gronwall's inequality gives
differences $O(L)$ for the active derivatives and $\partial_y c$
at fixed time. The same holds for the external transfer and its
$y$-derivative at fixed time, by differentiating
$T'=B T$, $T(0)=I$, in the original variables. Here
$B=\left(\begin{smallmatrix}0&\rho_\ext\\
-\rho_\ext c&-2\dm_\ext\end{smallmatrix}\right)$, and the forcing
$(\partial_y B)T$ differs from its ideal counterpart by $O(L)$.

Finally
\[
 \partial_y D=-\frac{(\partial_y x_{\rm low})(D)}
                      {\rho_{\rm low}v_{\rm low}(D)}
\]
at the target section. The denominator stays away from zero and
the fixed-time derivatives of the active pairs and external
transfer have bounded time derivatives. Thus the two derivatives
of the duration differ by $O(L)$. In differentiating the outputs
the endpoint terms are the corresponding time derivatives times
$\partial_y D$. The time derivatives at the two endpoints differ
by $O(L)$ by the equations and the bound on $c'$. This proves (c).

\emph{Energy loss, part (e).}
Let $p=4\sum_i\dm_i v_i^2$. On $[0,D_*]$ the active contribution
is at most $C\vr_j$. The passive contribution is bounded by
$C\lambda_j^{-1}\sum_{\rm pas}\lambda_l\abs{Z_i(0)}^2$ since
$\dm_i\le\Up_l/\lambda_j\le\lambda_l/\lambda_j$. Thus
$0\le p\le C\vr_j$. For two states, the active contribution to
$\abs{\delta p}$ is at most $C\vr_j\Delta$ by (d). Write
$b_i=\abs{Z_i(0)}+\abs{\tilde Z_i(0)}$. Using the bound for
$\delta Z_i(t)$ and $\rho_i\le C\lambda_l$, the passive
contribution is at most
\[
 \frac C{\lambda_j}\sum_{\rm pas}\lambda_l b_i\abs{\delta Z_i(0)}
 +\frac C{\lambda_j}\sum_{\rm pas}\lambda_l^2 b_i^2\Delta
 \le C\vr_j\Delta .
\]
The first term uses the weight in \eqref{eq:Delta} and the second
uses \eqref{eq:near}. Integrate to the earlier arrival and add
$C\vr_j\abs{\delta D}$ for the extra interval. This proves (e).
\end{proof}

\subsection{Paths}
\begin{definition}\label{def:path}
A \emph{path up to $C_M$} is a family
$\bZ=(\bZ_s)_{0\le s\le s_M}$ of states at the indicated nodes
satisfying \eqref{eq:near}. We write $\cT_s=\cT(\bZ_s)$ and require
\begin{equation}\label{eq:T0}
 \cT_0=E .
\end{equation}
At $C_m$ with $0<m<M$ there is one state, read first on edge $m-1$
and then on edge $m$. We denote these readings by $-$ and $+$ when
needed. At $C_0$ use the outgoing reading and at $C_M$ for $M>0$
the incoming reading. We write $\fq_s=\fq(\bZ_s)$ and
$P_s(\cdot)=P_{m,k}(\cdot)$ in the reading $s=(m,k)$.
In a comparison with $y_0$, the reference point is therefore
$P_{0,-n_0^+}(\fq_0^+)$ on the truncated orbit.
The energy has one value in both readings. For each $s<s_M$
the arc, its duration $D_s$, the damping $\dm_{i,s}$ and the reduced
transfers $T_{i,s}=T_i(\bZ_s)$ use the edge containing the step
$s\to s+1$. The path is an \emph{orbit} if every such arc ends at $\bZ_{s+1}$.
\end{definition}

The arcs of an orbit concatenate to a solution of \eqref{eq:modal}
in physical time. A label $i=(l,d)$ is \emph{small} while passive if
\begin{equation}\label{eq:small}
 \abs{Z_i(s)}\le\ve_l\qquad
 \text{at every node of every edge $m$ with }i\notin\act(m).
\end{equation}
If this holds for all labels, then $\rho_i\le C\lambda_l/\lambda_j$
and \eqref{eq:epssmall} give, in every reading of generation $j$,
\begin{equation}\label{eq:sigma}
 N_4(\bZ_s)=o(1),\qquad
 \sigma(\bZ_s)\le\frac C{\lambda_j}\sum_l\lambda_l\ve_l^2=o(1)\vr_j,
 \qquad \abs{\fq_s-(\beta,\cT_s)}=o(1).
\end{equation}
Indeed $N_4(\bZ_s)\le 2\sum_l\lambda_l^4\ve_l^2$.
For an orbit, Lemma~\ref{lem:arcs}(b),(e) gives
\begin{equation}\label{eq:qdrift}
 \abs{\fq_{s+1}-\fq_s}\le C\vr_{j(s)},\qquad
 0\le E-\cT_s\le C\sum_{r<s}\vr_{j(r)}\le C D_R=o(1).
\end{equation}
The first estimate uses both endpoints in the reading of the
step. On edge $4j+3$ the time unit stays $\lambda_j^{-1}$ up to
and including its endpoint. The next step has unit
$\lambda_{j+1}^{-1}$ and the two values of $\vr$ differ by at most
a factor $a$ by \eqref{eq:cons}.
The second estimate holds at every node, including the last one,
by \eqref{eq:sumrho}. At a middle
the two readings of $\fq$ differ by at most
$C\sum_i\abs{Z_i(s_m)}^2$, summed only over labels changing
activity there. This follows directly from \eqref{eq:q}.

\begin{definition}\label{def:tame}
Fix $\kappa(R)\to0$. A path is \emph{tame} if all its labels are
small while passive and
\begin{equation}\label{eq:tame}
 \sum_s\bigl(\abs{y_s-P_s(\fq_s)}+\vr_{j(s)}\bigr)
 +\sum_{s\to s'}\abs{\fq_{s'}-\fq_s}\le\kappa(R).
\end{equation}
Here the first sum runs over the ordered list of readings, including
both readings at each interior middle. The second runs over consecutive
entries of that list, including the changes of reading.
\end{definition}

The weight $\vr_{j(s)}$ is counted twice at an interior middle
$s=s_m$, with $j(s_m)=j(m)$ in both readings. The scale of the
incoming edge differs by a factor of at most $a$. The $\vr$ terms
contribute only $O(D_R)$ by \eqref{eq:sumrho}. On a tame path,
\eqref{eq:T0}, \eqref{eq:sigma}
and the total variation bound in \eqref{eq:tame} give
$\abs{\fq_s-\fq^0}+\abs{\cT_s-E}=o(1)$ at every node.
The choice of $\kappa$ in Section~\ref{sec:induct} affects how large
$R$ must be. The constants in the estimates below are uniform in
$\kappa$ once $R$ is sufficiently large. For every step
$s=(m,k)\to s+1$ and $i\notin\act(m)$, Lemma~\ref{lem:arcs}(b)
gives
\begin{equation}\label{eq:Tframe}
\begin{aligned}
 \abs{T_{i,s}-\Uu_{m,k}(\rho_i;\fq_s)}&\le C\rho_i e_s+C\dm_{i,s},\\
 e_s&:=\abs{y_s-P_s(\fq_s)}+\vr_{j(s)},\qquad
 \sum_s e_s\le\kappa(R).
\end{aligned}
\end{equation}

\section{Passive modes along tame paths}\label{sec:passive}

Throughout this section paths are tame and $R$ is sufficiently
large for the fixed family in \eqref{H1}--\eqref{H3}. The estimates
are uniform in the stage and in the admissible return counts.
We consider any label $i=(l,d)$ on any interval of edges on which
it is passive, including when its pair vanishes. We use the reduced
transfers of \eqref{eq:reduced} and write
\[
 O_i(s,t)=T_{i,t-1}\cdots T_{i,s}\quad (s<t),\qquad O_i(s,s)=I
\]
for node indices $s,t$. We restore the damping factors when
constructing the passive solutions. In the Euclidean operator norm
we use the identity for real two by two matrices
\begin{equation}\label{eq:adj}
 \adj A=\mathsf J^{-1}A^t\mathsf J,\qquad
 \mathsf J=\begin{pmatrix}0&1\\-1&0\end{pmatrix},\qquad
 A^{-1}=\adj A\quad\text{if }\det A=1 .
\end{equation}
Thus the adjugate is linear and preserves the norm. In particular,
inversion preserves both the norm of a reduced product and the
distance between two reduced products.

\subsection{Far past and far future}

\begin{lemma}[Far past]\label{lem:far}
There are constants $C_1,K_0$ depending only on the finite chain
and its fixed neighborhoods such that, for $K\ge K_0$ and $R$
sufficiently large, the following holds. Let $i=(l,d)$, $l>K$,
and $s\le t\le s_{4(l-K)}$. Then
\[
 \abs{O_i(s,t)}\le C_1\exp\bigl(C_1a^{-K}H_{l-1}\bigr).
\]
\end{lemma}
\begin{proof}
On each arc put $\rho=\rho_i$, $\vk=\vk_i$, $r=\sqrt{c-\vk^2}$
and $Y=\upsilon+\vk\xi$ as in \eqref{eq:form}. The shear taking
$(\xi,\upsilon)$ to $(\xi,Y)$ is the same on every arc for this
label, and $r$ is bounded above and away from zero. Consider
\[
 \mathcal H=r\xi^2+Y^2/r,\qquad
 \widetilde{\mathcal H}=\mathcal H+\frac{c'}{2\rho r^3}\xi Y .
\]
By \eqref{eq:form} and $r'=c'/(2r)$,
\[
 \mathcal H'=-\frac{c'}{2\rho r^3}(\xi Y)',\qquad
 \widetilde{\mathcal H}'=\frac1\rho
 \left(\frac{c''}{2r^3}-\frac{3(c')^2}{4r^5}\right)\xi Y .
\]
Since $2\abs{\xi Y}\le\mathcal H$, Lemma~\ref{lem:arcs} bounds
$\abs{\widetilde{\mathcal H}'}$ by $C\rho^{-1}\mathcal H$.
Every step here belongs to a generation $j<l-K$, so
$\rho_i\ge C^{-1}a^K$ by \eqref{eq:rho}. Take $K_0\ge2$ large
enough that $\mathcal H/2\le\widetilde{\mathcal H}\le 3\mathcal H/2$.
The increase of $\widetilde{\mathcal H}$ along an arc is at most
a factor $\exp(C/\rho_i)$.

At an intermediate node $u$ the endpoint of the arc from $u-1$
may differ from the prescribed state at $u$. Compare both states
using the active set and time unit of that step. Denote its source
and target readings by $+$ and $-$ respectively. By
Lemma~\ref{lem:arcs}(b), the smooth energy root and
$F_{u-1}(P_{u-1}^+(\fq);\fq)=P_u^-(\fq)$, the differences of
the active pairs at the target are bounded by
\[
 C\bigl(e_{u-1}+\abs{y_u^- -P_u^-(\fq_u^-)}
             +\abs{\fq_u^- -\fq_{u-1}^+}\bigr).
\]
Here $e_{u-1}$ includes the scale $\vr_{j(u-1)}$ controlling
the drift of the parameter along the arc. The passive contribution
to $c$ changes at the join by at most
$\abs{\fq_u^- -\fq_{u-1}^+}+C\vr_{j(u-1)}$ by \eqref{eq:q}.
The sum of
the absolute jumps of $c$ is therefore $O(\kappa(R))$ by
\eqref{eq:tame} and \eqref{eq:Tframe}. At a middle a change of
reading leaves $c$ unchanged. The quotient $c'/\rho_i$ is also
independent of the choice of time unit, since it equals
$(\partial_t c)/\omega_i$ in the time of \eqref{eq:modal}.

Write $[\,\cdot\,]_u$ for the difference between the outgoing
and incoming endpoint values at a join. Since $\abs{c'}\le C$
in the time unit of each arc, the triangle inequality gives
\[
 \sum_{s<u<t}\abs{[c'/\rho_i]_u}
 \le 2C\sum_{s\le u<t}\rho_i(u)^{-1}.
\]
Here $\rho_i(u)$ uses the unit of the arc starting at $u$.
The reduced test vector passes unchanged across a join.
The corrected form is uniformly positive and Lipschitz in $c$
and $c'/\rho_i$ on the unit circle. Thus its relative change at
$u$ is bounded by $C(\abs{[c]_u}+\abs{[c'/\rho_i]_u})$.
Multiplying this bound in the form $1+x\le\ee^x$ with the arc
estimates gives a total growth factor at most
\[
 \exp\Bigl(C\kappa(R)+C\sum_{s\le u<t}\rho_i(u)^{-1}\Bigr).
\]
The first exponential is at most two for large $R$.
Generation $j$
has at most $CH_{j+1}$ steps, including the incoming half at
$4j+4$. This count is uniform in $K$ once $S_0\ge W+1$.
By \eqref{H1}, $H_{j+1}\le H_{l-1}$ for $j<l-K$. The sum of the
exponents along the arcs is therefore bounded by
\[
 C\sum_{0\le j<l-K}H_{j+1}a^{j-l}
 \le C\,\frac{a^{-K}}{a-1}H_{l-1}.
\]
Comparison of the endpoint forms with $\xi^2+\upsilon^2$
proves the claim.
\end{proof}

\begin{lemma}[Old modes]\label{lem:old}
There are constants $\rho_*,C_2>0$ depending only on the finite
chain and its fixed neighborhoods with the following properties
for $i=(l,d)$.
\begin{steps}{\roman{enumi}}
\item If $i\notin\act(m)$ and $\rho_i\le\rho_*$ on edge $m$,
then $\abs{O_i(s,t)}\le C_2$ for any two nodes $s\le t$ of this edge.
\item Suppose $j_0>l$ and $\rho_i\le\rho_*$ on the edges of
generation $j_0$. For any two nodes $t\ge s\ge s_{4j_0}$,
\[
 \abs{O_i(s,t)}
 \le C_2\exp\left(C_2\lambda_l\sum_{j\ge j_0}\frac{S_j}{\lambda_j}
                +C_2\Up_l\sum_{j\ge j_0}\frac{H_j}{\lambda_j}\right).
\]
\end{steps}
\end{lemma}
The second term in the exponent is $o(1)$ uniformly in $l<j_0$,
since $\Up_l\le\Up_j$ there and \eqref{H3} applies. In particular
the contribution of the long stays is bounded independently of
their lengths and their number. For $\gamma=0$ the second term in
the exponent can be omitted.

\begin{proof}
\emph{Invariant forms.}
At a mark $m$ write $U=U_m(\rho;\fq)$ and let $T$ and $c$ denote
the period and coefficient of the ideal periodic orbit.
We use the actual passive frequency $\rho$ in the time unit of $T$
and the ideal active frequencies for the orbit. For $z=(x,v)^t$ put
\[
 \mathcal E_{m,\rho,\fq}(z)=-\frac{\det(z,Uz)}{\rho T}.
\]
This form is invariant since $\det(Uz,U^2z)=\det(z,Uz)$.
Both $U$ and $\rho T$ are unchanged under a change of time unit.
For small $\rho$ the transfer up to each intermediate time is
$I+O(\rho)$ by its integral equation. Inserting this bound once
in that equation gives
\[
 U=I+\rho
 \begin{pmatrix}
 0&T\\ -\int_0^T c(\tau)\dd\tau&0
 \end{pmatrix}
 +O(\rho^2)
\]
uniformly over the parameter and frequency boxes. Hence
\begin{equation}\label{eq:forms}
 \mathcal E_{m,\rho,\fq}(z)
 =\Bigl(\frac1T\int_0^T c(\tau)\dd\tau\Bigr)x^2+v^2
      +O(\rho)\abs z^2 .
\end{equation}
The periods and coefficients are bounded above and away from zero.
Taking $\rho_*$ small, the forms for $0<\rho\le\rho_*$ are uniformly
equivalent to $\abs z^2$. We take $\rho_*$ small enough also that
$\rho_i\le\rho_*$ implies $l\le j$ in generation $j$, by
\eqref{eq:rho}. The comparison of transfers in Lemma~\ref{lem:arcs},
applied to the periodic orbits, gives
$\abs{U_m(\rho;\fq)-U_m(\rho;\tilde\fq)}\le C\rho\abs{\fq-\tilde\fq}$.
Since $\det(z,Uz)=\det(z,(U-I)z)$ and $T$ is Lipschitz, this gives
\[
 \abs{\mathcal E_{m,\rho,\fq}(z)-\mathcal E_{m,\rho,\tilde\fq}(z)}
 \le C\abs{\fq-\tilde\fq}\abs z^2 .
\]

A return at mark $m$ starts at $s=(m,k)$ with $k\le-1$, or
at $s=(m-1,k)$ with $k\ge1$. By \eqref{eq:Tframe} and
\eqref{eq:Udecay} we have
\begin{equation}\label{eq:slowstep}
 T_{i,s}=U_m(\rho_i;\fq_s)
       +O\bigl(\rho_i(\ee^{-\mu d_s}+e_s)+\dm_{i,s}\bigr).
\end{equation}
Both matrices are bounded. For any of our forms and bounded
matrices $A,B$, polarization gives
$\abs{\mathcal E(Az)-\mathcal E(Bz)}\le C\abs{A-B}\abs z^2$.
Invariance and the Lipschitz estimate therefore bound the factor
of increase of the form, adjusted to $\fq_{s+1}$ after the return,
by
\begin{equation}\label{eq:slowfactor}
 1+C\rho_i(\ee^{-\mu d_s}+e_s)+C\dm_{i,s}
    +C\abs{\fq_{s+1}-\fq_s}.
\end{equation}
Both endpoints are read on the edge of the step. At a middle
the additional logarithmic cost of the change of reading is at
most $C\abs{\fq_s^+-\fq_s^-}$, included in \eqref{eq:tame}.

\emph{One edge.}
On each half stay the sum of $\ee^{-\mu d_s}$ is bounded by
$(1-\ee^{-\mu})^{-1}$. The sums of $e_s$ and of the parameter
changes are $O(\kappa(R))$. By \eqref{eq:dm} the damping terms
sum to at most $CH_{j+1}\vr_j\le C D_R=o(1)$ on the edge.
The single flight has bounded transfer by Lemma~\ref{lem:arcs}(a),
and the two endpoint forms are uniformly equivalent. This proves
(i), also for a partial edge.

The same argument bounds products of at most $CH_{j+1}$ damped
passive transfers over ideal periods at moving parameters on this
edge. Indeed the reduced period transfer differs from $U_m$ by $O(\dm_i)$ by variation of
constants, and the original one has the additional scalar factor
$\ee^{-\dm_i T}\le1$. For these products it suffices to have
bounded total parameter variation and at most one change of mark.

\emph{An interval of later generations.}
Write $\rho^{(j)}=\omega_i/\lambda_j$ for $j\ge j_0$. On the long
stays use the invariant forms for the marks $4j$. Elsewhere use
\[
 \mathcal E^0_\fq(z)=\bar C(\fq)x^2+v^2 .
\]
By \eqref{eq:cbar} this is the same Lipschitz function of $\fq$
in every generation. At $4j_0$ only the outgoing half can occur.
For $j>j_0$ the incoming half at $4j$ uses
$\rho^{(j-1)}=a\rho^{(j)}\le\rho_*$, and the outgoing half uses
$\rho^{(j)}$. The invariant form at fixed parameter is identical
in these two units.

By \eqref{eq:slowfactor}, apart from the damping terms, the
logarithmic cost of the returns on all long stays is at most
\[
 C\sum_{j\ge j_0}\rho^{(j)}
  +C\sup_{j\ge j_0}\rho^{(j)}\sum_s e_s
  +C\sum_{s\to s'}\abs{\fq_{s'}-\fq_s}
 \le C\sum_{j\ge j_0}\rho^{(j)}+C\kappa(R).
\]
Here the two geometric sums at each stay are bounded independently
of its length. In particular the rounding and active damping errors
included in $\sum_s e_s$ through the terms $\vr_{j(s)}$ cost at
most $C D_R$ by \eqref{eq:sumrho}. By \eqref{eq:forms} and
\eqref{eq:cbar} a change between the invariant form and
$\mathcal E^0_\fq$ costs at most $C\rho^{(j)}$ in the logarithm
at either end of the long stay. There are at most two such changes
per stay, also if the interval starts or ends within a stay.
For the damping terms in \eqref{eq:slowfactor}, count each half
in its own time unit. At $4j$ the outgoing half costs at most
$C\Up_l n_{4j}^+/\lambda_j$. For $j>j_0$ add the incoming cost
$C\Up_l n_{4j}^-/\lambda_{j-1}$. Since $S_0\ge W+1$, we have
\[
 \sum_{\text{long returns}}\dm_{i,s}
 \le C(1+a)\Up_l\sum_{j\ge j_0}\frac{H_j}{\lambda_j} .
\]
This uses no comparison of adjacent long waits.

All remaining steps satisfy
$\abs{T_{i,s}-I}\le C\rho^{(j)}$ by Lemma~\ref{lem:arcs}(a).
The logarithmic cost in $\mathcal E^0$ is at most
$C\rho^{(j)}+C\abs{\fq_{s+1}-\fq_s}$ per step, with changes
of reading again bounded by the total parameter variation. In
generation $j$ there are at most $6\lceil S_j\rceil+3W+4$ such
steps, counting the returns at the three short stays and the
four flights. This is at most $CS_j$. Finally
\[
 \sum_{j\ge j_0}\rho^{(j)}
 \le \frac{Ca^{l-j_0}}{1-a^{-1}},\qquad
 \sum_{j\ge j_0}\rho^{(j)}S_j
 \le C\lambda_l\sum_{j\ge j_0}\frac{S_j}{\lambda_j}.
\]
Comparison of the endpoint forms with $\abs z^2$ and passage to
square roots prove (ii). The constants $\rho_*,C_2$ are uniform
over the original factor box and independent of $K$.
\end{proof}

Take $K$ as in (K1), (K2) of Section~\ref{sec:bands},
with $K\ge\max(2,K_0)$. For $l\ge2$ we have
$\max(0,4(l-K))\le4l-5<4l-4=m_{F_l}^{\iin}$.
The past band of $F_l$ thus includes the incoming half of the
long stay at $4l-4$. For $l=1$ there is no such incoming edge.
We use
\[
 C_1a^{-K}\le\alpha/64,\qquad
 C_2\frac{a^{-(1-\theta)(K+1)}}{1-a^{-(1-\theta)}}\le\alpha/32 .
\]

\begin{corollary}[Far future]\label{cor:cost}
Let $i=(l,d)$. For $R$ sufficiently large and any nodes
$t\ge s\ge s_{4(l+K+1)}$,
\[
 \abs{O_i(s,t)}\le\ve_l^{-1/4}=\ee^{\alpha S_l/16}.
\]
This also bounds the forward transfer in the original variables.
\end{corollary}
\begin{proof}
Apply Lemma~\ref{lem:old}(ii) with $j_0=l+K+1$. By \eqref{H1}
and (K2),
\[
 C_2\lambda_l\sum_{j\ge l+K+1}\frac{S_j}{\lambda_j}
 \le C_2 S_l\sum_{n\ge K+1}a^{-(1-\theta)n}
 \le \alpha S_l/32 .
\]
The remaining exponent is $o(1)$ as observed after the lemma.
The prefactor and this error fit within the other $\alpha S_l/32$
for large $R$, since $S_l\ge(\log R)^2$. All forward damping
factors are at most one.
\end{proof}

To control backward propagation in the original variables put
$L_i(s,t)=\sum_{s\le u<t}\dm_{i,u}D_u$ for any $s\le t$.
By \eqref{eq:dm}, the duration bound and the node count,
\begin{equation}\label{eq:damp}
 0\le L_i(s,t)\le C\Up_l\sum_j H_{j+1}/\lambda_j
 \le C S_l D_R,\qquad
 \ee^{L_i(s,t)}\le\ve_l^{-1/16}=\ee^{\alpha S_l/64}
\end{equation}
for large $R$. If all steps belong to the bands of $i$ then
$\dm_{i,u}\le C_K\vr_{j(u)}$, so $L_i(s,t)\le C_K D_R=o(1)$.

\subsection{Half stays in the bands}
Fix a label $i$ and a mark $m$ of one of its bands. Put
$U(\fq)=U_m(\rho_i^0;\fq)$. This ideal matrix is the same
in either time unit at the mark. By (F2) and finiteness of the
types in Section~\ref{sec:bands}, the matrices at $\fq^0$ are
uniformly separated from traces $\pm2$. For $\fq$ near $\fq^0$
choose determinant-one frames $\mathsf L(\fq)$ such that
\[
 \mathsf L(\fq)^{-1}U(\fq)\mathsf L(\fq)=\Lambda(\fq),\qquad
 \Lambda(\fq)=
 \begin{cases}
 \diag(g(\fq),g(\fq)^{-1}) &\text{in the hyperbolic case},\\
 \Rot(\theta(\fq)) &\text{in the elliptic case}.
 \end{cases}
\]
Here $g(\fq)$ denotes the signed eigenvalue of modulus greater
than one and $\theta(\fq)$ a local rotation angle. The angle
function is distinct from the exponent $\theta$ in \eqref{H1}.
The frames and the eigenvalue or angle are Lipschitz in $\fq$.
Indeed in the first case take eigenvectors for two simple real
eigenvalues, with determinant normalized to one. In the second
take $\cos\theta(\fq)=\tfrac12\operatorname{tr} U(\fq)$, fix a
nonzero vector $w$, and use the columns
\[
 w,\qquad \frac{(U(\fq)-\cos\theta(\fq) I)w}{\sin\theta(\fq)} .
\]
They are independent since there is no real eigenline. Choose the
sign of the sine to make the determinant positive and rescale both
columns by the same factor. The characteristic equation of $U(\fq)$
gives the stated conjugacy. The frames and their inverses are
bounded by $C_K$. We put $\mathsf L=\mathsf L(\fq^0)$ and
in the hyperbolic case denote the expanding and contracting
eigenlines of $U(\fq^0)$ by $E^u,E^s$.

Consider the two reduced products
\[
 P^-=T_{i,(m-1,n_m^-)}\cdots T_{i,(m-1,1)},\qquad
 P^+=T_{i,(m,-1)}\cdots T_{i,(m,-n_m^+)},
\]
whenever the corresponding edge belongs to the band. The incoming
half stay goes from the cut $(m-1,1)$ to $C_m$, the outgoing one
from $C_m$ to the cut $(m,0)$. Parameters at both endpoints are
read on the edge of the half stay. In products of multipliers and
sums of angles the index $s$ runs over the source nodes of the
corresponding steps in chronological order.

\begin{lemma}[Half stays]\label{lem:half}
\begin{steps}{\roman{enumi}}
\item In the hyperbolic case every product of consecutive transfers
in $P^\pm$ is bounded by $C_K$ times the product of
$\abs{g(\fq_s)}$ over its steps. There are nonzero vectors and
covectors depending only on the type such that
\[
 \frac{P^-}{\prod_s g(\fq_s)}=e^u\otimes\beta^\iin+o(1),\qquad
 \frac{P^+}{\prod_s g(\fq_s)}=\alpha^\oout\otimes\epsilon^u+o(1).
\]
Here $e^u$ spans $E^u$ and $\ker\epsilon^u=E^s$. The kernel of
$\beta^\iin$ consists of the data at $(m-1,1)$ of solutions along
the complete ideal connection $m-1$ that tend to zero as
$\tau\to+\infty$. The vector $\alpha^\oout$ spans the line of
data at $(m,0)$ of solutions along the complete ideal connection
$m$ that tend to zero as $\tau\to-\infty$. These solutions use
\eqref{eq:passive} at $\rho_i^0$ and $\fq^0$.
\item In the elliptic case every product of consecutive transfers
is bounded by $C_K$. There are matrices $B^\iin,B^\oout$ of
determinant one, depending only on the type, such that
\begin{align*}
 P^-&=\mathsf L\Rot\Bigl(\sum_s\theta(\fq_s)\Bigr)
              \mathsf L^{-1}B^\iin+o(1),\\
 P^+&=B^\oout\mathsf L\Rot\Bigl(\sum_s\theta(\fq_s)\Bigr)
              \mathsf L^{-1}+o(1).
\end{align*}
\end{steps}
\end{lemma}
\begin{proof}
\emph{Incoming half and the errors in the moving frames.}
Write $n=n_m^-$, $s(k)=(m-1,k)$, $T_k=T_{i,s(k)}$ and
$\fq_k=\fq_{s(k)}$. For $1\le k\le n$ put
\[
 A_k=\mathsf L(\fq_{k+1})^{-1}T_k\mathsf L(\fq_k)
      =\Lambda(\fq_k)(I+E_k).
\]
The reference transfer differs from the period transfer at
$\rho_i$ by $O_K(\ee^{-\mu k})$ by \eqref{eq:Udecay}. Replacing
$\rho_i$ in the latter by $\rho_i^0$ costs $O_K(1/\lambda_{j(s(k))})$
by \eqref{eq:rho} and the transfer comparison in Lemma~\ref{lem:arcs}.
The reduced transfer error in \eqref{eq:Tframe} includes
$C\dm_{i,s(k)}\le C_K\vr_{j(s(k))}$ by \eqref{eq:dm}. Thus
\[
 \abs{E_k}\le C_K\bigl(\ee^{-\mu k}+e_{s(k)}
                +\abs{\fq_{k+1}-\fq_k}\bigr),\qquad
 \sum_{k_0<k\le n}\abs{E_k}\le C_K\ee^{-\mu k_0}+o(1).
\]
The last bound follows from \eqref{eq:tame} and \eqref{eq:Tframe}.
For each fixed $k_0$ the first $k_0$ transfers converge to
$\Uu_{m-1,k}(\rho_i^0;\fq^0)$, uniformly in the finitely many
types, since $\sup_s\abs{\fq_s-\fq^0}=o(1)$.

Use $A_k$ in the elliptic case and $A_k/g(\fq_k)$ in the
hyperbolic case, keeping the sign of $g(\fq_k)$. In both cases
the factor preceding $I+E_k$ has norm at most one. On any
consecutive interval $J$, expansion of the product gives an
upper bound $\exp(\sum_{k\in J}\abs{E_k})$ and a bound
$\exp(\sum_{k\in J}\abs{E_k})-1$ for the difference from the
product with all errors set to zero. Restoring the endpoint
frames proves the partial product bounds. In particular replacing
the tail $k_0<k\le n$ in frames by its unperturbed product costs
at most $C_K\ee^{-\mu k_0}+o(1)$, also after multiplication by
the bounded initial product.

For either type of mark write
$Q_b=\Uu_{m-1,b}(\rho_i^0;\fq^0)\cdots\Uu_{m-1,1}(\rho_i^0;\fq^0)$
and $Q_0=I$ for the ideal products.

\emph{Elliptic limit.}
Put $\theta_0=\theta(\fq^0)$ and set
\[
 B_b=\mathsf L\Rot(-b\theta_0)\mathsf L^{-1}Q_b .
\]
In the fixed ideal frames the errors are $O_K(\ee^{-\mu k})$.
The preceding expansion applied to $b<k\le b'$ gives
$\abs{B_{b'}-B_b}\le C_K\ee^{-\mu b}$ for $b'>b$.
Thus $B_b$ tends to a determinant-one matrix $B^\iin$. For the
varying parameters keep all rotations of the tail. For fixed $b$,
the endpoint frames converge to $\mathsf L$ and the first $b$
angles tend to $\theta_0$. We obtain
\[
 P^-=\mathsf L\Rot\Bigl(\sum_{k=1}^n\theta(\fq_k)\Bigr)
       \mathsf L^{-1}B_b+O_K(\ee^{-\mu b})+o_b(1),
\]
where $o_b(1)\to0$ as $R\to\infty$ at fixed $b$. Sending first $R$
and then $b$ to infinity proves (ii) for $P^-$. The error involves
no estimate of the total phase by $n\theta_0$.

\emph{Hyperbolic limit.}
Write $g_0=g(\fq^0)$ and $D_0=\diag(1,0)$. The normalized diagonal
tail in the moving frames is
$\diag(1,\prod_{b<k\le n}g(\fq_k)^{-2})$. It tends to $D_0$
at fixed $b$, since $\abs{g(\fq_k)}$ is uniformly separated
from one and $n\ge S_0\to\infty$. Therefore
\[
 \frac{P^-}{\prod_{k=1}^n g(\fq_k)}
   =\mathsf L D_0\mathsf L^{-1}\frac{Q_b}{g_0^b}
       +O_K(\ee^{-\mu b})+o_b(1).
\]
To identify the limit, work in the fixed ideal eigenbasis. Let
$A_k^0=\mathsf L^{-1}\Uu_{m-1,k}(\rho_i^0;\fq^0)\mathsf L
      =\diag(g_0,g_0^{-1})(I+E_k^0)$.
The matrices $V_b=g_0^{-b}A_b^0\cdots A_1^0$, $V_0=I$, are
bounded. Their first rows converge since consecutive differences
are $O_K(\abs{E_b^0})$, a summable sequence. Their second rows
tend to zero by the recursion with contraction factor $g_0^{-2}$
and a forcing tending to zero. For the product starting after
index $b$ the same argument gives a limit within
$\exp(\sum_{k>b}\abs{E_k^0})-1$ of $D_0$. This limit is nonzero
for large $b$. Restoring the invertible normalized initial product
shows that $\lim V_b$ has rank one.

We verify that its kernel gives decay of the unscaled solution.
Choose a solution $v_b$ of $v_{b+1}=A_{b+1}^0v_b$ such that
$g_0^{-b}v_b$ tends to a nonzero vector. For another solution
$w_b$ with initial value in the kernel, write
\[
 w_b=p_b v_b+d\,v_b^\perp/\abs{v_b}^2,\qquad
 v_b^\perp=(-(v_b)_2,(v_b)_1)^t .
\]
Here $d=\det(v_b,w_b)$ is constant and $p_b\to0$ since
$g_0^{-b}w_b\to0$. Apply $A_{b+1}^0$ and project onto $v_{b+1}$
to obtain
\[
 \abs{p_{b+1}-p_b}
 \le\frac{\abs d\abs{A_{b+1}^0}}{\abs{v_b}\abs{v_{b+1}}}
 =O(\abs{g_0}^{-2b}).
\]
Summing to infinity gives $p_b=O(\abs{g_0}^{-2b})$, whence
$\abs{w_b}=O(\abs{g_0}^{-b})$. Conversely every decaying
solution has its initial value in the kernel. Uniformly bounded
transfers within the ideal arcs and their positive lower duration
bound identify this decay with decay in continuous time. Thus
$\mathsf L(\lim V_b)\mathsf L^{-1}=e^u\otimes\beta^\iin$ with
the required kernel. The displayed tail estimate proves (i) for
$P^-$ by taking $R\to\infty$ and then $b\to\infty$.

\emph{Outgoing half.}
Start at the cut $(m,0)$ and take the inverse returns in the order
$T_{-1}^{-1},\dots,T_{-n}^{-1}$, now with $n=n_m^+$ and
$T_{-r}=T_{i,(m,-r)}$. The forward framed return at $-r$ is
$\Lambda(\fq_{-r})(I+E_{-r})$ with the same error bound, using
$\ee^{-\mu r}$ and the change from $\fq_{-r}$ to $\fq_{-r+1}$.
The backward framed factor is
\[
 (I+E_{-r})^{-1}\Lambda(\fq_{-r})^{-1}
   =\Lambda(\fq_{-r})^{-1}(I+\widehat E_r),\qquad
 \abs{\widehat E_r}\le C_K\abs{E_{-r}} .
\]
Indeed $I+E_{-r}$ and its inverse are uniformly bounded by
\eqref{eq:adj} and the bounds on the frames and transfers.
Fixed initial segments of this reversed product tend to the
inverse ideal returns. In the elliptic case the angles are
$-\theta(\fq_{-r})$. Applying the preceding limit and inverting
the bounded determinant-one product puts the inverse of the
fixed correction on the left, giving $B^\oout$ and the positive
sum of angles in (ii).

In the hyperbolic case the second axis expands for the reversed
factors with the same signed multiplier $g(\fq_{-r})$. Interchanging
the axes in the preceding proof gives a rank-one limit of
$(P^+)^{-1}/\prod_r g(\fq_{-r})$ with image $E^s$ and kernel
the cut data decaying as $\tau\to-\infty$. The adjugate is linear
in dimension two, and for a rank-one matrix its image and kernel
are the kernel and image of that matrix. Applying \eqref{eq:adj}
therefore gives exactly $\alpha^\oout\otimes\epsilon^u$ as the
limit of $P^+/\prod_r g(\fq_{-r})$. Inversion of partial products
preserves their norms, proving the remaining bounds.
\end{proof}

Of the path hypotheses the proof uses only determinant one,
\eqref{eq:Tframe} with $\sum_s e_s=o(1)$,
$\sup_s\abs{\fq_s-\fq^0}=o(1)$ and $o(1)$ total parameter
variation on the half stay. It applies in particular to the
model transfers $\Uu_{m,k}(\rho_i;\fq_s)$ used on a new edge in
Section~\ref{sec:induct}.

\subsection{Tests}
Let $h<h'$ be consecutive hyperbolic marks of the same band of
$i$, so that all intervening marks are elliptic for $i$. Write
$\mathsf M_i(h,h')$ for the reduced product from the cut $(h,0)$
to the cut $(h'-1,1)$, and put
\begin{equation}\label{eq:test}
 \fc_i(h,h')=\beta^\iin_{h'}\,\mathsf M_i(h,h')\,\alpha^\oout_h .
\end{equation}
Only flights and returns at elliptic marks enter this product.
It consists of at most $C_K$ flights and half stays, so every
subproduct and its inverse are bounded by $C_K$ by
Lemma~\ref{lem:half} and \eqref{eq:adj}, independently of any
lower bound on the tests. These bounds hold also if the last
edge uses the model transfers just described.

When $h'=h+1$ there is a single flight. By \eqref{eq:Tframe},
\eqref{eq:dm}, \eqref{eq:rho} and the continuity of the ideal transfer,
\[
 \fc_i(h,h+1)
  =\beta^\iin_{h+1}\Uu_{h,0}(\rho_i^0;\fq^0)\alpha^\oout_h+o(1).
\]
The main term cannot vanish. Otherwise Lemma~\ref{lem:half}(i)
would give a nonzero solution decaying at both ends of the ideal
connection, contrary to (F3). Choose $\eta_0\in(0,1)$ so small that
all such main terms have modulus at least $4\eta_0$. We also impose
\eqref{eq:eta0} below. Both requirements involve only the finite
list of types. A path up to $C_M$ satisfies the \emph{tests at
level} $\eta$ if
\begin{equation}\label{eq:tests}
 \abs{\fc_i(h,h')}\ge\eta\qquad
 \text{for all labels $i$ and all such pairs $h<h'\le M$.}
\end{equation}
This includes labels yet to be introduced. Only steps before $C_M$
enter these tests.

\subsection{The prepared lines}\label{sec:lines}
For $i=(l,d)$ we use the past band when $l\ge1$ and
$m_i^\iin\le M$. We use the future band when $m_i^\oout+1\le M$,
truncating it at $C_M$, so its edges satisfy
\[
 m_i^\oout<m<\min\bigl(4(l+K+1),M\bigr).
\]
Number the arcs of either band from the outer to the inner end
by $1,\dots,N$. For a past band let $T_k$ be the reduced transfer
of the $k$-th arc. For a future band let $T_k$ be its inverse.
Thus $T_N\cdots T_1$ always maps toward the inner end.

Fix a unit vector $e_i$ in $E^u$ for a past band and in $E^s$
for a future band, at the respective inner mark. These are the
eigenlines of the external block of the adjacent switch. By
Lemma~\ref{lem:ref}(iv) that mark is hyperbolic with
$\abs{g(\fq)}\ge\ee^{2\mu}$ for $\fq\in\mathcal Q$. Fix the
choice of unit vector separately on each side, using the same
one for every path and truncation, including empty bands.
For $0\le k\le k'\le N$ let $D_{k,k'}$ be the product of
$\abs{g(\fq_s)}$ over the arcs numbered in $(k,k']$ that are
returns at hyperbolic marks. The parameter is always that at the
source in chronological order, also for an inverse transfer.
Set
\begin{equation}\label{eq:line}
 P=T_N\cdots T_1,\qquad
 \zeta_0=\frac{P^te_i}{\abs{P^te_i}^2},\qquad
 \zeta_k=T_k\cdots T_1\zeta_0 .
\end{equation}
Then $e_i\cdot\zeta_N=1$. For $N=0$ the conventions are
$P=I$, $D_{0,0}=1$ and $\zeta_0=e_i$.

\begin{lemma}[Lines]\label{lem:lines}
Consider tame paths satisfying the tests at level $\eta_0$.
\begin{steps}{\roman{enumi}}
\item $\abs{T_{k'}\cdots T_{k+1}}\le C_K D_{k,k'}$,
$\abs{P^te_i}\ge C_K^{-1}D_{0,N}$ and $\abs{\zeta_N-e_i}=o(1)$.
\item $\abs{\zeta_k}\le C_K/D_{k,N}\le C_K$ for all $k$.
\item For a second such path with the same band nodes, mark
its objects by a tilde. Then
\[
 \abs{\zeta_k-\tilde\zeta_k}
 \le C_K(D_{k,N}^{-1}+\tilde D_{k,N}^{-1})
          \sum_{k'=1}^N\abs{T_{k'}-\tilde T_{k'}} .
\]
\item Suppose only that the last $n$ arcs agree as nodes and
are returns at the inner mark. The numbers $N,\tilde N$ and
the earlier nodes may differ. Write $\delta_r$ for the difference
of the transfers on the $r$-th arc counted from the inner end,
$r=1,\dots,n$. Then
\[
 \abs{\zeta_N-\tilde\zeta_{\tilde N}}
 \le C_K\Bigl(\ee^{-4\mu n}
             +\sum_{r=1}^n\ee^{-4\mu r}\abs{\delta_r}\Bigr).
\]
\end{steps}
\end{lemma}
\begin{proof}
\emph{Partial products and the inner direction.}
Any consecutive product consists of at most $C_K$ flights and
whole or partial half stays. Lemma~\ref{lem:half} and
\eqref{eq:adj} give the first upper bound in either direction.
For an empty band the remaining claims of (i) follow at once.
For a nonempty band let $C_A,C_B$ be its endpoints in chronological
order, $A<B$, and let $Q$ be the chronological product from
$C_A$ to $C_B$. Thus $P=Q$ in the past and $P=Q^{-1}$ in the
future. Let $h_1<\dots<h_q$ be the hyperbolic marks in $[A,B]$.
Since the inner mark is hyperbolic, $q\ge1$.

Let $G$ be the product of the signed multipliers on all
hyperbolic returns, so $\abs G=D_{0,N}$. In $Q/G$ replace every
normalized hyperbolic half stay by its rank-one term from
Lemma~\ref{lem:half}(i). The error is $o(1)$, since the number
of pieces is bounded in terms of $K$ and all normalized pieces
are bounded. With $u\otimes\nu$ denoting the map $z\mapsto u\,\nu(z)$,
the resulting identity is
\[
 \frac QG=
 \left(\prod_{r=1}^{q-1}\fc_i(h_r,h_{r+1})\right)
 \left(\prod_{A<h_r<B}\epsilon^u_{h_r}(e^u_{h_r})\right)
 (u\otimes\nu)+o(1).
\]
Indeed each strictly interior hyperbolic mark contributes both
halves and hence their pairing $\epsilon^u_{h_r}(e^u_{h_r})$.
The transfer between successive hyperbolic halves on distinct
marks gives exactly \eqref{eq:test}. The endpoint factors are as
follows.
\begin{points}
\item If $h_1=A$, put $\nu=\epsilon^u_{h_1}$. Otherwise put
$\nu=\beta^\iin_{h_1}\mathsf N_-$, where $\mathsf N_-$ maps
from $C_A$ to the cut $(h_1-1,1)$.
\item If $h_q=B$, put $u=e^u_{h_q}$. Otherwise put
$u=\mathsf N_+\alpha^\oout_{h_q}$, where $\mathsf N_+$ maps
from the cut $(h_q,0)$ to $C_B$.
\end{points}
This also covers $q=1$, when there are no tests in the product.
The two outside products $\mathsf N_\pm$, when present, consist
only of flights and pieces of elliptic stays. Their norms and
inverse norms are bounded by $C_K$ even when they contain long
stays. Thus $\abs u,\abs\nu$ are bounded above and away from zero.
The interior pairings are nonzero by $E^u\ne E^s$ and have only
finitely many types. The tests have modulus at least $\eta_0$.
The rank-one main term therefore has norm bounded below by
$C_K^{-1}$.

In the past $h_q=B$ and the image of the main term is
$E^u_B=\RR e_i$. In the future $h_1=A$ and
$P/G=\adj(Q/G)$ by \eqref{eq:adj}. Its main term has the same
norm and its image is $\ker\epsilon^u_A=E^s_A=\RR e_i$.
Thus in both directions
\[
 \abs{P^te_i}\ge C_K^{-1}D_{0,N},\qquad
 \abs{(I-e_i e_i^t)P}=o(1)D_{0,N}.
\]
Since $e_i\cdot\zeta_N=1$ and
$\abs{\zeta_0}=1/\abs{P^te_i}$, projection orthogonal to $e_i$
now gives $\abs{\zeta_N-e_i}=o(1)$. This proves (i).
Writing $P_k=T_k\cdots T_1$ with $P_0=I$ gives (ii) directly,
since $\abs{\zeta_k}\le C_K D_{0,k}/D_{0,N}$.

\emph{Perturbations on a common band.}
Put $\Sigma=\sum_{k'=1}^N\abs{T_{k'}-\tilde T_{k'}}$.
For $\Sigma\ge1$, (iii) follows from (ii). For $\Sigma<1$
expand each factor of $\tilde P_k$ about the corresponding
factor of $P_k$. A term with $r$ perturbations has at most $r+1$
unperturbed segments. Their growth factors multiply to at most
$D_{0,k}$, since each omitted multiplier has modulus at least
one. By (i) the sum of the norms of terms with $r\ge1$
perturbations is at most $C_K D_{0,k}(C_K\Sigma)^r/r!$ for each
$r$. Thus
\[
 \abs{\tilde P_k-P_k}
 \le C_K D_{0,k}\bigl(\exp(C_K\Sigma)-1\bigr)
 \le C'_K D_{0,k}\Sigma .
\]
Exchanging the two paths gives the same bound with $\tilde D_{0,k}$.
For nonzero vectors $x,\tilde x$ one has
\[
 \left|\frac{x}{\abs x^2}-\frac{\tilde x}{\abs{\tilde x}^2}\right|
 =\frac{\abs{x-\tilde x}}{\abs x\abs{\tilde x}} .
\]
Apply this with $x=P^te_i$, $\tilde x=\tilde P^te_i$.
Using the estimate for $k=N$ with $\tilde D_{0,N}$ on the right
and the lower bounds in (i) gives
$\abs{\zeta_0-\tilde\zeta_0}\le C_K\Sigma/D_{0,N}$.
In the identity
\[
 \zeta_k-\tilde\zeta_k
  =P_k(\zeta_0-\tilde\zeta_0)+(P_k-\tilde P_k)\tilde\zeta_0
\]
use the estimate with $\tilde D_{0,k}$ for the second term.
This proves (iii).

\emph{A common last segment.}
For the $r$-th arc counted from the inner end write
$k=N-r+1$, $\tilde k=\tilde N-r+1$ and
$\delta_r=\tilde T_{\tilde k}-T_k$. Since $\det T_k=1$,
\[
 \zeta_k\wedge\tilde\zeta_{\tilde k}
 =\zeta_{k-1}\wedge\tilde\zeta_{\tilde k-1}
   +(T_k\zeta_{k-1})\wedge(\delta_r\tilde\zeta_{\tilde k-1}).
\]
Before this step both vectors have norm at most $C_K\ee^{-2\mu r}$
by (ii) and the gap at the inner mark. The individual $T_k$
are bounded, also for a reversed band. The initial wedge before
the common segment is at most $C_K\ee^{-4\mu n}$ in modulus, and
the changes sum to at most
$C_K\sum_{r=1}^n\ee^{-4\mu r}\abs{\delta_r}$. At the endpoint
both vectors have component one along the same unit vector $e_i$.
Their absolute wedge is exactly the norm of their difference,
proving (iv).
\end{proof}

\subsection{Normalized passive solutions}
We now use the original variables. For a label $i=(l,d)$ solve
\begin{equation}\label{eq:zetad}
 \zeta_i(s+1)=\ee^{-\dm_{i,s}D_s}T_{i,s}\zeta_i(s)
\end{equation}
with value $\zeta_N$ from \eqref{eq:line} at the relevant inner
node $b$. In the past, for $l\ge1$ and $m_i^\iin\le M$, use
$b=s_{m_i^\iin}$ and solve backward on $0\le s\le b$. In the
future, for $m_i^\oout+1\le M$, use $b=s_{m_i^\oout+1}$
and solve forward on $b\le s\le s_M$, using the band truncated
at $C_M$. The two domains are disjoint. The \emph{prepared lines}
\[
 \ell_i^\iin=\RR\,\zeta_i(s_{m_i^\iin}),\qquad
 \ell_i^\oout=\RR\,\zeta_i(s_{m_i^\oout+1})
\]
depend only on the reduced products. At either inner node
$e_i\cdot\zeta_i(b)=1$ and $\zeta_i(b)=e_i+o(1)$.

\begin{lemma}[Normalized passive solutions]\label{lem:zeta}
Let the path up to $C_M$ be tame and satisfy the tests at level
$\eta_0$. For $i=(l,d)$ the following bounds hold on each side
where $\zeta_i$ is defined.
\begin{steps}{\roman{enumi}}
\item In the past $\abs{\zeta_i(s)}\le C_K$ for
$0\le s\le s_{m_i^\iin}$. If $i\ne F_1$ then
\begin{equation}\label{eq:zetafar}
 \abs{\zeta_i(s)}\le\ee^{-\mu H_{l-1}}\qquad
 \begin{cases}
  0\le s\le s_{4(l-K)} &\text{if }l>K,\\
  s=0 &\text{if }1\le l\le K .
 \end{cases}
\end{equation}
\item In the future $\abs{\zeta_i(s)}\le\ve_l^{-1/2}$ for
$s_{m_i^\oout+1}\le s\le s_M$.
\item For two such paths with the same nodes let $\Delta_s$ be
\eqref{eq:Delta}, taking the larger of the two readings at a middle.
In the past, with $b=s_{m_i^\iin}$,
\[
 \abs{\zeta_i(s)-\tilde\zeta_i(s)}
   \le\lambda_l^2\sum_{u<b}\Delta_u\qquad (s\le b).
\]
In the future, with $b=s_{m_i^\oout+1}$ and $\mathcal B_i$
the set of nodes of the truncated future band,
\[
 \abs{\zeta_i(s)-\tilde\zeta_i(s)}
   \le\lambda_l^2\ve_l^{-1}\Bigl(
        \sum_{u\in\mathcal B_i}\Delta_u+
        \sum_{b\le u<s}\vr_{j(u)}\Delta_u\Bigr)\qquad (s\ge b).
\]
\end{steps}
\end{lemma}
\begin{proof}
Let $z_i$ solve the reduced recursion with the same value at $b$.
On the band its values in the order from outer to inner end are
exactly the vectors $\zeta_k$ of \eqref{eq:line}. With $L_i$ as
in \eqref{eq:damp}, the physical values are
\[
 \zeta_i(s)=N_i(s)z_i(s),\qquad
 N_i(s)=
 \begin{cases}
 \exp L_i(s,b) &\text{in the past},\\
 \exp(-L_i(b,s)) &\text{in the future}.
 \end{cases}
\]
The positive sign in the past accounts for inverting the damping
factor at each step. Within a band $N_i(s)=1+o(1)$, so
Lemma~\ref{lem:lines}(ii) gives a bound $C_K$ there.

\emph{Initial values and the far past.}
For $l\ge2$ put $h=4l-4$. Since $K\ge2$,
$\max(0,4(l-K))\le h-1$. Thus the past bands of both $F_l$
and $G_l$ contain edge $h-1$ and hence the entire incoming half
of the long stay at $h$. The band of $G_l$ also contains edge
$h$ and the outgoing half there. For $l=1$ there is no incoming
edge at zero. The band of $G_1$ still contains edge zero and
the entire outgoing half there, while the past band of $F_1$
is empty. The labels $F_0,G_0$ have no introduction. These
and $F_1$ are exactly the three exceptions to the initial
exponential estimate.

For each remaining label put $H=H_{l-1}$. The half stay just
identified has at least $H$ returns. By \eqref{eq:longhyp},
$D_{0,N}\ge\ee^{2\mu H}$. At the outer node $s_*$ of the past
band, Lemma~\ref{lem:lines}(ii) gives
$\abs{z_i(s_*)}\le C_K\ee^{-2\mu H}$. If $l\le K$ then $s_*=0$.
If $l>K$ then $s_*=s_{4(l-K)}$, and for $s\le s_*$,
\[
 z_i(s)=O_i(s,s_*)^{-1}z_i(s_*),\qquad
 \abs{O_i(s,s_*)^{-1}}\le C_1\ee^{\alpha H/64}
\]
by \eqref{eq:adj}, Lemma~\ref{lem:far} and (K2).
In both cases, restoring the scalar factor by \eqref{eq:damp}
gives at the nodes specified in \eqref{eq:zetafar}
\[
 \abs{\zeta_i(s)}
 \le C_K\exp\bigl(-2\mu H+\alpha H/64+\alpha S_l/64\bigr)
 \le\ee^{-\mu H}.
\]
Indeed $S_l\le a^\theta S_{l-1}<2H$ and $H\ge(\log R)^2$.
This proves (i), including the labels introduced at a short stay.

\emph{Future values.}
Beyond the outer node of the future band, if such nodes occur,
the band is complete and its outer node is
$s_*=s_{4(l+K+1)}$. By Corollary~\ref{cor:cost} the continuation
of $z_i$ costs at most $\ve_l^{-1/4}$. Since $N_i\le1$ here,
$\abs{\zeta_i(s)}\le C_K\ve_l^{-1/4}\le\ve_l^{-1/2}$
for large $R$. This proves (ii).

\emph{Differences on a band and the scalar factor.}
For two paths, Lemma~\ref{lem:arcs}(d) gives
\[
 \abs{T_{i,u}-\tilde T_{i,u}}\le C\rho_i\Delta_u,\qquad
 \abs{D_u-\tilde D_u}\le C\Delta_u ,
\]
using the edge of step $u\to u+1$. By \eqref{eq:adj} the first
inequality also holds for the inverse reduced matrices. On a band
$\rho_i\le C_K$. Lemma~\ref{lem:lines}(iii) therefore bounds
the reduced difference everywhere in the band by $C_K$ times
the sum of $\Delta_u$ over its chronological step sources.
At the outer node of a nonexceptional past band the estimate
has the additional factor $\ee^{-2\mu H}$ from both expansion
products. For any node on either side let
$p=\min(s,b)$ and $q=\max(s,b)$. The mean value theorem gives
\[
 \abs{N_i(s)-\tilde N_i(s)}
 \le C\max(N_i(s),\tilde N_i(s))
          \sum_{p\le u<q}\dm_{i,u}\Delta_u .
\]
Here $\dm_{i,u}\le\Up_l/\lambda_{j(u)}
\le\lambda_l\vr_{j(u)}\le\lambda_l$ for large $R$. Within the
band the scalar factors and the $\dm_{i,u}$ are bounded by $C_K$.
Thus the same band sum, with a constant $C_K$, controls the
physical difference there by
\[
 \abs{\zeta_i(s)-\tilde\zeta_i(s)}
 \le N_i(s)\abs{z_i(s)-\tilde z_i(s)}
    +\abs{N_i(s)-\tilde N_i(s)}\abs{\tilde z_i(s)}.
\]
The empty band gives no difference at its unique node.

\emph{Differences outside a past band.}
Let $l>K$ and $s\le s_*$. Put $O=O_i(s,s_*)$. Subtraction gives
\[
 z_i(s)-\tilde z_i(s)=O^{-1}\bigl(z_i(s_*)-\tilde z_i(s_*)\bigr)
       +(O^{-1}-\tilde O^{-1})\tilde z_i(s_*).
\]
The norm of $O^{-1}-\tilde O^{-1}$ equals that of $O-\tilde O$.
Telescope the latter product difference, inserting
$T_{i,u}-\tilde T_{i,u}$ between products from $u+1$ to $s_*$
and from $s$ to $u$. Each of these two products is bounded by
$C_1\ee^{\alpha H/64}$, also on the second path. Since
$\rho_i\le C\lambda_l\vr_{j(u)}\le C\lambda_l$, we obtain
\begin{align*}
 \abs{z_i(s)-\tilde z_i(s)}
 &\le C_K\ee^{-2\mu H+\alpha H/64}\sum_{s_*\le u<b}\Delta_u\\
 &\quad+C_K\lambda_l\ee^{-2\mu H+2\alpha H/64}
                 \sum_{s\le u<s_*}\Delta_u .
\end{align*}
Now use the scalar difference bound together with
$\abs{\tilde z_i(s)}\le C_K\ee^{-2\mu H+\alpha H/64}$ and
\eqref{eq:damp}. The physical difference is at most
\[
 C_K\lambda_l\exp\bigl(-2\mu H+2\alpha H/64+\alpha S_l/64\bigr)
        \sum_{u<b}\Delta_u .
\]
As in (i) the exponent is at most $-\mu H$.

\emph{Differences outside a future band.}
For $s>s_*=s_{4(l+K+1)}$ write
$z_i(s)=O_i(s_*,s)z_i(s_*)$. Telescoping uses two products
of norm at most $\ve_l^{-1/4}$ and the one-step bound
$C\lambda_l\vr_{j(u)}\Delta_u$. Thus
\[
 \abs{z_i(s)-\tilde z_i(s)}
 \le C_K\ve_l^{-1/4}\sum_{u\in\mathcal B_i}\Delta_u
   +C_K\lambda_l\ve_l^{-1/2}
               \sum_{s_*\le u<s}\vr_{j(u)}\Delta_u .
\]
Both scalar factors are at most one. Their difference multiplied
by $\abs{\tilde z_i(s)}$ costs at most
$C_K\lambda_l\ve_l^{-1/4}\sum_{b\le u<s}\vr_{j(u)}\Delta_u$.
Since $\lambda_l\ge R$ and $\ve_l<1$, the bounds on the bands
and on both continuations imply (iii) for large $R$.
\end{proof}

The comparison in (iii) also applies after restriction to a
common prefix, provided both bands used for the comparison have
the same endpoints there. In particular restricting the future
trajectories after a completed band leaves their normalization
unchanged.

\section{The localized linear inverse}\label{sec:inverse}

Fix $M\ge1$ and the half stays up to $C_M$. Each half has at
least $S_0$ returns. For a step $s\to s+1$ on edge $m$, with
$s=(m,k)$, put
\[
 A_s=\partial_y F_{m,k}\bigl(P_{m,k}(\fq^0);\fq^0\bigr).
\]
For every $\gamma\ge0$ we use the same derivative of the
\emph{undamped} ideal map, at the unrounded frequencies with the
chosen factors and with $\fq^0$ fixed. In the application the
energy $\cT_s$ and passive pairs are given by the input path.
Their effects and those of damping enter the data and boundary
lines of the linear problem. The update of the energy is separate.
The sequences of matrices indexed by $k\in\ZZ$ form a finite list
by periodicity of the factors and the finitely many reflections.
On a planar edge $A_s$ is a $2\times2$ matrix. On a switch we have
\[
 A_s=\begin{pmatrix}
 A_s^{\inn\inn}&A_s^{\inn\ext}\\
 A_s^{\ext\inn}&A_s^{\ext\ext}
 \end{pmatrix},\qquad
 \abs{A_s^{\inn\ext}}+\abs{A_s^{\ext\inn}}\le C\ee^{-\mu d_s}.
\]
Indeed, on either tail the return derivative differs from the
block diagonal derivative at the corresponding mark by
$O(\ee^{-\mu d_s})$, by smoothness and
Lemma~\ref{lem:ref}(iii), (iv). The flight has $d_s=0$.
At mark $m$ denote the expanding and contracting lines of the
internal return block by $E^u_{m,\inn},E^s_{m,\inn}$. The internal
block agrees on the two incident edges, including at a change of
time unit. Write $E^u_{m,\ext},E^s_{m,\ext}$ for the corresponding
lines of the external block of the switch incident to the mark.

We seek vectors $\xi_s$ on the nodes of each edge $m<M$, with
one internal pair and, on a switch, one external pair. At a common
middle $C_m$, $0<m<M$, the two internal pairs must agree.
Each step uses both endpoints in the coordinates of its own edge.
The equations are
\begin{align}
 &\xi_{s+1}-A_s\xi_s=\mathsf r_s\qquad(0\le s<s_M),\label{eq:lin1}\\
 &\nu_0\cdot\xi_0^\inn=\mathsf b_0,\qquad \nu_M\cdot\xi_{s_M}^\inn=\mathsf b_M,\label{eq:lin2}\\
 &\nu_m^+\cdot\xi^\ext_{(m,-n_m^+)}=\mathsf b_m^+,\qquad
   \nu_m^-\cdot\xi^\ext_{(m,1+n_{m+1}^-)}=\mathsf b_m^-\qquad\text{for each switch }m<M.\label{eq:lin3}
\end{align}
The unit covectors $\nu_0,\nu_M$ annihilate $E^u_{0,\inn}$ and
$E^s_{M,\inn}$, respectively. The unit covectors $\nu_m^+,\nu_m^-$
annihilate given lines $\ell_m^+,\ell_m^-$. In the application
these are the prepared lines at introduction and removal.
The physical passive transfer is $\ee^{-\dm_i D_s}$ times the
reduced one on the edge of step $s$. Thus in either direction of
propagation the product $P$ in \eqref{eq:line} changes only by a
positive scalar, which cancels in the inner endpoint vector
$\zeta_N=PP^t e_i/\abs{P^t e_i}^2$.

The system is square. For the $s_M+1$ internal pairs we have
$s_M$ vector recursions and two scalar conditions. Each switch
with $N+1$ nodes adds $N+1$ external pairs, $N$ vector recursions
and two scalar conditions.

A positive weight $\ww_s$, $0\le s\le s_M$, is \emph{admissible}
if $\ww_{s+1}/\ww_s$ lies in $[\ee^{-\alpha},\ee^\alpha]$
when $j(s+1)=j(s)$ and in
$[a^{-1}\ee^{-\alpha},a\ee^\alpha]$ otherwise. For example,
$\ww_s=\vr_{j(s)}$ is admissible, since
$a^{-1}\vr_j\le\vr_{j+1}\le\vr_j$ by \eqref{H1} and
$\vr_j=\Up_j/\lambda_j$. More generally, so is
\[
 \ww_s=\vr_{j(s)}\ee^{-\alpha\max(b-s,0)}+\delta_0
 \qquad (b\in\RR,\ \delta_0\ge0).
\]
Indeed the exponential changes by a factor in $[1,\ee^\alpha]$
in one step, and adding the same nonnegative constant to both
weights moves their ratio towards one. The scale $\vr_j$ measures
errors, while the unit of time on the edge is $1/\lambda_j$.

Put
\[
 \abs{\xi}_\ww=\sup_s\max\Bigl(
 \frac{\abs{\xi_s^\inn}}{\ww_s},\,
 \frac{\abs{\xi_s^\ext}}{\ee^{-\alpha d_s}\ww_s}\Bigr).
\]
The second quotient is included only on switches. At a middle
use the switch reading for this quotient and its distance $d_s$.
For $\mathsf r$ use the same formula on steps, with both weights
evaluated at the \emph{source} $s$. Finally set
\[
 \abs{\mathsf b}_\ww=\max\Bigl(
 \frac{\abs{\mathsf b_0}}{\ww_0},
 \frac{\abs{\mathsf b_M}}{\ww_{s_M}},
 \sup_m\frac{\abs{\mathsf b_m^+}}{\ee^{-\alpha n_m^+}\ww_{s_m}},
 \sup_m\frac{\abs{\mathsf b_m^-}}{\ee^{-\alpha n_{m+1}^-}\ww_{s_{m+1}}}\Bigr),
\]
where the suprema run over switches. We measure distance between
lines by the norm of the difference of their orthogonal projections.

\begin{lemma}\label{lem:inverse}
There are constants $\kappa_1>0$, $R_1$ and $C_{\mathrm{inv}}$,
depending only on the finite chain and the chosen factors, with
the following property. For $R\ge R_1$, any $M\ge1$, any
admissible weight and lines satisfying
\begin{equation}\label{eq:lineclose}
 \abs{\ell_m^+-E^u_{m,\ext}}\le\kappa_1,\qquad
 \abs{\ell_m^--E^s_{m+1,\ext}}\le\kappa_1,
\end{equation}
the system \eqref{eq:lin1}--\eqref{eq:lin3} has a unique solution
for all $\mathsf r,\mathsf b$, and
\[
 \abs{\xi}_\ww\le
 C_{\mathrm{inv}}(\abs{\mathsf r}_\ww+\abs{\mathsf b}_\ww).
\]
\end{lemma}

\begin{proof}
At each mark choose a basis of unit expanding and contracting
eigenvectors in each pair. Use the same internal basis on both
edges at a common middle. The changes of basis and their inverses
are uniformly bounded since the list is finite. Fix $\kappa_1$
so small that in \eqref{eq:lin3} the absolute value of $\nu_m^+$
on the contracting unit vector at the left end and that of $\nu_m^-$
on the expanding unit vector at the right end are bounded below
by a common positive constant. This is possible by separation of the
two eigenlines in each block.

\emph{Scales on a single edge.}
Write $s(k)$ for its chronological node index, with
$k_-=-n_m^+\le k\le k_+=1+n_{m+1}^-$.
Only the step into $k_+$ can change generation. Set
\[
 v_k=\ww_{s(k)}\quad(k<k_+),\qquad v_{k_+}=v_{k_+-1}.
\]
The ratios of successive $v_k$ in either direction are at most
$\ee^\alpha$. The ratio of $v_{k_+}$ to $\ww_{s(k_+)}$ and its
reciprocal are at most $a\ee^\alpha$, also at $C_M$. This bounds
the ratio of the two scales at each common middle in both directions.
For $k\le0$ use the block basis $Q_k$ at mark $m$, and for
$k\ge1$ the one at mark $m+1$. Put
\[
 \xi_{s(k)}=v_k Q_k \mathsf D_k X_k,\qquad
 \mathsf D_k=\diag(I_2,\ee^{-\alpha d_{s(k)}}I_2)
\]
on a switch, with $\mathsf D_k=I_2$ on a planar edge.
The maximum of the absolute coordinates of all $X_k$ on all
edges is uniformly equivalent to $\abs{\xi}_\ww$.
In these coordinates the step matrix and forcing become
\[
 \frac{v_k}{v_{k+1}}\mathsf D_{k+1}^{-1}Q_{k+1}^{-1}A_{s(k)}Q_k \mathsf D_k,
 \qquad
 v_{k+1}^{-1}\mathsf D_{k+1}^{-1}Q_{k+1}^{-1}\mathsf r_{s(k)} .
\]
The forcing is bounded by $C\ee^{2\alpha}\abs{\mathsf r}_\ww$,
since $v_k$ equals the source weight and the two distances in a
step on the same edge differ by at most one.

Suppose the estimate fails. Taking $R\to\infty$, normalize the
maximum of the absolute coordinates of $X$ to one and arrange
$\delta:=\abs{\mathsf r}_\ww+\abs{\mathsf b}_\ww\to0$.
All half stays tend to infinity uniformly, since
$S_0\ge(\log R)^2$ by \eqref{H2}. This lower bound suffices here,
independently of the rate at which $D_R$ tends to zero.

\emph{Control at the cuts.}
For every fixed integer $L\ge1$, the maximum of $\abs{X_k}$
over $-L\le k\le 1+L$ and over all edges tends to zero. Otherwise
there are edges on which $\abs{X_k}$ stays bounded away from zero
at some index in this window. Pass to a subsequence with a single
edge type and a fixed such index. The physical vectors
$\xi_{s(k)}/v_0$ on these edges are bounded by $C\ee^{\alpha\abs k}$
and have norms bounded away from zero at the chosen index, since
$v_k/v_0\ge\ee^{-\alpha\abs k}$ and $\mathsf D_k^{-1}$ is bounded there.
Each fixed step is eventually interior, with $\abs{\mathsf r_{s(k)}}/v_0\le C\delta\ee^{\alpha\abs k}$.
A diagonal subsequence thus gives a nonzero homogeneous solution on
$\ZZ$ along one complete ideal connection. Its growth bound
contradicts Lemma~\ref{lem:ref}(v), since $\alpha=\mu/4$.

\emph{Propagation to the ends.}
Let $U_k,V_k$ be the maximum absolute expanding and contracting
coordinates of $X_k$, respectively, over the pairs at that node.
Put $q=\ee^{-2\mu+2\alpha}<1$ and
$\eta_L=C\ee^{-(\mu-\alpha)L}$. For steps on either tail with
$d=d_{s(k)}\ge L\ge1$ we have
\[
 V_{k+1}\le q V_k+\eta_L+C\delta,\qquad
 U_k\le q U_{k+1}+\eta_L+C\delta.
\]
Indeed, replacing $A_{s(k)}$ by the mark derivative gives a
diagonal matrix in the scaled coordinates. The contracting
multipliers and the reciprocals of the expanding ones have
modulus at most $q$ by Lemma~\ref{lem:ref}(iv) and the two scale
ratios. The error in this matrix is at most
$C\ee^{-\mu d}\ee^{\alpha(d+1)}$ because the inverse external
scale occurs at the receiving node. Acting on $X_k$ it gives the
stated additive error. The second inequality follows by solving
each expanding scalar equation for its input.

Propagate $U$ backward from $-L$ to $k_-$ and $V$ forward from
$1+L$ to $k_+$. At every intermediate node the accumulated error
is at most $(\eta_L+C\delta)/(1-q)$. Taking the limit superior first
along the sequence of systems and then letting $L\to\infty$
shows that $U_{k_-}$ and $V_{k_+}$ tend to zero uniformly over the
edges.

\emph{Matching and the reverse estimates.}
The remaining endpoint coordinates tend to zero as well. At a
common middle, let $v^-,v^+$ and $X^-,X^+$ denote the scales
and vectors on the preceding and following edges. Equality of
the physical internal pairs gives
$v^-(X^-)^\inn=v^+(X^+)^\inn$. Thus the contracting coordinate
passes from the preceding edge to the following one with factor
$v^-/v^+$, and the expanding coordinate passes in the reverse
direction with factor $v^+/v^-$. Both factors are at most
$a\ee^\alpha$.
At $C_0,C_M$ the missing internal coordinates are bounded by
$C\delta$ by \eqref{eq:lin2}. On each switch the normalized right
sides of \eqref{eq:lin3} are at most $a\ee^\alpha\delta$ in
absolute value. By the choice of $\kappa_1$, the external contracting
coordinate at $k_-$ is therefore bounded by $C(U_{k_-}+\delta)$,
and the external expanding coordinate at $k_+$ by
$C(V_{k_+}+\delta)$.

Now propagate $V$ forward from $k_-$ and $U$ backward from $k_+$
to the window $[-L,1+L]$. Together the two passes bound the limit
superior of the maximum over all coordinates by $\eta_L/(1-q)$,
since the values in the window and at the ends tend uniformly to
zero for each fixed $L$. Letting $L\to\infty$ contradicts the
normalization. This proves the uniform estimate.
Injectivity and hence bijectivity follow since the system is square.
For a fixed finite itinerary the solution depends continuously on
the covectors and data by continuity of matrix inversion.
\end{proof}

\begin{remark}\label{rem:jump}
One may prescribe jumps
$\mathsf j_m=\xi^{\inn,+}_{s_m}-\xi^{\inn,-}_{s_m}$ at the
interior middles, where the two readings belong to edges $m$ and
$m-1$, respectively. Keep the minus reading as the common unknown.
In \eqref{eq:lin1} at $s=s_m$ add $A_s(\mathsf j_m,0)$ to the
right side, omitting the zero slot on a planar edge. On a switch
the added external term is at most
$C\ee^{-\mu n_m^+}\abs{\mathsf j_m}$, so its contribution after
division by the external scale is at most
$C\ee^{-(\mu-\alpha)n_m^+}\abs{\mathsf j_m}/\ww_{s_m}$.
Thus for $J_{\rm mid}=\max_{0<m<M}\abs{\mathsf j_m}/\ww_{s_m}$, taken
as zero if there is no jump, the estimate including both readings is
\[
 \abs{\xi}_\ww\le
 C_{\mathrm{inv}}(\abs{\mathsf r}_\ww+\abs{\mathsf b}_\ww+C J_{\rm mid})+J_{\rm mid} .
\]
The last $J_{\rm mid}$ accounts for restoring the plus readings.
\end{remark}

\section{The induction}\label{sec:induct}

Fix an exponent $\theta\in(0,1)$ and a family
$(\Up_j,S_j,H_j)_{j\ge0}$ satisfying \eqref{H1}--\eqref{H3}.
We distinguish the full energy $\cT_s$ from the active energy
$E'_s=\cT_s-V_s-M_\beta(X_s)$ in \eqref{eq:q}. At a middle the
full energy is single valued. The active energy can change when
labels change roles. For $\gamma=0$ every loss vanishes and
$\cT_s=E$ along an orbit, while $E'_s$ can still vary. Write
\[
 r_s=\vr_{j(s)},\qquad \vr_j=\Up_j/\lambda_j,\qquad
 D_R=\sum_{j\ge0}H_{j+1}\vr_j .
\]
Here $j(s_m)=j(m)$ even in the incoming reading of a middle. The two
edge scales there differ by a factor of at most $a$. The scale $r_s$
measures errors. The time unit of a step starting at $s$ is
$1/\lambda_{j(s)}$. We use
\[
 \sum_s r_s\le C D_R=o(1),\qquad
 \sum_{l\ge0}\lambda_l^b\ve_l^c=o(1)\qquad (b\ge0,\ c>0)
\]
by \eqref{eq:sumrho} and \eqref{eq:epssmall}. Indeed
$S_l\ge(\log\lambda_l)^2$ gives a bound by $\lambda_l^{-2}$ for
each summand of the second series once $R$ is large.

\paragraph{Order of the constants.}
We first fix the finite chain, the neighborhoods $\mathcal Q,\mathcal X$
and $\mu$ in Lemma~\ref{lem:ref}, then $\alpha=\mu/4$ and $C_a$.
Next come $r_0,C$ in Lemma~\ref{lem:arcs} and $C_1,K_0,\rho_*,C_2$
in Lemmas~\ref{lem:far} and \ref{lem:old}. Using the exponent
$\theta$ in \eqref{H1}, choose $K$, then $W=4K+6$, $p$ and the
factors $\varpi,\chi_l$ of Lemma~\ref{lem:factors}. The resulting
finite list of types fixes the bounds in Lemma~\ref{lem:half}.
These give $c,c'$ in Step~2 and allow us to fix $\eta_0$. Only
then do we use the constants of Lemmas~\ref{lem:lines} and
\ref{lem:zeta}. Next choose $\kappa_1,C_{\mathrm{inv}}$ from
Lemma~\ref{lem:inverse} and $C_*$ from Lemma~\ref{lem:apriori}.

Step~5 fixes $C_5$, then $C_4$, then $\hat C$. The first two depend
only on the finite chain and its fixed neighborhoods. We can now
fix the remaining constants $C_K$, including the one for the loss
of test level. For \eqref{eq:tame} take a common majorant $\kappa(R)$
of the bounds in Step~3 and Lemma~\ref{lem:apriori}, using in that
lemma the single enlargement $C'$ from Step~6. The lower bound for
$R$ is chosen last. It may depend on the fixed family, in particular
on the rate in \eqref{H3}, or in \eqref{W2} for the undamped choice
of Section~\ref{sec:waits}. All estimates are uniform in the stage,
the admissible integer choices and the labels.

\subsection{Stage solutions}

For $M\ge0$ put
\[
 \mathcal L_M=\{F_0,G_0\}\cup\{i=(l,d):l\ge1,\ m_i^\iin<M\}.
\]
For $M\ge1$ these are exactly the labels active on some edge $m<M$.

\begin{definition}\label{def:stage}
Given $M\ge1$ and $n_0^+,\ldots,n_{M-1}^+$, a \emph{stage-$M$ solution}
is an orbit of \eqref{eq:full} up to $C_M$, with $\cT_0=E$ and support
contained in $\mathcal L_M$, satisfying the following conditions.
\begin{steps}{S\arabic{enumi}}
\item At every node and in each reading,
\[
 \abs{y_s^\inn-P_s^\inn(\fq_s)}\le C_*r_s,\qquad
 \abs{y_s^\ext-P_s^\ext(\fq_s)}\le C_*\ee^{-\alpha d_s}r_s .
\]
The external inequality applies on switches.
\item All passive labels satisfy \eqref{eq:small}.
\item The reduced transfers satisfy \eqref{eq:tests} at level $\eta_0$,
including the tests for labels yet to be introduced.
\item For $M>0$ take the internal errors at $C_0,C_M$ relative to the
truncated reference nodes $P_{0,-n_0^+}(\fq^+_0)$ and
$P_{M-1,1+n_M^-}(\fq^-_{s_M})$, respectively. They belong to
$E^u_{0,\inn}$ and $E^s_{M,\inn}$, respectively. At every switch $m<M$,
with introduced label $i$ and removed label $i'$,
\[
 Z_i(s_m)\in\ell_i^\iin,\qquad Z_{i'}(s_{m+1})\in\ell_{i'}^\oout .
\]
\end{steps}
Here $C_*$ is fixed in Lemma~\ref{lem:apriori}. The lines are computed
from the orbit itself as in Section~\ref{sec:lines}, truncating the
bands at $C_M$. In particular $\ell_{i'}^\oout=E^s_{M,\ext}$ if
$m=M-1$. Stage zero has no arcs. We retain $s_0=0$ and the energy
$E$, and the tests are vacuous at every level.
\end{definition}

By \eqref{eq:refdecay} and (S1), on a switch we have
\begin{equation}\label{eq:zsize}
 \abs{y_s^\ext}\le C\ee^{-\mu d_s}
       + C_*r_s\ee^{-\alpha d_s}\le C\ee^{-\alpha d_s}.
\end{equation}
A label $i=(l,d)$ introduced on $m$ and removed on $m'$ has
$j(m)=l-1$ and $j(m'+1)=l$. By \eqref{H1}, \eqref{eq:hm} and $a<2$,
\[
 n_m^+\ge S_{l-1}\ge a^{-\theta}S_l\ge S_l/2,\qquad
 n_{m'+1}^-\ge S_l .
\]
Hence
\begin{equation}\label{eq:zends}
 \abs{Z_i(s_m)}\le C\ve_l^2,\qquad
 \abs{Z_i(s_{m'+1})}\le C\ve_l^4 .
\end{equation}
Each bound applies when the corresponding endpoint is present.
The second also applies to $F_0,G_0$. For any fixed enlargement of
$C_*$ in (S1) the same bounds hold once $R$ is large enough, since
$\sup_s r_s=o(1)$.

\begin{lemma}\label{lem:linearize}
Consider a step from $s$ on an edge of generation $j$ and two states
$\bZ,\tilde\bZ$ satisfying \eqref{eq:near} at $s$, with equal passive
pairs and equal full energy $\cT$. For a small $\kappa'>0$ assume
\[
 \begin{aligned}
 &\abs{y^\inn-P_s^\inn(\fq^0)}\le\kappa',\qquad
   \abs{y^\ext-P_s^\ext(\fq^0)}\le\kappa'\ee^{-\alpha d_s},\\
 &\vr_j+\abs{\cT-E}+
    \sum_{i=(l,d)\ \mathrm{passive}}\lambda_l^2\abs{Z_i}^2\le\kappa',
 \end{aligned}
\]
with the same coordinate bounds for $\tilde y$. The sum is
$N_2(\bZ)\le R^{-2}N_4(\bZ)\le R^{-2}r_0^2$ by \eqref{eq:near},
since $\lambda_l\ge R$. Set $\xi=y-\tilde y$ and
$\mathsf r=G_s(\bZ)-G_s(\tilde\bZ)-A_s\xi$. Then
\[
 \abs{\mathsf r^\inn}\le C\kappa'\abs\xi,\qquad
 \abs{\mathsf r^\ext}\le C\kappa'
    \bigl(\abs{\xi^\ext}+\ee^{-\alpha d_s}\abs{\xi^\inn}\bigr).
\]
The same bounds hold for
$F_s(y;\fq)-F_s(\tilde y;\fq)-A_s\xi$ under the coordinate bounds
and $\abs{\fq-\fq^0}\le\kappa'$.
\end{lemma}
\begin{proof}
Along the segment from $\tilde y$ to $y$ keep the passive pairs
and $\cT$ fixed and reconstruct the low velocity as in
Section~\ref{sec:arcs}. Thus $\fq$ is also fixed, and the segment
in section coordinates stays in \eqref{eq:near}. By
Lemma~\ref{lem:arcs}(c) and uniform smoothness of the ideal maps,
$\partial_yG_s=A_s+O(\kappa')$. This proves the internal bound
and both bounds on a flight, where $d_s=0$. On a switch return write
$z=y^\ext$, $P=P_s(\fq^0)$ and let $T(y)$ be the physical external
transfer for the fixed energy and passive pairs. With
$\mathcal T_s=\mathcal T_s(\cdot;\fq^0)$ we have
\[
 \begin{aligned}
 \mathsf r^\ext={}&(T(y)-\mathcal T_s(P))(z-\tilde z)\\
 &+(T(y)-T(\tilde y)-\partial_y\mathcal T_s(P)\xi)\tilde z
   +(\partial_y\mathcal T_s(P)\xi)(\tilde z-P^\ext).
 \end{aligned}
\]
The first matrix difference is $O(\kappa')$ by
Lemma~\ref{lem:arcs}(b) and $\abs{\fq(\bZ)-\fq^0}\le C\kappa'$.
The second line is $O(\kappa'\ee^{-\alpha d_s}\abs\xi)$ by
Lemma~\ref{lem:arcs}(c), $\abs{\tilde z}\le C\ee^{-\alpha d_s}$
and the assumed bound on $\tilde z-P^\ext$. The ideal statement
follows by the same calculation with the ideal transfers.
\end{proof}

\begin{lemma}[A priori bound]\label{lem:apriori}
There is $C_*\ge1$, depending only on the finite chain and the
chosen factors, such that for each fixed $C'\ge C_*$ there is a
threshold $R(C')$ for the given family above which the following
holds for every $M\ge1$.
An orbit with the support and initial energy of Definition~\ref{def:stage}
satisfying \textup{(S2)}--\textup{(S4)} and \textup{(S1)} with
$C'$ in place of $C_*$ satisfies \textup{(S1)} with $C_*$.
\end{lemma}
\begin{proof}
By \eqref{eq:qdrift}, $0\le E-\cT_s\le C D_R$. Hence (S2) and
\eqref{eq:sigma} give $\fq_s-\fq^0=o(1)$ throughout.
At a middle there is one energy, so the parameter jump is bounded
by the sum of squares of the pairs changing roles, times a constant.
Each label changes roles at most twice. By \eqref{eq:qdrift},
\eqref{eq:sumrho} and \eqref{eq:zends}, the path is tame with a
bound depending on $C'$.

Set $w_s=y_s-P_s(\fq_s)$ in each reading. On the edge of a step
$P_{s+1}(\fq)=F_s(P_s(\fq);\fq)$, so
\[
 \begin{aligned}
 w_{s+1}-A_sw_s={}&G_s(\bZ_s)-F_s(y_s;\fq_s)\\
 &+F_s(y_s;\fq_s)-F_s(P_s(\fq_s);\fq_s)-A_sw_s\\
 &+P_{s+1}(\fq_s)-P_{s+1}(\fq_{s+1}).
 \end{aligned}
\]
Use the norms of Section~\ref{sec:inverse} with the admissible weight
$r_s$. The three lines have norms at most $C$, $o(1)C'$ and $C$,
respectively. For the first use Lemma~\ref{lem:arcs}(b). On a switch
return the external matrix difference acts on $y_s^\ext$, bounded
by \eqref{eq:zsize}. On a flight $d_s=0$. For the second use
Lemma~\ref{lem:linearize} with $\kappa'=o(1)$, using
\eqref{eq:refdecay} also for the derivative in $\fq$. The third
uses \eqref{eq:qdrift} and
$\abs{\partial_\fq P_{s+1}^\ext}\le C\ee^{-\mu d_{s+1}}
\le C\ee^{-\alpha d_s}$ on that edge.

At an interior middle $C_m$ the internal jump of $w$ is
\[
 P^\inn_{m-1,1+n_m^-}(\fq^-_{s_m})-
 P^\inn_{m,-n_m^+}(\fq^+_{s_m})
 =O\bigl(\ee^{-\mu n_m^-}+\abs{\fq^+_{s_m}-\fq^-_{s_m}}\bigr)
 =o(1)r_{s_m}.
\]
Indeed any pair changing roles there has size $O(\ee^{-\alpha n_m^-})$
by \eqref{eq:zsize}, and $r_{s_m}\ge\lambda_{j(m)}^{-1}$.
Since $w$ uses those same truncated nodes, (S4) says exactly that the
two internal boundary values in \eqref{eq:lin2} vanish.
For a unit covector $\nu$ annihilating the prescribed external line,
the residual at either switch endpoint is
\[
 \nu\cdot w^\ext_s=-\nu\cdot P^\ext_s(\fq_s)
 =O(\ee^{-\mu d_s})=o(1)\ee^{-\alpha d_s}r_s
\]
by \eqref{eq:epssmall}. The lines satisfy \eqref{eq:lineclose} by
Lemma~\ref{lem:lines}(i). Lemma~\ref{lem:inverse} and
Remark~\ref{rem:jump} now give
$\abs w_r\le C_{\mathrm{inv}}(C+o(1)(1+C'))$.
Here $C$ is independent of $C'$. We may take
$C_*=1+C_{\mathrm{inv}}(C+1)$.
\end{proof}

\subsection{Weights}
Write $x^+=\max(x,0)$. For $M\ge0$ and $0\le s\le s_{M+1}$ put
\begin{equation}\label{eq:weight}
 \delta_M=\exp\bigl(-\alpha S_{(j(M)-K-2)^+}/16\bigr),\qquad
 \ww_s^M=r_s\ee^{-\alpha(s_M-s)^+}+\delta_M .
\end{equation}

\begin{lemma}\label{lem:weights}
For the fixed family and all sufficiently large $R$, the following
assertions hold for every $M\ge0$ and every admissible choice of
the integers $n_m^+$.
\begin{steps}{\roman{enumi}}
\item The weight $\ww^M$ is admissible and
$\delta_M\le\ww_s^M\le2r_s$ for $0\le s\le s_{M+1}$.
\item For each $M$ take the maximum over the entire finite set
of admissible prefixes $(n_0^+,\ldots,n_M^+)$, recomputing the
node indices and weights for each prefix. Put
\[
 B_M=\max_{n_0^+,\ldots,n_M^+}
       \sum_{s=0}^{s_{M+1}}\ww_s^M .
\]
Then $B_M\le C H_{j(M)+1}\vr_{j(M)}$ and
$\sum_{M\ge0}B_M\le C D_R=o(1)$.
\item For $u\le s\le s_{M+1}$,
\[
 \ww_u^M\le\min\{a^{j(s)-j(u)},a^2\}\ww_s^M,\qquad
 \sum_{t<s}r_t\ww_t^M\le C D_R\ww_s^M .
\]
\item If $l\le j(M)-K-3$, then $\ww_s^M\le2\delta_M$ up to
$C_{4(l+K+1)}$. If $l\ge j(M)-K-2$, then $\ve_l^{1/4}\le\delta_M$.
\end{steps}
\end{lemma}
\begin{proof}
Put $j=j(M)$, $q=(j-K-2)^+$ and $f_s=\ww_s^M-\delta_M$.
Since $\log\lambda_{j+1}\le\log\lambda_q+(K+3)\log a$ and
$S_q\ge(\log\lambda_q)^2$, we have
$\delta_M\le\lambda_{j+1}^{-2}\le\vr_{j+1}^2$ for large $R$.
In particular $\delta_M\le r_s$. Admissibility follows from
$a^{-1}\vr_j\le\vr_{j+1}\le\vr_j$ as in Section~\ref{sec:inverse}.
This proves (i).

For (iii) the bound with $a^{j(s)-j(u)}$ holds for both terms of
\eqref{eq:weight}. If $u\le v\le s_M$, every complete generation
between them has at least $8S_0$ steps, so
$j(v)-j(u)\le1+(v-u)/(8S_0)$. For large $R$ this gives
\[
 f_u\le a\exp\bigl(-(\alpha-(\log a)/(8S_0))(v-u)\bigr) f_v
      \le a\ee^{-\alpha(v-u)/2}f_v .
\]
On the new edge the generation changes at most once, at its last
node. Hence $f_u\le a^2f_s$ for all $u\le s$, and adding $\delta_M$
gives the same bound for the weights. The sum in (iii) follows from
\eqref{eq:sumrho}.

For (ii) use the exponential bound with $v=s_M$ and sum the geometric
series to bound $\sum_{u<s_M}f_u$ by $C\vr_j$. On the new edge
$f_s\le\vr_j$ and there are at most $CH_{j+1}$ nodes. Since
$\delta_M\le\vr_{j+1}^2\le\vr_j r_s$, the constant term contributes at
most $C D_R\vr_j$ to the whole row. These bounds precede the maximum
over prefixes. Since $D_R\le1\le H_{j+1}$ for large $R$, this gives
the asserted bound on $B_M$. Each $j$ occurs four times, so summing
over $M$ proves (ii).

For the first case of (iv), $4(l+K+1)\le4(j-2)$, leaving at least
$S_q$ steps before $C_M$. Thus $f_s\le\ee^{-\alpha S_q}\le\delta_M$.
In the other case $S_l\ge S_q$ and
$\ve_l^{1/4}=\ee^{-\alpha S_l/16}$.
\end{proof}

\subsection{One more edge}

\begin{proposition}\label{prop:extend}
Fix the chain, the factors and the choices preceding them as above.
There are constants $C_4,\hat C,C_K\ge1$ independent of the family
of waits, with $C_4$ depending only on the finite chain and its fixed
neighborhoods. For each fixed family satisfying \eqref{H1}--\eqref{H3}
there exists $R_0$ such that for every $R\ge R_0$, every $M\ge0$
and every admissible prefix $(n_0^+,\ldots,n_{M-1}^+)$ the following
holds.
Let $\hat\bZ$ be a stage-$M$ solution with tests at level
$\eta\in[\eta_0,2\eta_0]$. For the given prefix suppose
\[
 \eta'=\eta-C_K\max_{n_M^+}\sum_{s\le s_{M+1}}\ww_s^M
          \ge\eta_0 ,
\]
where only the last integer varies over its $W+1$ admissible values.
This maximum is bounded by $B_M$. There is a choice of $n_M^+$
extending the given prefix and a stage-$(M+1)$ solution $\bZ$ with
tests at level $\eta'$. For $s\le s_M$, in every common reading,
\[
 \begin{aligned}
 &\abs{y_s-\hat y_s}\le2\hat C\ww_s^M,\qquad
   \abs{\cT_s-\hat\cT_s}\le C_4\ww_s^M,\\
 &\abs{Z_i(s)}\le\ve_l,\qquad
   \abs{Z_i(s)-\hat Z_i(s)}\le\ve_l^{1/2}\ww_s^M
      \quad (i=(l,d)\text{ passive}).
 \end{aligned}
\]
Use $\hat Z_i=0$ for a newly added label. In the empty case the
only comparison is with $\hat\cT_0=E$.
\end{proposition}
\begin{proof}
Write $\ww_s=\ww_s^M$ and $j=j(M)$. Constants denoted by $C$ are
independent of the box constants $C_4,\hat C$. Bounds denoted by
$C'$ or $C_K$ may depend on both. Every $o(1)$ is taken with these
constants fixed as $R\to\infty$.

\medskip\noindent\textbf{Step 1. The model on the new edge.}
Let $\mathcal O$ consist of the labels $i=(l,d)$ with $l\le j-K-3$.
They are passive on edges $M-1,M$, and their future bands end by
$C_{4(l+K+1)}$, with $4(l+K+1)\le M-8$. For $i\in\mathcal O$ set
$s_i^\oout=s_{m_i^\oout+1}$. For $M\ge1$ the old orbit is tame by
the first paragraph of the proof of Lemma~\ref{lem:apriori}. By (S4),
\eqref{eq:zends} and Lemma~\ref{lem:zeta}(ii),
\begin{equation}\label{eq:oldsize}
 \abs{\hat Z_i(s)}
  =\abs{e_i\cdot\hat Z_i(s_i^\oout)}\,\abs{\hat\zeta_i(s)}
  \le C\ve_l^{7/2}\qquad (s_i^\oout\le s\le s_M).
\end{equation}

For $m=M,M+1$ take the ideal periodic orbit through $P_m(\fq)$.
Its period $T_m(\fq)$ is measured in the time unit of edge $M$,
also when $M+1$ changes generation. Denote its active labels by $\mathcal I_m^\circ$.
For $i\in\mathcal O$ let $U^\circ_{m,i}(\fq)$ be the transfer over
this period of the passive equation
$x'=\rho_i v$, $v'=-\rho_i c x-2\dm_i v$, using the coefficient of
the periodic orbit and the actual $\rho_i,\dm_i$ on edge $M$.
For pairs $Z=(Z_i)_{i\in\mathcal O}$ put
\[
 \loss^\circ_m(\fq,Z)=4\int_0^{T_m(\fq)}
   \left(\sum_{i\in \mathcal I_m^\circ}\dm_i v_i^2+
         \sum_{i\in\mathcal O}\dm_i v_i^2\right)\dd\tau .
\]
The first velocities come from the ideal orbit, and the others from
the damped passive equations with initial data $Z_i$.

Start at $s_M$ with the old terminal energy $\hat\cT_{s_M}$
and the pairs $\hat Z_i(s_M)$ for $i\in\mathcal O$. For $M=0$
take $\hat\cT_0=E$ and $\mathcal O=\varnothing$. In the new
reading use the parameter and update rule
\[
 \begin{aligned}
 X&=\sum_{i\in\mathcal O}\hat x_i(s)^2,\qquad
 V=\sum_{i\in\mathcal O}\hat v_i(s)^2,\qquad
 \hat\fq_s=(\beta+X,\hat\cT_s-V-M_\beta(X)),\\
 \hat Z_i(s+1)&=U^\circ_{m,i}(\hat\fq_s)\hat Z_i(s),\qquad
 \hat\cT_{s+1}=\hat\cT_s-\loss^\circ_m(\hat\fq_s,\hat Z(s)).
 \end{aligned}
\]
First compute a common prefix of $n_M^-+W$ steps with $m=M$,
writing its parameters as $\fq^\natural(r)$ for $0\le r\le n_M^-+W$.
For a candidate $n=n_M^+$ keep the first $n$ steps, so
$\hat\fq_{(M,-n+r)}=\fq^\natural(r)$ for $0\le r\le n$.
Use $m=M+1$ for the step at $k=0$ and the $n_{M+1}^-$ remaining
steps. Thus the auxiliary update already uses the target period at
the flight. Set all other passive pairs to zero and
$\hat y_s=P_{M,k}(\hat\fq_s)$ at every node $s=(M,k)$ of the new
edge. For $M\ge1$ we now have two models at $s_M$, one for each
reading, with the same full energy. Their active parameters use
different passive sums. At zero damping the update preserves
$\hat\cT_s=E$ and $U^\circ_{m,i}(\fq)=U_m(\rho_i;\fq)$.

Stop a calculation at the first violation of
$\abs{\hat Z_i}\le\ve_l^2$ or $\hat\fq\in\mathcal Q$.
Initially $\hat\fq-\fq^0=o(1)$ by the old energy estimate and
\eqref{eq:oldsize}. While the bounds hold, a step costs at most
$C\vr_j$ in energy by \eqref{eq:dm}. Since
$\dm_i=\vk_i\rho_i$ with $\vk_i=o(1)$, the period transfers
satisfy $\abs{U^\circ_{m,i}-I}\le C\rho_i$. Thus $X,V$ change by at
most $C\sum_{i\in\mathcal O}\rho_i\ve_l^4=o(1)\vr_j$.
Over at most $CH_{j+1}$ steps the variation of $\hat\fq$ is
$O(H_{j+1}\vr_j)=o(1)$, including the step to a possible exit.

For each $i\in\mathcal O$ we have $\rho_i\le\rho_*$ and
\[
 U^\circ_{m,i}(\fq)=
    \ee^{-\dm_i T_m(\fq)} U_m(\rho_i;\fq)+O(\dm_i)
\]
by variation of constants for \eqref{eq:reduced}. For every old label the sum of these
errors is at most $CH_{j+1}\vr_j=o(1)$.
The initial parameter lies near $\fq^0$, so the variation bound
excludes a parameter exit before or at a first pair violation.
The invariant forms in \eqref{eq:forms} are uniformly equivalent to
the squared Euclidean norm. As in Lemma~\ref{lem:old}(i), the
multiplicative cost of each step is at most
$1+C(\dm_i+\abs{\hat\fq_{s+1}-\hat\fq_s})$, with one bounded change
of form at the change of mark. The products are therefore bounded,
and \eqref{eq:oldsize} improves the size to
$C\ve_l^{7/2}\le\ve_l^3$, including at a possible exit. This rules
out a first exit and gives
\begin{equation}\label{eq:modelsize}
 \begin{aligned}
 &\abs{\hat Z_i(s)}\le\ve_l^3\quad(i\in\mathcal O),\qquad
   \abs{\hat\fq_{s+1}-\hat\fq_s}\le C\vr_j,\\
 &\abs{\hat\fq_s-\fq^0}=o(1),\qquad
   \abs{\hat\fq^+_{s_M}-\hat\fq^-_{s_M}}=o(1)\delta_M\quad(M\ge1).
 \end{aligned}
\end{equation}
For the last estimate only the old passive pairs omitted in the
new parameter matter. Their squares sum to at most
$C\sum_{l\ge j-K-2}\ve_l^2\le C\delta_M\sum_l\ve_l^{7/4}$
by Lemma~\ref{lem:weights}(iv).

\medskip\noindent\textbf{Step 2. Selection of the integer wait.}
Use the reduced transfers $\hat T_{i,s}$ of the old orbit for
$s<s_M$. On the new edge set
$\hat T_{i,s}=\Uu_{M,k}(\rho_i;\hat\fq_s)$ for every passive label,
using the ideal flight at $k=0$. These determinant-one matrices
are used for the tests. Step~1 uses the damped period transfers
$U^\circ_{m,i}$ to update the old pairs. A new test \eqref{eq:test}
concerns consecutive hyperbolic marks $h,M+1$ of a band. If $h=M$
it consists of a single flight, and the limiting value is nonzero
by (F3). Otherwise $M$ is elliptic for this label.

To apply Lemma~\ref{lem:half}(ii) to the model, observe that for
$s=(M,k)$ with $k<0$, \eqref{eq:Udecay} and \eqref{eq:rho} give
\[
 \hat T_{i,s}
 =U_M(\rho_i^0;\hat\fq_s)+O_K(\ee^{-\mu d_s}+\vr_j).
\]
Indeed the period transfer is uniformly Lipschitz in the frequency
on the compact range of the band, by its integral equation. By
\eqref{eq:modelsize} and \eqref{eq:cons}, uniformly in the candidate,
\[
 \sum_{s_M\le s<s_{M+1}}
    \bigl(\vr_j+\abs{\hat\fq_{s+1}-\hat\fq_s}\bigr)
    \le C H_{j+1}\vr_j=o(1).
\]
For each fixed $k<0$ the matrix tends to its ideal value
$\Uu_{M,k}(\rho_i^0;\fq^0)$, uniformly over the types. The same
holds for the flight at $k=0$ by smooth dependence. Thus the
outgoing half-stay calculation applies, with the rotation angle
$\theta(\fq)$ of Lemma~\ref{lem:half}. We obtain
\[
 \begin{aligned}
 \hat\fc_i(h,M+1)&=\mathbf a\Rot(\Theta_n)\mathbf b+o(1),\qquad
  \Theta_n=\sum_{r=0}^{n-1}\theta(\fq^\natural(r)),\\
 \mathbf a&=\beta_{M+1}^\iin\Uu_{M,0}(\rho_i^0;\fq^0)B^\oout\mathsf L,
 \qquad \mathbf b=\mathsf L^{-1}\mathsf N\alpha_h^\oout .
 \end{aligned}
\]
Here $\mathsf N$ is the old product from the cut $(h,0)$ to $C_M$.
Both $\mathbf a$ and $\mathbf b$ are independent of $n$. Between
the two hyperbolic cuts only flights and elliptic half stays occur.
All their partial products and inverses are uniformly bounded by
Lemma~\ref{lem:half}(ii), determinant one and the bounded number of
pieces in a band. The limiting end vectors and covectors are nonzero
for each type. Thus $\abs{\mathbf a},\abs{\mathbf b}\ge c>0$
with $c$ depending only on these bounds and the types.

By (F2) we can choose $c'>0$ with
$\abs{\sin(r\theta(\fq^0))}\ge2c'$ for $1\le r\le W$ in all these
types. Whenever $n,n+r$ are candidates, the common prefix gives
$\Theta_{n+r}-\Theta_n=r\theta(\fq^0)+o(1)$, by comparison of at
most $W$ terms. The principal term of the test is
$\abs{\mathbf a}\abs{\mathbf b}\cos(\Theta_n+\vartheta)$ with a
fixed phase $\vartheta$. Two cosines of modulus at most $c'/2$
would imply $\abs{\sin(\Theta_{n+r}-\Theta_n)}\le c'$, a
contradiction for large $R$. Each label thus excludes at most one
integer. At most $W$ labels occur by Section~\ref{sec:bands}, so
one of the $W+1$ choices works. As announced, take $\eta_0$ small
enough in advance that
\begin{equation}\label{eq:eta0}
 4\eta_0\le c^2c'/2
\end{equation}
and that the limiting single-flight tests have modulus at least
$4\eta_0$ whenever present. Then all new model tests have modulus
at least $3\eta_0$.

\medskip\noindent\textbf{Step 3. A box of paths.}
Use the single finite label set $\mathcal L_{M+1}$ throughout,
setting all other pairs to zero. At each node take as independent
coordinates the pairs other than the low pair, and the energy
$\cT_s$. Identify pairs by label at each middle. In particular an
external pair in one reading may be passive in the other. There
is just one internal pair and one energy there. Impose in all
readings
\begin{align}
 &\abs{y_s^\inn-\hat y_s^\inn}\le\hat C\ww_s,\qquad
   \abs{y_s^\ext-\hat y_s^\ext}\le\hat C\ee^{-\alpha d_s}\ww_s,
    \label{eq:box1}\\
 &\abs{Z_i(s)}\le\ve_l,\qquad
   \abs{Z_i(s)-\hat Z_i(s)}\le\ve_l^{1/2}\ww_s
        \quad(i=(l,d)\text{ passive}),\label{eq:box2}\\
 &\cT_0=E,\qquad \abs{\cT_s-\hat\cT_s}\le C_4\ww_s .
    \label{eq:box3}
\end{align}
In the case $\gamma=0$ we may impose $\cT_s=E$ at every node,
since the update \eqref{eq:Tsharp} below always has this value.
These closed ball constraints and affine equalities on a finite
product bound every independent coordinate and define
a compact convex set $\mathfrak B$. For $i\notin\mathcal O$ the
second bound in \eqref{eq:box2} follows from the first, because
$\abs{\hat Z_i(s)}\le\ve_l$ when passive and
$2\ve_l\le\ve_l^{1/2}\delta_M$ by Lemma~\ref{lem:weights}(iv).
This observation matters at $C_M$. A recent label may be passive
in both readings, with a nonzero old reference and zero new
reference. There is a single trial pair. Its cutoff bound implies
the comparison with \emph{each} reference separately. For a label
in $\mathcal O$ the model starts with the old value, so the two
comparisons agree.

For $M=0$ the model on the whole first edge belongs to the box.
For $M\ge1$ take the old orbit through $C_M$ and the new model
strictly afterwards. Only the outgoing reading at $C_M$ needs
checking. By (S1), \eqref{eq:refdecay}, \eqref{eq:modelsize} and
$\delta_M\le r_{s_M}=\vr_j$,
\begin{equation}\label{eq:modeljump}
 \begin{aligned}
 \abs{\hat y^{\inn,-}_{s_M}-\hat y^{\inn,+}_{s_M}}
 &\le C_*\vr_j+C\bigl(\ee^{-\mu n_M^-}+
     \abs{\hat\fq^+_{s_M}-\hat\fq^-_{s_M}}\bigr)\\
 &\le(C_*+1)\vr_j\le(C_*+1)\ww_{s_M}.
 \end{aligned}
\end{equation}
If $M$ is a switch the newly introduced pair is zero here, and its
model value is $O(\ee^{-\mu n_M^+})=o(1)\ee^{-\alpha n_M^+}\ww_{s_M}$.
If $M-1$ is a switch, the newly passive pair satisfies the removal
bound \eqref{eq:zends}. The pairs in $\mathcal O$ and the energy
match exactly. Thus $\mathfrak B$ is nonempty for $\hat C\ge C_*+1$.

Recover $v_{\rm low}$ afterwards by its prescribed sign and the
energy equation. Indeed, for fixed box constants and large $R$,
\eqref{eq:box1}--\eqref{eq:box3}, (S1), \eqref{eq:modelsize} and the
old energy bound give $\abs{y_s-P_s(\fq^0)}+\abs{\cT_s-E}=o(1)$.
The passive sum $N_4$ in \eqref{eq:near} is bounded by
$2\sum_l\lambda_l^4\ve_l^2=o(1)$. Hence the root is defined and
smooth on the box, with the same value in both readings at a middle,
as in Section~\ref{sec:arcs}.

The passive sum in \eqref{eq:Delta} is bounded by
$2\ww_s\sum_{i=(l,d)}\lambda_l\ve_l^{3/2}=o(1)\ww_s$. In each
reading, comparing with that reading's model, we obtain
\begin{equation}\label{eq:close}
 \begin{aligned}
 \Delta(\bZ_s,\hat\bZ_s)&\le(2\hat C+C_4+1)\ww_s,\\
 \abs{\fq_s-\hat\fq_s}&\le(C_4+o(1))\ww_s .
 \end{aligned}
\end{equation}
In the second bound the energy enters the second component with
coefficient one. In each reading (S1) on the old prefix and the
definition of $\hat y_s$ on the new edge give
\[
 \abs{y_s-P_s(\fq_s)}
 \le C_*r_s+\bigl(2\hat C+C(C_4+1)\bigr)\ww_s .
\]
For a step on either edge of a middle, use both endpoints in the
reading of that step. By \eqref{eq:qdrift} for the old orbit,
\eqref{eq:modelsize} for the new model and \eqref{eq:close},
\[
 \abs{\fq_{s+1}-\fq_s}
 \le Cr_s+(C_4+o(1))(\ww_s+\ww_{s+1})
 \le C(1+C_4)r_s .
\]
The jumps in $\fq$ at middles sum to at most $C\sum_l\ve_l^2$
by \eqref{eq:q} and \eqref{eq:box2}. Each label changes roles
at most twice and has a passive reading at each change. Counting
both readings at interior middles and using \eqref{eq:sumrho}
and Lemma~\ref{lem:weights}(i) proves tameness. In this step and
Lemma~\ref{lem:apriori} one may take
$\kappa(R)=C_{\rm tame}(D_R+\sum_l\ve_l^2)$, with $C_{\rm tame}$
chosen after the enlargement in Step~6. Its convergence to zero
uses the rate for the fixed family of waits.

For passive labels the reduced transfers of the input satisfy
\begin{equation}\label{eq:That}
 \begin{aligned}
 \abs{T_{i,s}-\hat T_{i,s}}&\le C'\rho_i\ww_s
          &&(s<s_M),\\
 \abs{T_{i,s}-\hat T_{i,s}}&\le C_K\ww_s
          &&(s_M\le s<s_{M+1},\ l\le j+K+1).
 \end{aligned}
\end{equation}
The first line follows from Lemma~\ref{lem:arcs}(d) and
\eqref{eq:close}. On the new edge use \eqref{eq:Tframe},
$\vr_j\le\ww_s$ for its steps, and the ideal parameter estimate
\[
 \abs{\Uu_{M,k}(\rho_i;\fq_s)-\Uu_{M,k}(\rho_i;\hat\fq_s)}
      \le C\rho_i\abs{\fq_s-\hat\fq_s}.
\]
For $l\le j+K+1$ we have $\rho_i\le C_K$ and $\dm_i\le C_K\vr_j$
by \eqref{eq:dm}. This gives the second line. If a test uses a
step of the new edge, its band contains mark $M$, so that
$l\le j+K+1$. The frequencies in any test stay in the bounded
range of its band. All partial products between its cuts are
bounded for both sets of transfers by the elliptic half-stay bounds
and the bounded number of flights. This uses no test lower bound.
Telescoping the products therefore costs at most $C_K\sum_s\ww_s$.
The model's old tests involve only steps $s<s_M$ and have modulus
at least $\eta$. Its new tests have modulus at least $3\eta_0$.
Choose $C_K$ in the proposition to dominate the telescoping bound.
Since $\eta\le2\eta_0$, every input in
$\mathfrak B$ passes all tests at level $\eta'$, including those
for labels outside $\mathcal L_{M+1}$.

\medskip\noindent\textbf{Step 4. The map.}
For an input $\bZ\in\mathfrak B$, compute its arcs, losses,
reduced passive transfers, prepared lines and physical solutions
$\zeta_i$ of \eqref{eq:zetad} with bands truncated at $C_{M+1}$.
Use a fixed unit vector $e_i$ for each inner end, kept unchanged
under truncation and comparison. Define the new energy by
\begin{equation}\label{eq:Tsharp}
 \cT_0^\sharp=E,\qquad
 \cT_{s+1}^\sharp=\cT_s^\sharp-\loss(\bZ_s)
       \qquad(0\le s<s_{M+1}).
\end{equation}
Solve the linear system
\begin{equation}\label{eq:mapxi}
 \xi_{s+1}-A_s\xi_s=\mathsf r_s,\qquad
 \mathsf r_s=G_s(\bZ_s)-\hat y_{s+1}-A_s(y_s-\hat y_s)
\end{equation}
reading both endpoints of a step on its own edge. Prescribe the jump
$\xi^{\inn,+}_{s_M}-\xi^{\inn,-}_{s_M}
=\hat y^{\inn,-}_{s_M}-\hat y^{\inn,+}_{s_M}$ for $M\ge1$ and
zero jump elsewhere. Require $y^\sharp=\hat y+\xi$ to satisfy
\[
 \begin{aligned}
 y_0^{\sharp\inn}-P_{0,-n_0^+}^\inn(\fq_0^+)&\in E^u_{0,\inn},&
 y_{s_{M+1}}^{\sharp\inn}-P_{M,1+n_{M+1}^-}^\inn(\fq_{s_{M+1}}^-)
      &\in E^s_{M+1,\inn},\\
 y^{\sharp\ext}_{s_m}&\in\ell_i^\iin,&
 y^{\sharp\ext}_{s_{m+1}}&\in\ell^\oout_{i'}
 \end{aligned}
\]
for every switch $m\le M$ introducing $i$ and removing $i'$.
All parameters and lines here come from the input.
Lemma~\ref{lem:lines}(i) gives \eqref{eq:lineclose}, so
Lemma~\ref{lem:inverse} and Remark~\ref{rem:jump} give a unique
solution. The internal value of $y^\sharp$ agrees at each middle.

On each passive past or future put
\[
 Z_i^\sharp(s)=(e_i\cdot y_b^{\sharp\ext})\zeta_i(s),
\]
where $b=s_{m_i^\iin}$ in the past and $b=s_{m_i^\oout+1}$
in the future, using the switch reading at $b$. This agrees with
the external pair at $b$ since $e_i\cdot\zeta_i(b)=1$.
The formulas define a continuous map $\Phi$ to the ambient coordinate
space. Indeed the arcs depend continuously on the input.
In \eqref{eq:line} the matrix $P$ is invertible, and a continuous
unit normal to the line is a fixed quarter turn of
$\zeta_N/\abs{\zeta_N}$. Hence the coefficients and right sides of
the finite linear systems are continuous and their matrices stay
invertible.

\medskip\noindent\textbf{Step 5. Invariance of the box.}
\emph{Energy.}
On the old prefix both energy recursions start at $E$. For $s\le s_M$,
Lemma~\ref{lem:arcs}(e), \eqref{eq:close} and
Lemma~\ref{lem:weights}(iii) give
\begin{equation}\label{eq:lossold}
 \begin{aligned}
 \abs{\cT_s^\sharp-\hat\cT_s}
 &\le \sum_{u<s}\abs{\loss(\bZ_u)-\loss(\hat\bZ_u)}\\
 &\le C(2\hat C+C_4+1)\sum_{u<s}r_u\ww_u=o(1)\ww_s .
 \end{aligned}
\end{equation}

For a new step $s=(M,k)$ let $m=M$ if $k<0$ and $m=M+1$ otherwise.
Compare the input arc with the periodic orbit through
$P_m(\hat\fq_s)$, padding the latter with zero in the missing
active pair on a switch. On their common interval the differences
of the active pairs and the coefficients, as well as the difference
of the durations, are bounded by
\[
 \mathcal E_s=C\ee^{-\mu d_s}+C'\ww_s .
\]
On returns, compare first with the ideal arc through
$P_{M,k}(\hat\fq_s)$. The cost is at most
\[
 C\bigl(\vr_j+\abs{y_s-P_{M,k}(\hat\fq_s)}
            +\abs{\fq_s-\hat\fq_s}\bigr)\le C'\ww_s
\]
by the proof of Lemma~\ref{lem:arcs}(b), \eqref{eq:box1},
\eqref{eq:close} and $\vr_j\le\ww_s$. Passage to the periodic
orbit costs $C\ee^{-\mu d_s}$ by \eqref{eq:refdecay} and smooth
dependence of the flow and return time. The only flight has
$d_s=0$. There we compare directly with the target period using
the uniform bounds on both arcs and their durations.
Since $\dm_i\le C\vr_j$ for active labels, their loss difference is
at most $C\vr_j\mathcal E_s$, including the extra part of the
longer interval.

For $i\in\mathcal O$ both passive velocities are $O(\ve_l)$.
Variation of constants with the same $\rho_i,\dm_i$ bounds their
difference by $C(\ve_l^{1/2}\ww_s+\rho_i\ve_l\mathcal E_s)$.
Using $\dm_i\le\vr_j$, their combined loss difference, including
the duration error, is bounded by
\[
 C\vr_j\sum_{i\in\mathcal O}
      \bigl(\ve_l^{3/2}\ww_s+(1+\rho_i)\ve_l^2\mathcal E_s\bigr).
\]
The remaining passive labels have $l\ge j-K-2$ and contribute at
most $C\lambda_j^{-1}\lambda_l\ve_l^2$ each, by \eqref{eq:dm} and
$\Up_l\le\lambda_l$. Therefore
\[
 \begin{aligned}
 &\abs{\loss(\bZ_s)-\loss^\circ_m(\hat\fq_s,\hat Z(s))}\\
 &\qquad\le C_{\rm per}\vr_j\ee^{-\mu d_s}+C'\vr_j\ww_s
     +C\lambda_j^{-1}\sum_{l\ge j-K-2}\lambda_l\ve_l^2 .
 \end{aligned}
\]
Here $C_{\rm per}$ depends only on the finite chain and its fixed
neighborhoods. Indeed the periodic estimates are uniform over the
factor box, $\dm_i\le\vr_j$ for all labels in the periodic loss,
and $\sum_{i\in\mathcal O}(1+\rho_i)\ve_l^2\le1$ for large $R$.
On this edge $\sum_s\ee^{-\mu d_s}\le2/(1-\ee^{-\mu})$ and
$C'\sum_s\ww_s=o(1)$ for each fixed choice of the box constants.
For the last term use $H_{j+1}\le\lambda_{j+1}\le C_K\lambda_l$
in this range. Its sum over at most $CH_{j+1}$ steps is bounded by
$C_K\lambda_j^{-1}\sum_l\lambda_l^2\ve_l^2=o(1)\vr_j$.
We may therefore take $C_5=1+2C_{\rm per}/(1-\ee^{-\mu})$, independent
of the box constants. Combining this with \eqref{eq:lossold} gives
for all sufficiently large $R$
\[
 \abs{\cT_s^\sharp-\hat\cT_s}
 \le o(1)\ww_{s_M}+C_5\vr_j
 \le (a+1)(C_5+1)\ww_s\qquad (s_M\le s\le s_{M+1}),
\]
using $\ww_{s_M}\le2\vr_j$ and $\vr_j\le a\ww_s$, also at the last
node. Fix $C_4=(a+1)(C_5+1)$. This proves \eqref{eq:box3} for
the output once $R$ is sufficiently large for the eventual $\hat C$.
If $\gamma=0$, both losses vanish identically and the full energies
agree at every node.

\smallskip\noindent\emph{Active coordinates.}
We estimate the data of \eqref{eq:mapxi} in the norms of
Section~\ref{sec:inverse}, dividing a step source by $\ww_s$
internally and by $\ee^{-\alpha d_s}\ww_s$ externally, both
at the source node. Throughout the box
$\abs{y_s^\ext}\le C\ee^{-\alpha d_s}$ by \eqref{eq:zsize},
\eqref{eq:box1} and $\hat C\sup_s\ww_s=o(1)$.
For $s<s_M$ form $\bZ'_s$ using $y_s$ with the passive pairs and
energy of $\hat\bZ_s$. By Lemma~\ref{lem:arcs}(d) the difference
$G_s(\bZ_s)-G_s(\bZ'_s)$ is at most $C(C_4+o(1))\ww_s$.
On a return its external part has the additional factor
$C\ee^{-\alpha d_s}$, since the changed matrix acts on $y_s^\ext$.
The flight has $d_s=0$. As $\hat y_{s+1}=G_s(\hat\bZ_s)$, the
remaining source is
\[
 G_s(\bZ'_s)-G_s(\hat\bZ_s)-A_s(y_s-\hat y_s).
\]
Its weighted size is $o(1)\hat C$ by Lemma~\ref{lem:linearize}.
Indeed the two states $\bZ'_s,\hat\bZ_s$ agree in full energy
and passive pairs, hence in both entries of $\fq$. They satisfy
\eqref{eq:near} and
\[
 \vr_{j(s)}+\abs{\hat\cT_s-E}+N_2(\hat\bZ_s)
       \le C D_R+R^{-2}r_0^2=o(1).
\]
For both states, (S1), \eqref{eq:box1} and \eqref{eq:refdecay}
bound the coordinate errors relative to $P_s(\fq^0)$, including
the external error multiplied by $\ee^{\alpha d_s}$, by
$C(C_*r_s+\hat C\ww_s+\abs{\hat\fq_s-\fq^0})=o(1)$.
Thus one $\kappa'=o(1)$ suffices for all the hypotheses.

On the new edge $\hat y_{s+1}=P_{s+1}(\hat\fq_{s+1})$ and
$F_s(\hat y_s;\hat\fq_s)=P_{s+1}(\hat\fq_s)$. Thus
\[
 \begin{aligned}
 \mathsf r_s={}&G_s(\bZ_s)-F_s(y_s;\fq_s)\\
 &+F_s(y_s;\fq_s)-F_s(y_s;\hat\fq_s)\\
 &+F_s(y_s;\hat\fq_s)-F_s(\hat y_s;\hat\fq_s)-A_s(y_s-\hat y_s)\\
 &+P_{s+1}(\hat\fq_s)-P_{s+1}(\hat\fq_{s+1}).
 \end{aligned}
\]
The four lines have weighted sizes bounded by $C$, $C(C_4+o(1))$,
$o(1)\hat C$ and $C$, respectively. For the first two use
Lemma~\ref{lem:arcs}(b), $\vr_j\le\ww_s$, smoothness in $\fq$
and \eqref{eq:close}. On returns each external matrix difference
acts on $y_s^\ext$. In the third line both ideal maps use the
same $\hat\fq_s$. Here \eqref{eq:modelsize}, \eqref{eq:refdecay}
and \eqref{eq:box1} give the coordinate and parameter bounds
with $\kappa'=o(1)$, and we use both terms of the external
estimate in Lemma~\ref{lem:linearize}. The last bound follows
from \eqref{eq:modelsize} and the derivative in \eqref{eq:refdecay},
since $d_{s+1}\ge d_s-1$ on the same edge.

The jump at $C_M$ is bounded by $(C_*+1)\ww_{s_M}$ by
\eqref{eq:modeljump}. At $C_0,C_{M+1}$ the internal boundary data
have size at most $C(C_4+1)\ww_s$ by \eqref{eq:close}, since the
model satisfies the required line conditions with $\hat\fq_s$.
In particular the old first boundary condition cancels exactly for
$M\ge1$. Replacing the first reference node by the limiting periodic
mark would leave an error independent of $M$, whereas $\ww_0^M$
tends to zero at fixed $R$.
At the endpoints of a new switch the external data are
$O(\ee^{-\mu d_s})=o(1)\ee^{-\alpha d_s}\ww_s$.
At an endpoint $s$ of an old switch $m<M$ use the two normalized
inner vectors $\zeta,\hat\zeta$ for the corresponding label $i$.
The unit normal $\nu$ to the input line satisfies
$\nu\cdot\zeta=0$, and
$\hat y_s^\ext=(e_i\cdot\hat y_s^\ext)\hat\zeta$ by (S4). Thus
\begin{equation}\label{eq:bdry}
 \abs{\nu\cdot\xi_s^\ext}=\abs{\nu\cdot\hat y_s^\ext}
 \le \abs{\hat y_s^\ext}\abs{\zeta-\hat\zeta}
 \le C C_* r_s\ee^{-\alpha d_s}\abs{\zeta-\hat\zeta}.
\end{equation}
The last estimate uses \eqref{eq:zsize} and
$\ee^{-(\mu-\alpha)d_s}\le r_s$ at these endpoints.

We show that $r_s\abs{\zeta-\hat\zeta}=o(1)\ww_s$ in all four
cases below. At the inner endpoint the physical scalar factor is
one. We compare reduced matrices only, using \eqref{eq:adj} for
inverse transfers. To apply Lemmas~\ref{lem:lines}(iii) and
\ref{lem:zeta}(iii) on identical node sets, compare
$\hat\bZ$ with the restriction of the input $\bZ$ through $C_M$,
keeping only the incoming reading there. This is a tame path with
tests at level $\eta_0$, since it drops terms from \eqref{eq:tame}
and preserves every test with $h'\le M$. The restriction keeps the
input pairs, even those absent from the old orbit. It leaves
$\zeta_i$ unchanged on the common nodes of a passive interval
whenever the defining band ends by $C_M$. Indeed both the
normalization \eqref{eq:line} and the factors in \eqref{eq:zetad}
then use only retained steps. This applies to the past bands at
all introductions on $m<M$ and to the future bands of every
$i\in\mathcal O$.
\begin{steps}{\roman{enumi}}
\item At introduction the past band is unchanged. Applying
Lemma~\ref{lem:lines}(iii), \eqref{eq:That}, monotonicity of $r_s$
and Lemma~\ref{lem:weights}(iii) gives
\[
 r_s\abs{\zeta-\hat\zeta}\le C_K r_s\sum_{u<s}\ww_u
     \le C_K\sum_{u<s}r_u\ww_u\le C_K D_R\ww_s .
\]
\item At removal of $i\in\mathcal O$ both future bands are complete.
For every step $u$ there, $j(u)\le l+K$ and
$r_s=\vr_l\le a^{K+1}r_u$. By Lemma~\ref{lem:weights}(iv),
$\ww_u\le2\delta_M\le2\ww_s$. The same comparison of transfers
therefore gives
\[
 r_s\abs{\zeta-\hat\zeta}
   \le C_K\sum_{u\text{ in the band}}r_u\ww_u
   \le C_K D_R\ww_s .
\]
\item At any other removal on $m\le M-2$ keep both bands with
their original lengths. They contain the same first
$n=n_{m+1}^+\ge S_l$ outgoing returns, although they may end at
different nodes. By Lemma~\ref{lem:lines}(iv) and \eqref{eq:That},
\[
 \abs{\zeta-\hat\zeta}\le C_K\left(\ee^{-4\mu n}+
     \sum_{r=1}^n\ee^{-4\mu r}\ww_{s+r-1}\right)\le C_K\ww_s .
\]
Indeed $\ee^{-4\mu n}\le\ve_l^{1/4}\le\delta_M$ and
$\ww_{s+r-1}\le\ee^{\alpha r}\ww_s$ by \eqref{eq:weight}.
Here $r_s=o(1)$.
\item At removal on $m=M-1$ the old band is empty. Thus
$\hat\zeta=e_i$ and $\abs{\zeta-\hat\zeta}=o(1)$ by
Lemma~\ref{lem:lines}(i). Here $s=s_M$ and $r_s\le\ww_s$.
\end{steps}

It follows from Lemma~\ref{lem:inverse} and Remark~\ref{rem:jump}
that
\[
 \abs{\xi}_\ww\le C_{\rm inv}
   \bigl(C(1+C_4)+C_J(C_*+1)+o(1)(1+\hat C)\bigr)+C_*+1 .
\]
Here $C_J$ is the bound for inserting the jump in the recursion,
and the last term accounts for restoring the second reading.
Choose
\[
 \hat C=C_{\rm inv}\bigl(C(1+C_4)+C_J(C_*+1)+1\bigr)+C_*+1 .
\]
All vanishing errors in the parentheses then sum to at most one
for sufficiently large $R$. This proves \eqref{eq:box1}.

\smallskip\noindent\emph{Passive pairs.}
The output external coordinates obey
$\abs{y_s^{\sharp\ext}}\le C\ee^{-\alpha d_s}$ by \eqref{eq:box1}
and the corresponding model bounds. Thus \eqref{eq:zends} holds
for the output. By Lemma~\ref{lem:zeta}(i),(ii) applied to the input,
$\abs{Z_i^\sharp(s)}$ is at most $C_K\ve_l^2$ in the past and
$C\ve_l^{7/2}$ in the future. For $F_0,G_0$ only the future estimate
is needed. These bounds imply the first inequality of \eqref{eq:box2}.
As observed in Step~3, only $i\in\mathcal O$ remain for the second.

For such a label restrict the input to $C_M$ as in the boundary
estimates. Its complete bands are unchanged. At all nodes up to
the end of its future band, $\ww_u\le2\delta_M$ and
$\Delta(\bZ_u,\hat\bZ_u)\le C'\delta_M$ by \eqref{eq:close}.
There are at most $C_K\lambda_l$ such nodes by the count following
\eqref{eq:sumrho}. For $s\le s_M$ we also have
\[
 \sum_{u<s}r_u\Delta(\bZ_u,\hat\bZ_u)
 \le C' D_R\ww_s
\]
by Lemma~\ref{lem:weights}(iii), using the larger difference at a
middle. In a passive interval with inner end $b$, subtracting the
two amplitude formulas gives
\[
 Z_i^\sharp(s)-\hat Z_i(s)=
   (e_i\cdot y_b^{\sharp\ext})(\zeta_i(s)-\hat\zeta_i(s))
   +(e_i\cdot\xi_b^\ext)\hat\zeta_i(s).
\]
The endpoint correction is bounded by
$\hat C\ee^{-\alpha d_b}\ww_b$, hence by $C'\ve_l^2\delta_M$
at introduction and $C'\ve_l^4\delta_M$ at removal.
Lemma~\ref{lem:zeta}(iii) now gives in the past
\[
 \abs{Z_i^\sharp(s)-\hat Z_i(s)}
   \le C_K\ve_l^2(\lambda_l^3+1)\delta_M
   \le \ve_l^{1/2}\ww_s .
\]
In the future up to $C_M$ we get the stronger estimate
\[
 \abs{Z_i^\sharp(s)-\hat Z_i(s)}
 \le C_K\ve_l^3\lambda_l^2(\lambda_l\delta_M+\ww_s)
        +C_K\ve_l^{7/2}\delta_M
 \le\ve_l^2\ww_s .
\]
Both absorptions use \eqref{eq:epssmall} and $\delta_M\le\ww_s$.

On $s_M\le s<s_{M+1}$ the output pair propagates by the physical
transfer $\ee^{-\dm_iD_s}T_{i,s}$ of the input. The model uses
$U^\circ_{m,i}(\hat\fq_s)$ with the same $\rho_i,\dm_i$. By the
coefficient and duration comparison in the energy estimate and
variation of constants,
\[
 \abs{\ee^{-\dm_iD_s}T_{i,s}-U^\circ_{m,i}(\hat\fq_s)}
 \le C\rho_i\mathcal E_s .
\]
For the flight at $k=0$, Lemma~\ref{lem:arcs}(a) and
$\dm_i=\vk_i\rho_i$ give $\ee^{-\dm_iD_s}T_{i,s}=I+O(\rho_i)$.
The period transfer is also $I+O(\rho_i)$ by Step~1, and $d_s=0$,
so the same bound holds without a return comparison. We have
$\sum_s\mathcal E_s\le C$ on this edge and
$\rho_i\le C\lambda_l\vr_j$. Every forward product
of the physical transfers here is bounded by $\ve_l^{-1/4}$ by
Corollary~\ref{cor:cost}, since the scalar damping factors are at
most one. Using \eqref{eq:modelsize} and summing the transported
differences gives, for $s_M\le s\le s_{M+1}$,
\[
 \abs{Z_i^\sharp(s)-\hat Z_i(s)}
 \le\ve_l^{-1/4}\bigl(\ve_l^2\ww_{s_M}+C\lambda_l\ve_l^3\vr_j\bigr)
 \le\ve_l^{1/2}\ww_s .
\]
Indeed $\ww_{s_M}+\vr_j\le3a\ww_s$. This proves
$\Phi(\mathfrak B)\subset\mathfrak B$.

\smallskip\noindent\emph{Rounded frequencies in the auxiliary orbits.}
The same construction allows the following convention. In Step~1
compute the periodic orbits for $U^\circ_{m,i}$ and $\loss^\circ_m$
with the rounded active frequencies and zero active damping. In Step~2
one can likewise evaluate the complete ideal connection for the
new test matrices at these frequencies. Use the original factors for
$P_{M,k}$ in the active center $\hat y_s$, for the inverse and
for the limiting tests. This convention applies throughout the
common prefix of all candidates. At zero damping the update
now uses the undamped transfer for the rounded orbit. We retain
the invariant forms of the original orbit for comparison.

Indeed, choose the factors in the interior of $\mathcal X$ with
a fixed margin. By \eqref{eq:rho} rounding changes each active
factor by $O(\lambda_j^{-1})$, also at the incoming mark in the
clock of the source edge. This changes the points, times and
coefficients pulled back to $[0,1]$ by $O(\lambda_j^{-1})$
uniformly in $k$. For the two tails, differentiation in a factor
in the contraction argument for \eqref{eq:refdecay} gives the
same bound on the derivative of the deviation from the mark as
differentiation in $\fq$. The remaining arcs lie in finitely many
smooth charts. Reflections are applied when comparing the active
pairs. They leave both the coefficient and each squared velocity
unchanged, so they may be omitted when computing the transfers
and losses.

At a fixed parameter the extra transfer error is
$O(\rho_i/\lambda_j)$ in Step~1 and $O_K(\rho_i/\lambda_j)$
on a test band, by the integral equation as in \eqref{eq:Udecay}.
The first error adds at most $CH_{j+1}/\lambda_j$ to the sum of
the costs of the invariant forms. The second fits in
\eqref{eq:That} and its sum is $O_K(H_{j+1}/\lambda_j)$.
Both bounds are summable over generations, uniformly in the label,
since
\[
 \sum_{j\ge0}\frac{H_{j+1}}{\lambda_j}
 =a\sum_{j\ge1}\frac{H_j}{\lambda_j}
 \le a\sum_{j\ge1}\frac{H_j\Up_j}{\lambda_j}=o(1)
\]
by \eqref{H3}. The one-step bounds for the loss and the changes
in $X,V$ still follow from bounded periods and velocities and
$\abs{U^\circ_{m,i}-I}\le C\rho_i$. This gives
\eqref{eq:modelsize} for the new recursion, and Step~2 applies
to its own common prefix.

In Step~5 the additional $C/\lambda_j$ in the comparison
with a period is absorbed by $C'\ww_s$. Equivalently, for a fixed
small threshold on $\ee^{-\mu d_s}$, compare returns below the
threshold in the same transverse time window, using
\eqref{eq:refdecay} and the uniform rounding bound. Above or at
the threshold the compact bounds on both arcs suffice, as on the
flight. The threshold and the coefficient of $\ee^{-\mu d_s}$
can be fixed before the box radii. Only the coefficient of
$\ww_s$ may depend on those radii.

\medskip\noindent\textbf{Step 6. Recovery of the orbit.}
By Brouwer's fixed point theorem there is a fixed point
$\bZ\in\mathfrak B$. In each reading $\xi_s=y_s-\hat y_s$, so
the linear terms in \eqref{eq:mapxi} cancel and
$y_{s+1}=G_s(\bZ_s)$. Every passive pair obeys
\eqref{eq:zetad}, and the endpoint normalization makes it agree
with the external pair when its role changes. By \eqref{eq:Tsharp}
the arc endpoint and the next state have the same energy. Both
use the prescribed sign of the low velocity, so the missing
coordinate agrees as well. This gives an orbit with initial energy
$E$, satisfying (S2), (S4) and the tests at level $\eta'$.

In each reading \eqref{eq:box1}, \eqref{eq:close},
\eqref{eq:refdecay} and (S1) on the old prefix imply
\[
 \begin{aligned}
 &\max\bigl\{\abs{y_s^\inn-P_s^\inn(\fq_s)},
      \ee^{\alpha d_s}\abs{y_s^\ext-P_s^\ext(\fq_s)}\bigr\}\\
 &\qquad\le C_*r_s+\bigl(\hat C+C(C_4+1)\bigr)\ww_s
       \le C' r_s ,
 \end{aligned}
\]
omitting the external term on planar edges. We may use the fixed
value $C'=C_*+2\hat C+2C(C_4+1)$. Lemma~\ref{lem:apriori}
restores (S1) with $C_*$. The comparisons in the proposition are
the box bounds on the old prefix.
\end{proof}

\begin{corollary}\label{cor:stages}
For each fixed admissible family there exists $R_0$ such that
for every $R\ge R_0$ there are admissible choices $n_M^+$ for all
$M\ge0$ and stage-$M$ solutions $\bZ^{(M)}$ for all $M\ge1$,
with successive stages related as in Proposition~\ref{prop:extend}.
\end{corollary}
\begin{proof}
Increase $R_0$ for this family so that
$C_K\sum_{m\ge0}B_m\le\eta_0$ for $R\ge R_0$, using
Lemma~\ref{lem:weights}(ii). Each summand has its own maximum
over prefixes.
Set $\eta_M=2\eta_0-C_K\sum_{m<M}B_m$ and start with the empty stage.
Given a stage with tests at level $\eta_M$, the next level guaranteed
by the proposition is at least
$\eta_M-C_K B_M=\eta_{M+1}\ge\eta_0$, regardless of the prefix
already chosen. This permits every subsequent extension.
\end{proof}

\section{Passage to the limit and proofs of the results for the string}\label{sec:limit}

We first prove Proposition~\ref{prop:blow} for a fixed family of
admissible sequences as in Definition~\ref{def:adm}. This includes
$\gamma=0$. Choose $R$ sufficiently large for this family and take
the stage solutions of Corollary~\ref{cor:stages} for $M\ge1$.
Once an edge is constructed, its number of steps is fixed for all
subsequent stages.

\subsection{The limit solution}\label{sec:terminallimit}

\paragraph{Elapsed time and retained energy.}
Use the time variable of $w$, in which \eqref{eq:modal} reads
\begin{equation}\label{eq:physicalmodes}
 \dot x_i=\omega_i v_i,\qquad
 \dot v_i=-\omega_i c\,x_i-2\sqrt\beta\,\gamma(\omega_i)v_i,
 \qquad c=\beta+\sum_i x_i^2 .
\end{equation}
Let $t^{(M)}(s)$ be the time of node $s$ at stage $M$, with
$t^{(M)}(0)=0$. Denote the modal pairs by $Z_i^{(M)}(t)$ on
$[0,t^{(M)}(s_M)]$, putting unused pairs equal to zero, and write
$Z_{i,s}^{(M)}=Z_i^{(M)}(t^{(M)}(s))$.
By Lemma~\ref{lem:arcs},
\[
 t^{(M)}(s+1)-t^{(M)}(s)
 =\frac{D_s^{(M)}}{\lambda_{j(s)}},\qquad
 C^{-1}\le D_s^{(M)}\le C .
\]
Generation $j$ contains at most $CH_{j+1}$ steps. Thus
\begin{equation}\label{eq:time}
 t^{(M)}(s)\le T_{\max}:=C\sum_{j\ge0}\frac{H_{j+1}}{\lambda_j}
 \le C D_R=o(1)\qquad (0\le s\le s_M),
\end{equation}
by \eqref{eq:vr} and \eqref{eq:cons}.
The loss in a complete step is at most $C\vr_{j(s)}$ by
Lemma~\ref{lem:arcs}. Since the instantaneous loss is nonnegative,
this also bounds the loss on any part of the step. Starting at $E$
we therefore have
\begin{equation}\label{eq:retained}
 E\ge\cT^{(M)}(t)\ge E-C D_R=E-o(1)
 \qquad(0\le t\le t^{(M)}(s_M)).
\end{equation}
Both estimates are uniform in $M$. The time unit is $1/\lambda_j$,
whereas the bound on the loss uses $\vr_j=\Up_j/\lambda_j$.

\paragraph{A common subsequence.}
Since $M_\beta(1)=E$, \eqref{eq:retained} gives
$\sum_i (x_i^{(M)})^2\le1$ and $\sum_i(v_i^{(M)})^2\le E$.
Continue every pair constantly from the last time of its stage to
$T_{\max}$. For each fixed $i$, \eqref{eq:physicalmodes} gives a
Lipschitz bound $C(\omega_i+\gamma(\omega_i))$ on $[0,T_{\max}]$
independent of $M$. By Arzel\`a--Ascoli and diagonal extraction over
the countably many labels and nodes, there is a single subsequence
such that
\[
 t^{(M)}(s)\to t(s),\qquad
 Z_i^{(M)}\to Z_i=(x_i,v_i)\quad\text{uniformly on }[0,T_{\max}]
 \text{ for each }i .
\]
Every fixed node is present eventually. The time bounds imply
\[
 t(0)=0,\qquad t(s+1)-t(s)\ge C^{-1}/\lambda_{j(s)}>0,\qquad
 0<T_w:=\lim_{s\to\infty}t(s)\le T_{\max}.
\]
For each $s$, $[0,t(s)]$ lies inside $[0,t^{(M)}(s+1)]$ for
all large $M$, so the constant extensions do not enter the
equations there. At moving nodes we have
$Z_{i,s}^{(M)}\to Z_i(t(s))$ by uniform convergence and continuity.
In particular \textup{(S2)} gives, in either reading at a middle,
\begin{equation}\label{eq:limits}
 \abs{Z_i(t(s))}\le\ve_l
 \qquad\text{if $i=(l,d)$ is passive in that reading of node $s$.}
\end{equation}

\paragraph{The initial pairs.}
Let $i=(l,d)$ with $l\ge1$, $i\ne F_1$, and take a stage
$M>m:=m_i^\iin$. The stage is tame by the estimates in the
proof of Lemma~\ref{lem:apriori}, and passes the tests by
\textup{(S3)}. Form $\zeta_i^{(M)}$ using its own transfers.
By \textup{(S4)} the pair $Z_{i,s_m}^{(M)}$ belongs to the
prepared line and $e_i\cdot\zeta_i^{(M)}(s_m)=1$. Both pairs
obey the same invertible recursion \eqref{eq:zetad} on the preceding
edges, including
the factor $\exp(-\dm_{i,s}D_s^{(M)})$ in forward time, where
$\dm_{i,s}=\sqrt\beta\,\gamma(\omega_i)/\lambda_{j(s)}$. Hence
\[
 Z_{i,s}^{(M)}
  =(e_i\cdot Z_{i,s_m}^{(M)})\,\zeta_i^{(M)}(s)
  \qquad(0\le s\le s_m).
\]
The scalar factor has modulus at most $C\ve_l^2\le1$
by \eqref{eq:zends}, uniformly for large $R$.
The estimate \eqref{eq:zetafar} already includes the inverse
damping factors incurred on the way back to $s=0$. Applying it
before taking the limit gives
\begin{equation}\label{eq:initial}
 \abs{Z_i(0)}\le\ee^{-\mu H_{l-1}}
 \qquad(i=(l,d),\ l\ge1,\ i\ne F_1).
\end{equation}
The past of $F_1$ is empty. The three labels $F_0,G_0,F_1$
will contribute only finitely many terms to the data estimate.

\paragraph{Passage through the sums.}
On any arc a passive pair satisfies
\[
 (cx_i^2+v_i^2)'=c'x_i^2-4\dm_i v_i^2
 \le \frac{\abs{c'}}{\beta}(cx_i^2+v_i^2)
\]
in the time of that arc. The bounds on $c,c'$ and the duration
from Lemma~\ref{lem:arcs} apply at every intermediate time.
Starting afresh from \textup{(S2)} at each node gives
$\abs{Z_i^{(M)}(t)}\le C\ve_l$ throughout a closed edge if $i=(l,d)$
is passive there. The bound passes to every point of
$[t(s_m),t(s_{m+1})]$ for $i\notin\act(m)$. Indeed, projecting the
point onto the corresponding stage interval gives times converging
to it, and each pair converges uniformly.

By \eqref{eq:act} every label with $l>j(s)+1$ is passive on all
steps from node $0$ to node $s+1$. These steps cover $[0,t(s)]$
at every sufficiently late stage.
Consequently, for $N\ge j(s)+1$ and each $b\ge0$,
\[
 \sup_{0\le t\le t(s)}
 \sum_{i=(l,d),\,l>N}\lambda_l^b\abs{Z_i^{(M)}(t)}
 \le C\sum_{l>N}\lambda_l^b\ve_l .
\]
The same estimate holds in the limit. For the fixed $R$ the right
hand side tends to zero for every $b$, since
$\lambda_l=Ra^l$ and
$\ve_l\le\exp(-\alpha(\log\lambda_l)^2/4)$.
Thus the two quadratic sums in the energy converge uniformly on
each $[0,t(s)]$. In particular $c^{(M)}\to c=\beta+\sum_i x_i^2$
there. Passing to the integral equations for each fixed label
gives \eqref{eq:physicalmodes} on $[0,T_w)$.

Write $X(t)=\sum_i x_i(t)^2$, $V(t)=\sum_i v_i(t)^2$.
As $\gamma(\omega_i)\le\Up_l\le\lambda_l$ for $i=(l,d)$ and
the velocities are uniformly bounded, the tail estimate with $b=1$
also controls the loss rate. We can therefore
pass to the integrated energy balance, obtaining for $t<T_w$
\[
 \cT(t):=V(t)+M_\beta(X(t))
 = E-4\sqrt\beta\int_0^t\sum_i\gamma(\omega_i)v_i(r)^2\dd r
 \ge E-C D_R .
\]
In particular the full energy is conserved when $\gamma=0$.

\paragraph{Reconstruction and regularity.}
For each $b\ge0$ the series of pairs with weights $\lambda_l^b$
converges absolutely and uniformly on every $[0,t(s)]$, $s\ge1$.
This remains true after any number of time derivatives. Indeed,
if the assertion holds through order $k$, the product rule gives
$c\in C^k$ there by uniform convergence of the differentiated sums.
Equation~\eqref{eq:physicalmodes} then gives the assertion through
order $k+1$, since $\omega_i+\gamma(\omega_i)\le C\lambda_l$.
The frequencies are distinct positive integers by
Lemma~\ref{lem:factors}\textup{(F1)} and \eqref{eq:Omega}.
For $i=(l,d)$ we have
$\omega_i\ge L\lambda_l-1/2\ge (L/2)\lambda_l$ for large $R$,
and $\omega_i\le C_a\lambda_l$ by the choice of $C_a$. Set
\[
 w(t,x)=\sqrt{2/\pi}\sum_i\frac{x_i(t)}{\omega_i}\sin(\omega_i x).
\]
Each spatial differentiation costs at most one more power of $\omega_i$.
Thus the series of all mixed derivatives converge locally uniformly
in time and uniformly in space, including at $t=0$ and at both spatial
endpoints. In particular $w$ is real, vanishes at $x=0,\pi$ and belongs
to $C^\infty([0,T_w);D(A^b))$ for every real $b\ge0$.
The normalized sine coefficients of $w,w_t$ at $\omega_i$ are
$x_i/\omega_i,v_i$, respectively, and vanish at the other frequencies.
By Parseval's identity $\norm{A^{1/2}w}^2=X$. Hence
\[
 w_{tt}+2\sqrt\beta\,\gamma(A^{1/2})w_t+
 (\beta+\norm{A^{1/2}w}^2)Aw=0 .
\]

\subsection{Blow-up}

We have $0\le X\le1$ and $M_\beta(X)\le(\beta+1/2)X\le X$.
For sufficiently large $R$, $X+V\ge\cT\ge3E/4$, and
for every $m\ge0$ and $t\in[t(s_m),t(s_{m+1})]$ the passive
estimate and \eqref{eq:epssmall} give $\sum_{i\notin\act(m)}\abs{Z_i(t)}^2
\le C\sum_l\ve_l^2\le E/4$. Thus
\begin{equation}\label{eq:tailfloor}
 \sum_{i\in\act(m)}\abs{Z_i(t)}^2\ge E/2,\qquad
 \omega_i\ge C^{-1}\lambda_{j(m)}
 \quad(i\in\act(m)),
\end{equation}
where the frequency bound follows from \eqref{eq:act} and
\eqref{eq:rho}. For each $\sigma>0$,
\[
 \norm{A^{1/2+\sigma}w(t)}^2+\norm{A^\sigma w_t(t)}^2
 =\sum_i\omega_i^{4\sigma}\abs{Z_i(t)}^2
 \ge \tfrac E2(C^{-1}\lambda_{j(m)})^{4\sigma}.
\]
The half-open intervals $[t(s_m),t(s_{m+1}))$ partition $[0,T_w)$.
As $t\uparrow T_w$, their index $m$ tends to infinity. The lower
bound holds throughout each interval, so the entire expression
tends to infinity.

For each fixed $N$, \eqref{eq:tailfloor} gives
$\sum_{\omega_i>N}\abs{Z_i(t)}^2\ge E/2$ at all times sufficiently close
to $T_w$. A strong limit in $D(A^{1/2})\times L^2$ would give
convergence in $L^2\times L^2$ of $(A^{1/2}w,w_t)$. Projection
onto frequencies above $N$ is a contraction, so the squared
tail of that limit would be at least $E/2$ for every $N$.
This contradicts square summability.

Finally put
\[
 T=\sqrt\beta\,T_w,\qquad
 u(t)=\beta^{-1/2}w(t/\sqrt\beta),\qquad
 u_t(t)=\beta^{-1}w_t(t/\sqrt\beta).
\]
Then $0<T<\infty$ and
$1+\norm{A^{1/2}u(t)}^2=\beta^{-1}c(t/\sqrt\beta)$,
so $u_{tt}(t)=\beta^{-3/2}w_{tt}(t/\sqrt\beta)$ yields
\eqref{eq:main} with $m(s)=1+s$, and \eqref{eq:string} for
$\gamma=0$. The two squared norms in \eqref{eq:blow} acquire
the positive factors $\beta^{-1}$ and $\beta^{-2}$ respectively.
Since $0<\beta<1$, the squared energy norm on the active
frequencies at the corresponding physical times is at least
$\beta^{-1} E/2=1001/2$ by \eqref{eq:tailfloor}.
Both \eqref{eq:blow} and the failure of strong convergence follow
under this invertible rescaling. The initial coefficients are
\[
 \hat u_0(\omega_i)=\frac{x_i(0)}{\sqrt\beta\,\omega_i},
 \qquad \hat u_1(\omega_i)=\frac{v_i(0)}{\beta},
\]
with all others zero. Hence \eqref{eq:initial} gives
\eqref{eq:coeff}. By \eqref{eq:time}, $T\le C\sqrt\beta D_R$.
The normalized energy equals $\beta^{-2}\cT(t/\sqrt\beta)$.
The integrated balance above and \eqref{eq:retained} give, for $t<T$,
\[
 4\int_0^t\sum_{n\ge1}\gamma(n)\abs{\partial_r\hat u(n,r)}^2\dd r
 =\beta^{-2}\bigl(E-\cT(t/\sqrt\beta)\bigr)
 \le C\beta^{-2}D_R .
\]
Monotone convergence gives the same bound at $T$. Both bounds
tend to zero with $D_R$ for the fixed family.
This proves Proposition~\ref{prop:blow}. \qed

\subsection{The choice of the waits and the data}\label{sec:data}

In both choices below we first fix an integer $j_1\ge1$ with
$C_a\le a^{j_1-1}$. Then
$\lambda_{l-1+j_1}=a^{j_1-1}\lambda_l\ge C_a\lambda_l$ for $l\ge1$.
The bound on the weight will cover the entire interval
$[1,C_a\lambda_l]$, including all frequencies of the spectral
clusters in Section~\ref{sec:clusters}.

\paragraph{Undamped waits.}
For $\gamma=0$ take $\Up_j=1$, $S_j=\sqrt{\lambda_j}$ and
$\theta=1/2$. Since $1+(\log\lambda)^2\le\sqrt\lambda$ for all
sufficiently large $\lambda$, \eqref{W1} and \eqref{W2} then suffice
for \eqref{H1}--\eqref{H3}.
Let $\varphi$ satisfy the hypotheses of Theorem~\ref{thm:main}(b).
For $\lambda\ge1$ put
\begin{equation}\label{eq:Phi}
 \varphi_1(\lambda)=\varphi(\lambda)+\lambda^{2/3},\qquad
 I(\lambda)=\int_\lambda^\infty\varphi_1(r)r^{-2}\dd r,\qquad
 \Phi(\lambda)=\frac{\varphi_1(\lambda)}{\sqrt{I(\lambda)}} .
\end{equation}
The monotone weight is Borel measurable and locally bounded.
We have $3\lambda^{-1/3}\le I(\lambda)<\infty$ and
$I(\lambda)\downarrow0$. In particular $\Phi$ is nondecreasing.
On each compact interval $[\lambda,L]$, $I$ is absolutely
continuous with $I'(r)=-\varphi_1(r)r^{-2}$ almost everywhere and
$I\ge I(L)>0$. The chain rule for $\sqrt I$ gives
\[
 \int_\lambda^L\Phi(r)r^{-2}\dd r
   =2\sqrt{I(\lambda)}-2\sqrt{I(L)},\qquad
 \int_\lambda^\infty\Phi(r)r^{-2}\dd r
   =2\sqrt{I(\lambda)} .
\]
This calculation allows jumps of $\varphi$.

Set
\begin{equation}\label{eq:Hchoice}
 H_j=\Phi(\lambda_{j+j_1})\qquad(j\ge0).
\end{equation}

\begin{lemma}\label{lem:waits}
For large $R$ the numbers \eqref{eq:Hchoice} satisfy
\eqref{W1} and \eqref{W2}. For each $l\ge1$ we have
$\varphi(\xi)\le\sqrt{I(\lambda_l)}\,H_{l-1}$
whenever $1\le\xi\le C_a\lambda_l$.
\end{lemma}
\begin{proof}
For large $R$, $I\le1$ on $[R,\infty)$, whence
$H_j\ge\lambda_j^{2/3}\ge S_j$. Monotonicity of $\Phi$ gives
$H_j\le H_{j+1}$ and
\[
 \int_{\lambda_{j+j_1}}^{\lambda_{j+j_1+1}}\Phi(r)r^{-2}\dd r
 \ge H_j\Bigl(\frac1{\lambda_{j+j_1}}-\frac1{\lambda_{j+j_1+1}}\Bigr)
 =\frac{a-1}{a^{j_1+1}}\frac{H_j}{\lambda_j}.
\]
Summing over $j$ gives
$\sum_j H_j/\lambda_j\le 2a^{j_1+1}\sqrt{I(R)}/(a-1)=o(1)$.
Finally $\lambda=\lambda_{l-1+j_1}\ge C_a\lambda_l\ge\lambda_l$
and hence
\[
 \varphi(\xi)\le\varphi_1(\lambda)
 =\sqrt{I(\lambda)}\,\Phi(\lambda)
 \le\sqrt{I(\lambda_l)}\,H_{l-1}.
\]
\end{proof}

\paragraph{Admissible waits with damping.}
The same offset $j_1$ works when the damping varies. In this case
the cost of waiting is weighted by $\Up_j$.

\begin{lemma}\label{lem:adm}
Let $\gamma,\varphi$ satisfy the hypotheses of
Theorem~\ref{thm:dich}(b), with $\mathcal I<\infty$ in
\eqref{eq:dini}. Increase $\theta$ to $\max\{\theta,1/2\}$ if
necessary, before fixing $K$. For $x\ge1$ put
\[
 F_\gamma(x)=\frac{(1+\gamma(x))(1+\varphi(x))}{x^2},
 \qquad I_\gamma(x)=\int_x^\infty F_\gamma(r)\dd r,\qquad
 \Phi_\gamma(x)=\frac{1+\varphi(x)}{\sqrt{I_\gamma(x)}} .
\]
Then the sequences
\[
 \Up_j=1+\gamma(C_a\lambda_j),\qquad
 S_j=\Up_j+(\log\lambda_j)^2,\qquad
 H_j=S_j+\Phi_\gamma(\lambda_{j+j_1})
\]
satisfy \eqref{H1}--\eqref{H3}. For each $l\ge1$ we have
$\varphi(\xi)\le\sqrt{I_\gamma(\lambda_l)}\,H_{l-1}$
whenever $1\le\xi\le C_a\lambda_l$.
\end{lemma}
\begin{proof}
Increasing $\theta$ preserves monotonicity of the ratio
$\lambda^\theta/(1+\gamma(\lambda))$, since the extra factor is
nonnegative and nondecreasing. Write
\[
 g(r)=(1+\gamma(r))(\varphi(r)+\gamma(r)),\qquad
 B_\gamma(r)=\frac{2(1+\gamma(r))^2+(\log r)^4}{r^2}.
\]
All integrands are measurable. On $[1,\infty)$ we have
$1\le r^2F_\gamma(r)\le1+g(r)$,
$(1+\gamma(r))^2\le1+2g(r)$ and $\log r\le8r^{1/8}$.
The finiteness of $\mathcal I$ proves integrability of both
$F_\gamma$ and $B_\gamma$. In particular
$1/x\le I_\gamma(x)<\infty$, $I_\gamma(x)\downarrow0$ and
$\Phi_\gamma$ is nondecreasing.

The ratio condition gives $\Up_{j+1}\le a^\theta\Up_j$.
Once $\log R\ge\log a/(a^{\theta/2}-1)$, we have
$\log\lambda_{j+1}\le a^{\theta/2}\log\lambda_j$ for all $j$.
Consequently $S_{j+1}\le a^\theta S_j$.
Monotonicity gives the remaining inequalities in \eqref{H1} and
\eqref{H2}, with the supremum attained at $C_a\lambda_j$.

For \eqref{H3} put $z=\lambda_j$, $x=\lambda_{j+j_1}=za^{j_1}$
and $u=\Up_j$. For $x\le r\le ax$ we have $u\le1+\gamma(r)$,
whence
\[
 u S_j\le 2u^2+(\log z)^4\le r^2B_\gamma(r),\qquad
 u(1+\varphi(x))\le r^2 F_\gamma(r).
\]
Define $D=a^{j_1+1}/(a-1)$ and
$\mathcal P(x)=\int_x^\infty B_\gamma(r)\dd r+2\sqrt{I_\gamma(x)}$.
Since $\int_x^{ax}r^{-2}\dd r=1/(Dz)$, integration gives
\[
 \frac{\Up_j H_j}{\lambda_j}
 \le D\left(\int_x^{ax} B_\gamma(r)\dd r+
       \frac{I_\gamma(x)-I_\gamma(ax)}{\sqrt{I_\gamma(x)}}\right)
 \le D\bigl(\mathcal P(x)-\mathcal P(ax)\bigr).
\]
The last inequality follows by factoring the difference of squares.
Summing this telescoping bound gives
$\sum_j\Up_j H_j/\lambda_j\le D\mathcal P(Ra^{j_1})=o(1)$.
Neither choice of waits requires an upper bound on $H_{j+1}/H_j$.

Finally $y=\lambda_{l-1+j_1}\ge C_a\lambda_l\ge\xi$ gives
\[
 \varphi(\xi)\le1+\varphi(y)
 =\sqrt{I_\gamma(y)}\,\Phi_\gamma(y)
 \le\sqrt{I_\gamma(\lambda_l)}\,H_{l-1}.\qedhere
\]
\end{proof}

\begin{proof}[Proof of Theorems~\ref{thm:main}(b) and~\ref{thm:dich}(b)]
Take the family of Lemma~\ref{lem:waits} for the undamped theorem
and that of Lemma~\ref{lem:adm} for the theorem with damping.
Use Proposition~\ref{prop:blow} once, fixing $R$, the initial pair,
the solution and $T$ independently of $\Theta,q,\sigma$.
Write $I_*$ for $I$ or $I_\gamma$, respectively.
Given $\Theta,q>0$, we have for $1\le\xi\le C_a\lambda_l$
\[
 \frac{\Theta\varphi(\xi)+(q+2)\log\xi}{H_{l-1}}
 \le\Theta\sqrt{I_*(\lambda_l)}
      +(q+2)\frac{\log(C_a\lambda_l)}{(\log\lambda_{l-1})^2}
 \longrightarrow0\qquad(l\to\infty).
\]
Thus for some $l_0\ge2$,
\begin{equation}\label{eq:absorb}
 \Theta\varphi(\xi)+(q+2)\log\xi\le\mu H_{l-1}
 \qquad(l\ge l_0,\ 1\le\xi\le C_a\lambda_l).
\end{equation}
For $n=\omega_i$ with $i=(l,d)$, $l\ge l_0$, \eqref{eq:coeff}
bounds the $n$-th summand of \eqref{eq:data} by
$C n^{-2}\ee^{-\mu H_{l-1}}\le C n^{-2}$.
The frequencies are distinct and the remaining nonzero terms are
finite in number, including those allowed at $F_0,G_0,F_1$.
This proves \eqref{eq:data} with the required quantifiers.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:G}]
The weight $\varphi(\lambda)=\lambda/(2+\log\lambda)^2$
has derivative $\log\lambda/(2+\log\lambda)^3\ge0$ on $[1,\infty)$
and $\int_1^\infty\varphi(\lambda)\lambda^{-2}\dd\lambda=1/2$.
Take the pair supplied by Theorem~\ref{thm:main}(b).
For every $s>1$ we have $n^{1/s}/\varphi(n)\to0$, so
$2rn^{1/s}\le\varphi(n)+C(r,s)$ for every $r>0$.
Using \eqref{eq:data} with $\Theta=q=1$ gives
$\sum_n\ee^{2rn^{1/s}}(\abs{\hat u_0(n)}^2+\abs{\hat u_1(n)}^2)<\infty$
for that same pair, proving \textup{(G2)} and hence \textup{(G1)}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:DC}]
For $t>0$ define
\[
 \psi(t)=\sup_{p\ge0}\log(t^p/M_p).
\]
The root growth of $M_p$ implies that the supremum is finite and
attained. The term $p=0$ gives $\psi\ge0$, and $\psi$ is nondecreasing.

Consider first the full-line class with the same derivative bounds
as $\mathcal E\{M\}$ and no symmetry or periodicity requirement.
Quasi-analyticity of this class implies that of the odd periodic
subspace. Conversely, if the full-line class fails to be
quasi-analytic, it contains a nonzero compactly supported function
by \cite[Theorem~19.10]{R}. Take a nonzero real or imaginary part
and apply an affine change of variable to put its support inside
$(0,\pi)$. This multiplies the derivative bound of order $p$ by
$|b|^p$, where $b$ is the slope of the affine map. Odd reflection
and $2\pi$-periodic continuation now give a nonzero member with
the same bounds, identically zero near $0$. Both operations are
smooth across the joins since the function vanishes near both
endpoints.

In \cite[Theorem~19.11(a),(c),(e)]{R} the function denoted by
$q$ satisfies $\log q=\psi$. The theorem characterizes
quasi-analyticity by divergence of the quotient series in
\[
 \sum_{p\ge1}\frac{M_{p-1}}{M_p}=\infty
 \quad\Longleftrightarrow\quad
 \int_0^\infty\frac{\psi(t)}{1+t^2}\dd t=\infty
 \quad\Longleftrightarrow\quad
 \int_1^\infty\frac{\psi(t)}{t^2}\dd t=\infty .
\]
Here $\psi$ is bounded on $(0,1]$, and $t^2\le 1+t^2\le 2t^2$
for $t\ge1$. For each $b>0$,
\[
 \int_1^\infty\psi(b\lambda)\lambda^{-2}\dd\lambda
   = b\int_b^\infty\psi(t)t^{-2}\dd t ,
\]
so the same test applies at every fixed dilation.

One can also verify the integral test directly. Let
$\mu_j=M_j/M_{j-1}$ for $j\ge1$. By log-convexity the quotients
are nondecreasing, and $\mu_j\ge M_j^{1/j}\to\infty$.
The successive increments of $\log(t^p/M_p)$ in $p$ are
$\log(t/\mu_j)$, which are nonincreasing and eventually negative.
The largest partial sum, including the empty sum, is therefore
$\psi(t)=\sum_{j\ge1}\max\{0,\log(t/\mu_j)\}$.
By Tonelli's theorem, allowing the value $+\infty$,
\[
 \int_0^\infty\psi(t)t^{-2}\dd t
 =\sum_{j\ge1}\int_{\mu_j}^\infty\log(t/\mu_j)t^{-2}\dd t
 =\sum_{j\ge1}\frac1{\mu_j}.
\]
Here the integral below $1$ is finite since $\psi$ is bounded there and
vanishes on $(0,\mu_1]$.

In the quasi-analytic case take common constants $B,C>0$ for
the two odd extensions. For either datum $f$,
\[
 \hat f(n)=\tfrac12\sqrt{2/\pi}
     \int_{-\pi}^{\pi}\tilde f(x)\sin(nx)\dd x .
\]
Integrating by parts $p$ times over the period gives
$\abs{\hat f(n)}\le\sqrt{2\pi}\,C(B/n)^pM_p$.
Thus $\abs{\hat f(n)}\le\sqrt{2\pi}\,C\ee^{-\psi(n/B)}$.
Take $\varphi(\lambda)=\psi(\lambda/B)$. Bounding the velocity
factor $n$ by $n^3$, we bound the series in \eqref{eq:classa}
at $r=1$ by a constant times
\[
 \sum_{n\ge1} n^3\ee^{-\psi(n/B)}
   \le B^5 M_5 \sum_{n\ge1}n^{-2}<\infty .
\]
Theorem~\ref{thm:main}(a) applies.

In the remaining case, for each integer $k\ge1$ choose
$\Lambda_k\ge k$ in strictly increasing order so that
\[
 \int_{\Lambda_k}^\infty \psi(k\lambda)\lambda^{-2}\dd\lambda
 \le 2^{-k}.
\]
Set
\[
 \varphi(\lambda)=
 \max\bigl(\{0\}\cup
     \{\psi(k\lambda): k\ge1,\ \Lambda_k\le\lambda\}\bigr).
\]
This finite maximum is nondecreasing. Bounding it by the sum of
the included terms and integrating gives
$\int_1^\infty\varphi(\lambda)\lambda^{-2}\dd\lambda\le1$.
For each $k\ge1$ we have on the entire ray $\lambda\ge1$
\[
 \psi(k\lambda)\le\varphi(\lambda)+\psi(k\Lambda_k).
\]
Indeed the first term on the right suffices above the cutoff
and the second suffices below it.

Apply Theorem~\ref{thm:main}(b) once to this weight. For either
of the resulting initial functions $f$, \eqref{eq:data} at
$\Theta=2$, $q=4$ gives
$\abs{\hat f(n)}\le D n^{-2}\ee^{-\varphi(n)}$
with $D$ independent of $k,p,n$. For all $p\ge0$ and $n,k\ge1$,
\[
 n^p\abs{\hat f(n)}
 \le D n^{-2}\, k^{-p} M_p
          \ee^{\psi(kn)-\varphi(n)}
 \le D \ee^{\psi(k\Lambda_k)} n^{-2} k^{-p} M_p .
\]
Hence the normalized sine series and each of its differentiated
series converge absolutely and uniformly on $\RR$.
Its sum agrees with $f$ on $[0,\pi]$ by completeness of the
sine basis and continuity, so it gives the smooth odd periodic
extension. We obtain
\[
 \norm{\tilde f^{(p)}}_\infty
 \le \sqrt{2/\pi}\,D\ee^{\psi(k\Lambda_k)}
       \Bigl(\sum_{n\ge1}n^{-2}\Bigr) k^{-p} M_p .
\]
For any $B>0$ choose $k\ge1$ with $1/k\le B$.
The prefactor is independent of $p$, proving the Beurling bounds
for both data of the same solution. The blow-up and the absence
of a strong energy limit follow from the same application of
Theorem~\ref{thm:main}(b).
\end{proof}

\paragraph{Bounded damping.}
As a separate consequence, both conclusions of
Corollary~\ref{cor:DC} hold for the string with any fixed bounded
$\gamma$ satisfying the hypotheses of Theorem~\ref{thm:dich}.
Indeed, if $G=\sup\gamma$, then for every weight under consideration
\[
 J(\varphi)\le\mathcal I\le (1+G)\bigl(J(\varphi)+G\bigr).
\]
Thus the preceding argument applies with Theorem~\ref{thm:dich}
in place of Theorem~\ref{thm:main}, using the sine representation
in the global direction. In the non-quasi-analytic case the pair
may depend on $\gamma$ but works for every Beurling parameter $B>0$.

\begin{remark}[Lifespan and energy]\label{rem:lifespan}
For the string solutions of Proposition~\ref{prop:blow} the doubled
energy after rescaling is
\[
 \norm{u_t(t)}^2+\norm{A^{1/2}u(t)}^2+\tfrac12\norm{A^{1/2}u(t)}^4
 =\beta^{-2}\cT(t/\sqrt\beta).
\]
Its initial value is always $\beta^{-2}E=2\,002\,000$.
For $\gamma=0$ it is conserved, and in general its loss up to any
$t<T$ is at most $C\beta^{-2}D_R$.

For fixed large $R$ the admissibility bounds give
$\gamma(\lambda)\le C_R(1+\lambda)$ on $[0,\infty)$. Indeed take
the first $j\ge0$ with $\lambda\le C_a\lambda_j$ and use
$\gamma(\lambda)\le\Up_j\le\lambda_j$. If $j>0$, then
$\lambda_j<a\lambda/C_a$. Only the values of $\gamma$ at positive
integers enter the string, so we may use its Borel extension by
zero off these integers. Thus Lemma~\ref{lem:local} applies.
A smooth Dirichlet solution has
$(u,u_t)\in C([0,T);D(A)\times D(A^{1/2}))$ and satisfies the
modal equations, so uniqueness holds on the common lifespan.
The absence of a strong energy limit rules out any longer smooth
solution. By \eqref{eq:time}, $T=\sqrt\beta\,T_w\to0$ as
$R\to\infty$. Even for a fixed damping admitting such a family,
the initial energy alone gives no positive lower bound on the
smooth lifespan.
\end{remark}

\section{Other operators}\label{sec:ops}\label{sec:opsd}

\subsection{Domains and manifolds}\label{sec:domains}
We first deduce Corollary~\ref{cor:domains} from Theorem~\ref{thm:ops}.
Let $\mathcal V$ be $H^1_0(\Omega)$ or $H^1(\Omega)$, where $H^1$ uses
the weak gradient and $H^1_0$ is the closure of $C_c^\infty(\Omega)$
in $H^1$. Testing against smooth compactly supported vector fields
shows that the weak gradient is closed. Thus both form domains
are complete in the $H^1$ norm. In either case the realization is specified by
\[
 Az=f\quad\Longleftrightarrow\quad
 z\in\mathcal V,\quad f\in L^2,\quad
 \int_\Omega\langle\nabla z,\nabla h\rangle\dd V
 =\langle f,h\rangle_{L^2}\quad(h\in\mathcal V).
\]
Interior integration by parts gives $C_c^\infty(\Omega)\subset D(A)$,
and $Az=-\Delta z$ distributionally on $\Omega$. This densely defined
nonnegative symmetric operator is self-adjoint since $I+A$ is onto,
by Riesz representation in $\mathcal V$ with its $H^1$ norm. For
$z\in D(A)$,
$\norm{A^{1/2}z}^2=\langle Az,z\rangle=\int_\Omega\abs{\nabla z}^2\dd V$.
This construction also works on incomplete manifolds.

We adapt the interior test of \cite{Xv2}. Choose a patch supporting a
smooth real phase $\psi$ with $\abs{\nabla\psi}=1$. Use $\psi=x_1$
in Euclidean space. On a manifold take a patch in a punctured normal
ball about $p$ and use $\psi(x)=\abs{\exp_p^{-1}x}$, by the Gauss
lemma \cite[Corollary~4.44]{HS}. Choose a nonzero real
$\chi\in C_c^\infty$ supported in this patch. The two real functions
$f=\chi\cos(\lambda\psi)$ and $g=\chi\sin(\lambda\psi)$, extended
by zero, belong to $D(A)$. For
$L=2\langle\nabla\chi,\nabla\psi\rangle+\chi\Delta\psi$ we have
\[
 \begin{pmatrix}(A-\lambda^2)f\\ (A-\lambda^2)g\end{pmatrix}
 =
 \begin{pmatrix}\cos(\lambda\psi)&\sin(\lambda\psi)\\
 \sin(\lambda\psi)&-\cos(\lambda\psi)\end{pmatrix}
 \begin{pmatrix}-\Delta\chi\\ \lambda L\end{pmatrix}.
\]
The matrix is orthogonal. The sum $\mu_f+\mu_g$ of the spectral
measures for $A^{1/2}$ has mass $\norm\chi^2$, and for $\lambda\ge1$,
\[
 \int(\kappa^2-\lambda^2)^2\dd(\mu_f+\mu_g)(\kappa)
 =\norm{\Delta\chi}^2+\lambda^2\norm L^2
 < C^2\lambda^2\norm\chi^2
\]
with a fixed $C>0$. Since
$\abs{\kappa^2-\lambda^2}\ge\lambda\abs{\kappa-\lambda}$ for
$\kappa\ge0$, the interval $[\lambda-C,\lambda+C]$ has nonzero
spectral projection. This proves relative density over the reals.

Theorem~\ref{thm:ops} now applies to each $\gamma,\varphi$ as
in that theorem with finite integral \eqref{eq:dini}. In the case
$\gamma(\lambda)=\delta\lambda^{2\sigma}$,
$0\le\sigma<1/4$, $\delta\ge0$, take
\[
 \varphi(\lambda)=\frac{\lambda^{1-2\sigma}}{(4+\log\lambda)^2}
 \qquad(\lambda\ge1).
\]
This is nondecreasing since
$1-2\sigma-2/(4+\log\lambda)\ge0$. In \eqref{eq:dini} the weight
term is bounded by $(1+\delta)/(\lambda(4+\log\lambda)^2)$,
and the remaining terms are integrable since $4\sigma<1$.
For every $s>1/(1-2\sigma)$ and $r>0$,
$2r\lambda^{1/s}\le\varphi(\lambda)+C_{r,s}$. By spectral calculus
\eqref{eq:dataops} with $\Theta=q=1$ therefore gives the asserted
regularity for a single pair of data. For $\delta=0$ the damping
vanishes regardless of $\sigma$, so we may take $\sigma=0$ and
obtain all $s>1$ and $r>0$ simultaneously.

On a coordinate ball $U$ with closure compact in the chart,
interior elliptic regularity on nested larger balls gives
\[
 \norm z_{H^{2m}(U)}
 \le C_{U,m}\sum_{k=0}^m\norm{A^kz}_{L^2(\Omega)}
 \qquad (z\in D(A^m),\ m\ge1).
\]
Indeed apply \cite[Proposition~2.22 and Remark~2.23]{Salo} recursively
to $\Delta z=-Az$, using $\norm{\nabla h}^2=\langle Ah,h\rangle$
for $h=A^kz$, $k<m$. For smooth bounded Euclidean domains the
estimate holds on all of $\Omega$ with either boundary condition.
The strong $H^2$ realizations are self-adjoint \cite[Section~1]{BHT}
and agree with the variational ones by Green's identity. Apply
\cite[Theorem~2.2]{Grubb} to the invertible operator $I+A$ with $p=2$
to obtain $D(A^m)=D((I+A)^m)\hookrightarrow H^{2m}(\Omega)$.
For each integer $k\ge0$ choose $2m>k+\dim(\Omega)/2$.
Sobolev embedding now gives continuity of the solution and all its
time derivatives into $C^k$ on smaller closed balls, or on
$\overline\Omega$ in the smooth bounded case. This proves joint
smoothness, including right derivatives at zero. Since
$\gamma(\lambda)\le C(1+\lambda)$, the damping term also has this
regularity. The form identity identifies the coefficient in
Corollary~\ref{cor:domains}. Both limiting assertions follow from
Theorem~\ref{thm:ops}. \qed

\subsection{Normalization and eigenvalues}
To prove Theorem~\ref{thm:ops}, first reduce to covering radius
$C_0\le1/4$. Put $D=\max(1,4C_0)$ and
\[
 B=D^{-2}A,\qquad \widetilde\varphi(r)=\varphi(Dr)\quad(r\ge1),
 \qquad\widetilde\gamma(r)=D^{-1}\gamma(Dr)\quad(r\ge0).
\]
The covering radius for $B^{1/2}$ is $C_0/D$ above $\lambda_0/D$.
Taking $\theta$ nonnegative, for $b,r\ge1$ we have
\[
 1+\widetilde\gamma(br)
 \le 1-D^{-1}+b^\theta D^{-1}(1+\gamma(Dr))
 \le b^\theta(1+\widetilde\gamma(r)).
\]
Both functions are nondecreasing, and after $\lambda=Dr$ the
integral \eqref{eq:dini} for the transformed functions is at most
$D\mathcal I$.

Given the asserted solution $v$ for $B,\widetilde\gamma$, let
$u(t)=D^{-1}v(Dt)$. Then $u'(t)=v'(Dt)$,
$A^{1/2}u(t)=B^{1/2}v(Dt)$ and
$\gamma(A^{1/2})=D\widetilde\gamma(B^{1/2})$. Thus $u$ solves
\eqref{eq:abstract} with lifetime $T_B/D$. The squared higher norms
in \eqref{eq:blow} at order $\sigma>0$ acquire the common factor
$D^{4\sigma}$. The change of variables is an isomorphism of the
respective energy spaces and preserves smoothness into all power
domains. For the spectral projections of the square roots,
$\mathsf E_A(S)=\mathsf E_B(D^{-1}S)$. Hence the data lie in
$\mathsf E_A([D,\infty))H$ and the integral in \eqref{eq:dataops}
is at most $D^q$ times that for $B,\widetilde\varphi$.
We resume the notation $A,\varphi,\gamma$ with $C_0\le1/4$.

Choose spectral points $\bar\omega_i$ of $A^{1/2}$ with
$\abs{\bar\omega_i-R\Omega_i}\le1/4$ for every label $i=(l,d)$.
Since $\inf_i\Omega_i>0$, take $R$ so large that
$R\Omega_i\ge\lambda_0$ and $\bar\omega_i\ge2$ for all $i$.
Any choices $\abs{\omega_i-\bar\omega_i}\le1/4$ then satisfy
\eqref{eq:rho} with the original rounding bound and, by \textup{(F1)},
$\abs{\omega_i-\omega_{i'}}\ge c_K R\Omega_i-1$ for $i\ne i'$.
These are the properties of the rounding used in the modal
construction. The margin in the choice of $C_a$ in
Section~\ref{sec:waits} gives $\bar\omega_i+1\le C_a\lambda_l$,
and also $\bar\omega_i+1\le C_a\lambda_j$ for every label active
in generation $j$, uniformly in $R$ and the factors.
We fix $C_a$, then the shift $j_1\ge1$ with $C_a\le a^{j_1-1}$
and the family of waits of Lemma~\ref{lem:adm}, before taking
$R$ sufficiently large. The lower bound for $R$ may depend on
$\gamma$ and on the rate in \eqref{H3} for this fixed family.
It is uniform in all labels, stages and admissible return counts.

Suppose first that the covering condition holds with eigenvalues
and take $\omega_i=\bar\omega_i$ of this kind. Pick real unit
eigenvectors $\mathsf e_i$ at these frequencies. They are
orthonormal and their closed span reduces $A$, since every
spectral projection acts by $0$ or $1$ on each vector. Put
\[
 w(t)=\sum_i\omega_i^{-1}x_i(t)\mathsf e_i,\qquad
 w'(t)=\sum_i v_i(t)\mathsf e_i
\]
using the pairs of Section~\ref{sec:limit}. The tail estimates there
give locally uniform convergence in every power domain, also after
time differentiation by the modal equations and
$\gamma(\omega_i)\le\Up_l\le\lambda_l$. Thus
$\norm{A^{1/2}w}^2=\sum_i x_i^2$ and
\[
 w''+2\sqrt\beta\,\gamma(A^{1/2})w'
       +(\beta+\norm{A^{1/2}w}^2)Aw=0 .
\]
Rescaling by $\beta$ as in Section~\ref{sec:limit} gives
\eqref{eq:abstract}. Spectral integrals on this span are sums over
the $\omega_i$, so the initial estimate, blow-up and exclusion
of a strong limit follow as in that section. In the spectral
model of Section~\ref{sec:global}, each $\mathsf e_i$ has a
representative supported on $\{\lambda=\omega_i\}$. These sets
are disjoint, so the series give representatives satisfying
\eqref{d-eq:modal} after rescaling, on a common set of full
measure for all times. The orthogonal complement is unrestricted.

\subsection{Spectral clusters}\label{sec:clusters}
For general spectrum take the full closed intervals
\[
 \omega_i=\bar\omega_i,\qquad b_i=\ee^{-\lambda_l^2},\qquad
 B_i=[\omega_i-b_i,\omega_i+b_i]\qquad(i=(l,d)).
\]
They are disjoint by \textup{(F1)} for large $R$, and
$\mathsf E(B_i)\ne0$. Indeed every open neighbourhood of a
spectral point has nonzero projection, since a gap in the
spectral measure would give a bounded inverse of
$A^{1/2}-\omega_i$ by spectral calculus. The bounds above give
\[
 B_i\subset[1,C_a\lambda_l],\qquad
 B_i\subset[1,C_a\lambda_j]\quad
     \text{if $i$ is active in generation $j$}.
\]
For $1\le\lambda\le\lambda'$ we have
\[
 \begin{aligned}
 0\le\gamma(\lambda')-\gamma(\lambda)
   &\le \bigl((\lambda'/\lambda)^\theta-1\bigr)(1+\gamma(\lambda))\\
   &\le \frac{1+\gamma(\lambda)}{\lambda}(\lambda'-\lambda)
     \le (1+\gamma(1))(\lambda'-\lambda).
 \end{aligned}
\]
Here $(1+\gamma(\lambda))\lambda^{-\theta}$ is nonincreasing
and $0\le\theta<1$. Thus $\gamma$ is Lipschitz on $[1,\infty)$
and its oscillation on $B_i$ is at most $2(1+\gamma(1))b_i$.

The cluster argument itself also works for nonnegative Borel
damping with a fixed family satisfying \eqref{H1}--\eqref{H3}.
Without the ratio bound start with the interval of radius $b_i/2$
about $\bar\omega_i$. The damping is bounded there by \eqref{H2}.
Partition a bounded interval containing its range into finitely
many Borel intervals of length at most $b_i$. At least one
preimage in the frequency interval has nonzero projection.
Take this preimage as $B_i$ and choose $\omega_i$ in its intersection
with the spectrum, which supports $\mathsf E$. This gives the same
rounding and containment bounds, with both oscillations at most $b_i$.

For either construction put
\[
 \mathfrak b_i=\ee^{-3\lambda_l^2/4},\qquad
 \mathfrak h_l=\ee^{-\lambda_l^2/2}.
\]
Increasing the lower bound on $R$ for the fixed damping gives
\[
 \abs{\omega-\bar\omega_i}\le1/4,\qquad
 \abs{\omega-\omega_i}\le\mathfrak b_i,\qquad
 \abs{\gamma(\omega)-\gamma(\omega_i)}\le\mathfrak b_i
 \qquad(\omega\in B_i).
\]
This leaves the full radius $b_i$ in the Lipschitz case and
allows us to absorb constants uniformly in the transfer estimates.

Pick a real unit vector $g_i\in\mathsf E(B_i)H$ and let
$\nu_i(S)=\norm{\mathsf E(S)g_i}^2$. These are probability
measures concentrated on the respective sets. For bounded Borel
$f$ on $B_i$ we have
$\norm{f(A^{1/2})g_i}^2=\int_{B_i}f^2\dd\nu_i$, using zero
extension, and different sets give orthogonal ranges.

Write $Y_i(t,\omega)=(x_i(t,\omega),v_i(t,\omega))$ for the pair
of multipliers of $A^{1/2}w,w'$ on $B_i$. In physical time we solve
\begin{equation}\label{eq:cluster}
 \begin{aligned}
 \partial_t x_i&=\omega v_i,\qquad
 \partial_t v_i=-\omega c x_i-2\sqrt\beta\,\gamma(\omega)v_i,\\
 c&=\beta+\sum_i\int_{B_i}x_i(t,\omega)^2\dd\nu_i(\omega).
 \end{aligned}
\end{equation}
We work pointwise in $C(B_i,\RR^2)$ for the closed intervals above,
or in the Banach space of bounded Borel maps with the supremum norm
for the partition construction. In either case the central pair
$Z_i(t)=(x_i(t),v_i(t))=Y_i(t,\omega_i)$ makes sense even if
$\nu_i(\{\omega_i\})=0$. Put
\[
 h_i(t,\omega)=Y_i(t,\omega)-Z_i(t),\qquad
 \norm{h_i(t)}=\sup_{\omega\in B_i}\abs{h_i(t,\omega)} .
\]
The initial pair $Y_i(0,\omega)$ will be constant on $B_i$, so the
initial displacement multiplier is $x_i(0)/\omega$.

At each stage use the finite set of labels of that stage and zero
states elsewhere. The vector field on this finite product of Banach
spaces is smooth since both multipliers are bounded on each $B_i$.
On generation $j$ use $\tau=\lambda_j t$ and put
\[
 \rho_\omega=\omega/\lambda_j,\qquad
 \dm_\omega=\sqrt\beta\,\gamma(\omega)/\lambda_j,\qquad
 \vk_\omega=\dm_\omega/\rho_\omega .
\]
These satisfy the bounds of \eqref{eq:dm} uniformly in $\omega\in B_i$,
in particular $\dm_\omega\le C\vr_j$ on active clusters and
$\vk_\omega\le C\vr_l=o(1)$ on all clusters. We write the integrals
over $B_i$ without the domain when the measure is specified.
Differentiation gives
\begin{align*}
 \cT&=\sum_i\int v_i(\omega)^2\dd\nu_i+
 M_\beta\Bigl(\sum_i\int x_i(\omega)^2\dd\nu_i\Bigr),\\
 \cT'&=-p,\qquad
 p=4\sum_i\int\dm_\omega v_i(\omega)^2\dd\nu_i .
\end{align*}
Here a prime denotes differentiation in $\tau$. The nonincreasing
energy bounds $c$. Hence the pointwise linear equations bound the
product norm on finite time intervals for each fixed truncation and
give continuation. We next prove estimates uniform in the truncation.

\paragraph{Sections and parameters.}
At a node on edge $m$ a state consists of the central pairs, the
energy $\cT$ and the functions $h_i$ with $h_i(\omega_i)=0$ and $\norm{h_i}\le\mathfrak h_l$,
subject to this energy and the central section condition. In
\eqref{eq:q} replace $X,V$ by
\begin{align*}
 X&=\sum_i\int (x_i+h_i^x)^2\dd\nu_i-\sum_{i\in\act(m)}x_i^2,\\
 V&=\sum_i\int (v_i+h_i^v)^2\dd\nu_i-\sum_{i\in\act(m)}v_i^2.
\end{align*}
Thus $c=\beta+X+\sum_{i\in\act(m)}x_i^2$, and the active central
pairs satisfy the energy identity in \eqref{eq:ideal} with
$\fq=(\beta+X,\cT-V-M_\beta(X))$. The corrections $X,V$ can
have either sign. The identity for the polynomial $M_\beta$
holds for all real $X$, and the bounds below keep $\beta+X$
near $\beta$.

At the low label $i_0$ we have $x_{i_0}=0$. Define
\begin{align*}
 R_x&=\sum_i\int (x_i+h_i^x)^2\dd\nu_i,\qquad
 \bar h_v=\int h_{i_0}^v\dd\nu_{i_0},\\
 R_v&=\sum_{i\ne i_0}\int (v_i+h_i^v)^2\dd\nu_i
          +\int (h_{i_0}^v)^2\dd\nu_{i_0}.
\end{align*}
With $\vartheta$ the sign of the reference low velocity, the root is
\[
 v_{i_0}=-\bar h_v+\vartheta\sqrt{\cT-M_\beta(R_x)-R_v+(\bar h_v)^2}.
\]
The reference low velocities are uniformly separated from zero by
transversality, convergence at both ends and the finite number of
types. The derivative of the energy in $v_{i_0}$ is
$2(v_{i_0}+\bar h_v)$ and stays bounded away from zero on the chosen
branch. The root is smooth on a fixed small neighbourhood.
Both readings at a middle use the same low label and sign and
the same full sums $R_x,R_v,\bar h_v$. Thus they give the same root.

\paragraph{Arc estimates.}
In \eqref{eq:near} use the central coordinates and the full energy,
with last condition
\[
 N_4(\bZ)+\sum_{i=(l,d)}\lambda_l^2\norm{h_i}\le r_0^2.
\]
Here $N_p(\bZ)$ still sums over passive central pairs, whereas
the deviation sum includes all labels. In \eqref{eq:q} use
\[
 \sigma(\bZ)=\sum_{\rm pas}\rho_i\abs{Z_i}^2+
              \sum_i\rho_i(\norm{h_i}+\mathfrak b_i).
\]
The second sum is bounded by $C\mathcal H_R/\lambda_j=o(1)\vr_j$,
where
\[
 \mathcal H_R=\sum_{i=(l,d)}\lambda_l^2(\mathfrak h_l+\mathfrak b_i)=o(1)
\]
since each summand is bounded by $C\lambda_l^{-2}$ for large $R$.

An arc ends when the central coordinates reach the target section.
Its loss is $\loss(\bZ)=\int_0^D p(\tau)\dd\tau$. In
Lemma~\ref{lem:arcs}(c) keep all initial deviations fixed, along
with the passive central pairs and initial energy, and replace
$N_2(\bZ)$ by $N_2(\bZ)+\sum_{i=(l,d)}\lambda_l^2\norm{h_i}$.
For (d) and (e), writing $\delta$ for the difference of two states
at the same node, use
\begin{equation}\label{eq:Deltah}
 \begin{aligned}
 \Delta={}&\abs{\delta y}+\abs{\delta\cT}
       +\sum_i\norm{\delta h_i}\\
 &+\sum_{i=(l,d)\notin\act(m)}
   \lambda_l(\abs{Z_i}+\abs{\tilde Z_i}+\mathfrak h_l)
          \abs{\delta Z_i}.
 \end{aligned}
\end{equation}
We verify the lemma with these changes.

Take a common interval $[0,D_*]$ longer than all reference arcs.
The derivatives $c',c''$ are sums of integrals of
\[
 2\rho_\omega x_i(\omega)v_i(\omega),\qquad
 2\rho_\omega^2(v_i(\omega)^2-cx_i(\omega)^2)
 -4\rho_\omega\dm_\omega x_i(\omega)v_i(\omega),
\]
respectively. The active terms are bounded by the energy since
their $\rho_\omega$ are bounded. The initial suprema on passive
clusters are at most $\abs{Z_i}+\mathfrak h_l$. Under a provisional
bound on $\abs{c'}$, the identity
$(cx^2+v^2)'=c'x^2-4\dm_\omega v^2$ bounds all forward transfers by
a fixed constant. The passive contributions to
$\abs{c'}+\abs{c''}$ are therefore at most
\[
 C\sum_{i\notin\act(m)}\lambda_l^2(\abs{Z_i}^2+\mathfrak h_l^2)
 \le Cr_0^2+o(1).
\]
This closes the bound on $\abs{c'}$ for small $r_0$ and large $R$,
as in part (a), and also bounds $\abs{c''}$. The form
\eqref{eq:form} controls the reduced transfers in both directions.
All these bounds hold even at frequencies of zero spectral mass.

For active labels the initial central norm is bounded by the
$L^2(\nu_i)$ norm plus $\mathfrak h_l$. At any label both
$\rho_\omega-\rho_i$ and $\dm_\omega-\dm_i$ are $O(\mathfrak b_i/\lambda_j)$.
Taking time zero at the start of the arc, variation of constants
with the common coefficient $c$ therefore gives
\[
 \sup_{\tau\in[0,D_*],\,\omega\in B_i}
 \abs{Y_i(\tau,\omega)-Z_i(\tau)}
 \le C(\norm{h_i(0)}+\mathfrak b_i/\lambda_j)
 \le C(\mathfrak h_l+\mathfrak b_i/\lambda_j).
\]
In particular the active terms of $X'$ are differences of integrals
of $2\rho_\omega x_i(\omega)v_i(\omega)$ and their central values.
Combining with the passive estimate gives
\[
 \abs{X'}\le\frac C{\lambda_j}
 \left(\sum_{i\notin\act(m)}\lambda_l\abs{Z_i(0)}^2+\mathcal H_R\right).
\]
Put $p_c=4\sum_{i\in\act(m)}\dm_i v_i^2$ using central velocities.
The exact identities are
\[
 V'=-cX'-p+p_c,\qquad
 \fq_2'=X'\sum_{i\in\act(m)}x_i^2-p_c .
\]
Both $p$ and $p_c$ are $O(\vr_j)$, since
$\dm_\omega\le C\vr_j$ on active clusters and
$\dm_\omega\le C\lambda_l/\lambda_j$ on passive ones.
Thus the full loss and parameter drift are $O(\vr_j)$. The
central active pairs start with the exact energy at parameter
$\fq(0)$. Freezing $X$ at its initial value, the frequency errors
and the active damping perturb the ideal system by $O(\vr_j)$.
Gronwall's inequality and transversality give the comparison of
coefficients, durations and outputs in (b). For a passive central
transfer the reduced generator differs from the ideal one at the
same frequency by $O(\rho_i\abs{\delta c}+\dm_i)$, giving the
same transfer estimate as in (b).

For two states the root formula gives
$\abs{\delta v_{i_0}(0)}\le C\Delta$. At a common time $\tau$,
variation of constants bounds the difference in cluster $i$ by
\[
 C(\abs{\delta Z_i(0)}+\norm{\delta h_i(0)})
 +C\rho_i(\abs{\tilde Z_i(0)}+\mathfrak h_l)
           \int_0^\tau\abs{\delta c(r)}\dd r .
\]
Multiply by the sum of the two amplitudes, integrate and sum.
The first terms cost $C\Delta$, and the coefficient of the integral
is bounded. Gronwall gives $\sup\abs{\delta c}\le C\Delta$, hence
$\abs{\delta D}\le C\Delta$ and the transfer estimates of (d).
Expanding the squares in $X,V$ gives the sharper initial estimate
\begin{align*}
 \abs{\delta\fq}\le\abs{\delta\cT}+C\Bigl(&
 \sum_{i\notin\act(m)}
   (\abs{Z_i}+\abs{\tilde Z_i}+\mathfrak h_l)\abs{\delta Z_i}\\
 &+\sum_i\norm{\delta h_i}
     +\Delta\sum_{i\in\act(m)}\mathfrak h_l\Bigr).
\end{align*}
The last factor occurs because the active central squares cancel.
The coefficient of $\abs{\delta\cT}$ outside the parentheses is one.

To compare losses, the active rates differ by $O(\vr_j\Delta)$.
Writing $A_i=\abs{Z_i(0)}+\abs{\tilde Z_i(0)}+2\mathfrak h_l$,
the passive part of the rate difference is bounded by
\[
 \frac C{\lambda_j}\sum_{i\notin\act(m)}\lambda_l A_i
  \bigl(\abs{\delta Z_i(0)}+\norm{\delta h_i(0)}
                      +\rho_i A_i\Delta\bigr)
 \le C\vr_j\Delta .
\]
Indeed $\sum_{i\notin\act(m)}\lambda_l^2 A_i^2$ is bounded, so
$\lambda_l A_i\le C$ for every passive label. This is why the
unweighted sum of deviation differences suffices in \eqref{eq:Deltah}.
The extra interval due to the difference of durations costs at most
$C\vr_j\abs{\delta D}$. This proves (e).

The correction to the rate summed over \emph{all} central labels,
including passive ones, is
\[
 p-4\sum_i\dm_i v_i^2
 =4\sum_i\int\bigl((\dm_\omega-\dm_i)v_i(\omega)^2
          +\dm_i(v_i(\omega)^2-v_i^2)\bigr)\dd\nu_i.
\]
Its absolute value, and that of its integral over the arc, are at most
\[
 \frac C{\lambda_j}\sum_{i=(l,d)}
            \lambda_l(\mathfrak h_l+\mathfrak b_i)
 \le\frac C{\lambda_j}\sum_l\lambda_l\mathfrak h_l .
\]
Indeed the first term uses the oscillation of $\gamma$, the second
the deviation estimate and $\dm_i\le C\lambda_l/\lambda_j$.
The preceding comparison of losses also holds with every evaluation
at $\omega_i$ in place of the integral over $B_i$, along the same
two coefficient paths. Subtracting gives $C\vr_j\Delta$ for
the change in the integrated correction between states.
When $\gamma=0$ both rates vanish and $\cT$ is constant.

For (c) vary $y$ at fixed initial energy, passive central pairs and
deviations. The preceding comparison bounds $\partial_y c$ uniformly.
The passive derivatives have size
$O(\rho_i(\abs{Z_i(0)}+\norm{h_i(0)}))$, since the passive
initial functions are fixed. For an active label subtract the
variational equations at $\omega$ and $\omega_i$. The initial
difference is zero, including at the low label. The generator
difference is $O(\mathfrak b_i/\lambda_j)$, and the difference
of the terms containing $\partial_y c$ costs
$O(\norm{h_i(0)}+\mathfrak b_i/\lambda_j)$ by the active estimate
above. Hence the active derivative difference satisfies the latter
bound as well. Differentiating the squares and cancelling the active
central terms gives
\[
 \abs{\partial_y X}\le C\Bigl(
 N_2(\bZ)+\sum_{i=(l,d)}\lambda_l^2\norm{h_i(0)}
             +\lambda_j^{-1}\mathcal H_R\Bigr)
\]
throughout the arc, with $N_2$ taken at its start. The derivative
of the initial low root differs from the ideal derivative at
$\fq^0$ by at most this bound plus $C\abs{\cT(0)-E}$, by the
root formula. Since $\lambda_j^{-1}\le\vr_j$, comparison of the
central variational equations and differentiation of the transverse
hitting time give (c) with the stated error, including the external
transfer on returns. In particular $\partial_y\fq(0)$ need not
vanish, but the terms from the active corrections carry a factor
$\norm{h_i(0)}$.

\paragraph{Estimates for the histories.}
Use the \emph{full} damped transfers $W_{\omega,s}$ for the
histories. On a passive central label
$W_{\omega_i,s}=\ee^{-\dm_{i,s}D_s}T_{i,s}$, where $T_{i,s}$ is
the reduced matrix used in the tests. For one arc, omitting $s$,
we claim
\begin{equation}\label{eq:Tomega}
\begin{aligned}
 \abs{W_\omega}&\le\ee^{C\lambda_l/\lambda_j},\\
 \abs{W_\omega-W_{\omega_i}}&\le C \mathfrak b_i\lambda_j^{-1}
                                   \ee^{C\lambda_l/\lambda_j},\\
 \abs{W_\omega-\tilde W_\omega}
   &\le C\lambda_l\lambda_j^{-1}\ee^{C\lambda_l/\lambda_j}\Delta,\\
 \abs{(W_\omega-W_{\omega_i})-(\tilde W_\omega-\tilde W_{\omega_i})}
   &\le C \mathfrak b_i\lambda_j^{-1}\ee^{C\lambda_l/\lambda_j}\Delta .
\end{aligned}
\end{equation}
We prove the estimates for concatenations as well.
For a step issuing from $s$ the physical time unit is
$\ell_s=1/\lambda_{j(s)}$, so the elapsed time is
$\ell_s D_s\le C\ell_s\le Cr_s$ with $r_s=\vr_{j(s)}$.
At a middle $s_m$ with $m\ge1$ the step arriving there uses
$\ell_{s_m-1}=1/\lambda_{j(m-1)}$ and the step leaving it uses
$\ell_{s_m}=1/\lambda_{j(m)}$. The ratio is at most $a$.
After parametrizing each step on a unit interval the matrix is
\[
 L_\omega(s+z)=\ell_s D_s
 \begin{pmatrix}0&\omega\\
 -\omega c_s(D_sz)&-2\sqrt\beta\,\gamma(\omega)
 \end{pmatrix},\qquad 0\le z<1 .
\]
Let $a_s$ bound the differences of the two scaled durations and
of the two functions $c_s(D_s\,\cdot)$ on the unit interval.
For two trial paths on the same nodes we can take $a_s=C\Delta_s$
by the arc estimates, including the bound on $c_s'$. Here
$\Delta_s$ is \eqref{eq:Deltah} at the source of the step in
its outgoing reading.

Write $\partial$ for subtraction of the value at $\omega_i$,
and $\delta$ for subtraction of the value on the other path.
Entry by entry, using both oscillation bounds on $B_i$, we have
\[
 \begin{aligned}
 \abs{L_\omega}&\le C\lambda_l\ell_s,&
 \abs{\partial L_\omega}&\le C \mathfrak b_i\ell_s,\\
 \abs{\delta L_\omega}&\le C\lambda_l\ell_s a_s,&
 \abs{\delta\partial L_\omega}&\le C \mathfrak b_i\ell_s a_s .
 \end{aligned}
\]
In particular the change of duration in the damping entry costs
$2\sqrt\beta\,\ell_s\abs{\delta D_s}
 \abs{\gamma(\omega)-\gamma(\omega_i)}$ in the last estimate.

For any finite string of steps put $B_\Sigma=\sum_s\ell_s$ and
$A_\Sigma=\sum_s\ell_s a_s$. Let $U_\omega$ be the fundamental matrix
for this concatenation starting at $I$. Each subtransfer is bounded
by $\ee^{C\lambda_l B_\Sigma}$. Variation of constants for
$\partial U_\omega$ and $\delta U_\omega$ gives the bounds
$C \mathfrak b_i B_\Sigma\ee^{C\lambda_l B_\Sigma}$ and
$C\lambda_l A_\Sigma\ee^{C\lambda_l B_\Sigma}$, respectively. Indeed their
forcings are $(\partial L_\omega)U_{\omega_i}$ and
$(\delta L_\omega)\tilde U_\omega$. On subtracting the equations
for $\partial U_\omega$ along the two paths the forcing becomes
\[
 (\delta L_\omega)\partial\tilde U_\omega
 +(\delta\partial L_\omega)\tilde U_{\omega_i}
 +(\partial L_\omega)\delta U_{\omega_i}.
\]
All three differences have zero initial value. The mixed difference
is therefore bounded by
\[
 C\mathfrak b_i(1+\lambda_l B_\Sigma)A_\Sigma\ee^{C\lambda_l B_\Sigma}
 \le C\mathfrak b_i A_\Sigma\ee^{C'\lambda_l B_\Sigma}.
\]
This proves \eqref{eq:Tomega} on one step and the corresponding
bounds for any prefix.

\paragraph{Recovery from a central path.}
We now use $s$ as a node index in $Y_i,Z_i,h_i$ and set
$h_i(0,\cdot)=0$. Given the states through
node $s$, compute the arc at $s$ and its transfers $W_{\omega,s}$
for all $\omega\in B_i$. Write
$\mathsf T_\omega(s+1)=W_{\omega,s}\cdots W_{\omega,0}$ and put
\begin{equation}\label{eq:hist}
 h_i(s+1,\omega)=
 \bigl(\mathsf T_\omega(s+1)-\mathsf T_{\omega_i}(s+1)\bigr)Z_i(0).
\end{equation}
All labels use the same history of coefficients and durations,
regardless of their changes of role. The prescription determines
every deviation at $s+1$ before the low velocity there is known.
Now use the prescribed section coordinates, passive central pairs
and energy at $s+1$ to recover that velocity by the root formula.
At a middle this produces one state for both readings. The
construction applies also to trial paths whose nodes may fail to
match the arc endpoints.
Suppose that the central section coordinates and passive central
pairs match at each step and the energies satisfy
$\cT_{s+1}=\cT_s-\loss(\bZ_s)$. Then
\begin{equation}\label{eq:orbith}
 Z_i(s)=\mathsf T_{\omega_i}(s)Z_i(0),\qquad
 Y_i(s,\omega)=\mathsf T_\omega(s)Z_i(0)
\end{equation}
for every $i$, every $s$ and all $\omega\in B_i$, with identity
products at zero.
Assume \eqref{eq:orbith} at $s$. For every label, active or
passive, the actual endpoint is $\mathsf T_\omega(s+1)Z_i(0)$
on $B_i$. Subtracting its own value at $\omega_i$ gives precisely
\eqref{eq:hist}, also for the low label of the target section.
Thus the two states already agree in all deviations. Both have
zero central low displacement and agree in all other central pairs
by the matching conditions. Integration of $\cT'=-p$ gives the
same energy at the endpoint as at the prescribed node. Hence
$R_x,R_v,\bar h_v$ and the quadratic equation for the low velocity
coincide. Transversality selects the same branch near the reference
crossing, so the low velocities agree as well. This proves
\eqref{eq:orbith} by induction and gives a solution of
\eqref{eq:cluster}.

On any history we have
$B_\Sigma=\sum_s\ell_s\le\sum_s\vr_{j(s)}=O(D_R)=o(1)$
by \eqref{eq:sumrho}. Hence for
bounded initial central pairs, \eqref{eq:hist} gives
\begin{equation}\label{eq:hsmall}
 \norm{h_i(s)}\le C\mathfrak b_i\ee^{C\lambda_l}\le\mathfrak h_l .
\end{equation}
For two histories on the same nodes the mixed bound gives
\begin{equation}\label{eq:hdiff}
 \norm{h_i(s)-\tilde h_i(s)}
 \le\mathfrak h_l\Bigl(\abs{Z_i(0)-\tilde Z_i(0)}
       +\sum_{s'<s}\ell_{s'}\Delta_{s'}\Bigr),
\end{equation}
after increasing the lower bound on $R$. The prefix ending at $s$
uses the errors $\ell_{s'}\Delta_{s'}$ of the steps starting at
$s'<s$, including the last incoming step when $s$ is a middle.
There is no term from a step starting at $s$. The estimates are
uniform in the number of steps, since the factor $\mathfrak b_i$
is retained before summing and
$C\mathfrak b_i\ee^{C\lambda_l}\le\mathfrak h_l$ for large $R$.

\paragraph{Passage through Sections~\ref{sec:arcs}--\ref{sec:inverse}.}
For paths satisfying \eqref{eq:small}, the augmented quantities
still obey \eqref{eq:sigma}. Indeed $\mathfrak h_l\le\ve_l^4$
for large $R$ by $S_l\le\lambda_l$, so
\[
 \sum_i(1+\rho_i)^2\norm{h_i}=o(1),\qquad
 \sum_i\rho_i(\norm{h_i}+\mathfrak b_i)
  \le\frac C{\lambda_j}\sum_l\lambda_l\mathfrak h_l=o(1)\vr_j .
\]
The terms added to $X'$ by the differences between integrated
and central products cost $O(\mathcal H_R/\lambda_j)$ by the
pointwise deviation estimate. The same bound holds in $V'$ since
$\abs{\dm_\omega-\dm_i}\le C\mathfrak b_i/\lambda_j$. In particular
\eqref{eq:qdrift} holds on orbits and \eqref{eq:Tframe} holds on
tame paths for the central pairs and reduced transfers. At a middle
$\cT$ and the full integrated squares in $X,V$ agree in the two
readings. The difference of parameters
therefore comes only from the central squares changing roles.
To apply Lemma~\ref{lem:far}, compare the values of $c$ at a join
using the same active labels on both sides. The central active
squares satisfy the estimate in that proof. The remaining term
$\beta+X$ is the first component of $\fq$ at a node. It varies by
$O(\vr_j)$ along the incoming arc by the estimate on $X'$ above.
Thus the sum of the absolute jumps of $c$ is $O(\kappa(R))$ by
\eqref{eq:tame}. For the derivative term, the uniform bound on
$\abs{c'}$ in each arc's own time unit gives the same sum of
reciprocal frequencies as in Lemma~\ref{lem:far}.
The invariant forms of Lemma~\ref{lem:old} and the inverse of
Section~\ref{sec:inverse} concern unchanged ideal systems.
All tests and prepared lines use the reduced central transfers.
The solutions $\zeta_i$ use the physical factors in \eqref{eq:zetad},
including their reciprocals going backwards. The comparison of
these factors uses only the duration bound with \eqref{eq:Deltah}.

\paragraph{The model for the added edge.}
Impose the stage conditions of Section~\ref{sec:induct} on the
central pairs, using the full $\cT$ and the modified $\fq$.
In Lemma~\ref{lem:linearize} take equal passive central pairs,
energy and initial deviations in both states. Keep the coordinate
bounds in that lemma and impose
\[
 \vr_j+\abs{\cT-E}+N_2(\bZ)+
          \sum_{i=(l,d)}\lambda_l^2\norm{h_i}\le\kappa' .
\]
Here $N_2(\bZ)\le R^{-2}r_0^2$ by the augmented neighbourhood
condition and the last sum is at most $\mathcal H_R=o(1)$.
The arc estimates then give the same linearization. Summing
the losses from $\cT_0=E$ gives $0\le E-\cT_s\le C D_R$ on a
stage orbit. Together with the parameter drift estimate this
gives the same a priori improvement as in Lemma~\ref{lem:apriori}.
For later use we record Lemma~\ref{lem:weights}(iii) in the form
\begin{equation}\label{eq:wmono}
 \ww^M_{s'}\le a^2\ww^M_s,\qquad
 \sum_{r<s}\ell_r\ww^M_r\le C D_R\ww^M_s
 \qquad(s'\le s\le s_{M+1}),
\end{equation}
since $\ell_r\le\vr_{j(r)}$.

In Step~1 of Proposition~\ref{prop:extend} put $j=j(M)$ and retain
all frequencies of the old labels
$i\in\mathcal O=\{(l,d):l\le j-K-3\}$.
Initialize $\hat Y_i(s_M,\omega)$ for $i\in\mathcal O$ and
$\hat\cT_{s_M}$ by their values on the old orbit. If $M=0$,
$\mathcal O$ is empty and the initial energy is $E$. For each node
$s=(M,k)$ of the added edge put
\[
 X=\sum_{i\in\mathcal O}\int(\hat Y_i^x)^2\dd\nu_i,\quad
 V=\sum_{i\in\mathcal O}\int(\hat Y_i^v)^2\dd\nu_i,\quad
 \hat\fq_s=(\beta+X,\hat\cT_s-V-M_\beta(X)).
\]
For $s<s_{M+1}$ put $m_*=M$ if $k<0$ and $m_*=M+1$ otherwise.
Use the ideal periodic orbit at $P_{m_*}(\hat\fq_s)$ for one period
$T_*$ in the time unit of edge $M$, even if $M+1$ changes
generation. Along its coefficient let
$Y^\circ_{i,s}(\tau,\omega)$ evolve from $\hat Y_i(s,\omega)$ by the
full damped passive equation at $\rho_\omega,\dm_\omega$.
Take the end values as $\hat Y_i(s+1,\omega)$ and put
\begin{align*}
 \hat\cT_{s+1}&=\hat\cT_s-\hat L^\circ_s,\\
 \hat L^\circ_s&=4\int_0^{T_*}
   \left(\sum_{i\in\mathcal I_{m_*}^\circ}\dm_i(v_i^*)^2+
   \sum_{i\in\mathcal O}\int\dm_\omega
           (Y^{\circ,v}_{i,s}(\tau,\omega))^2\dd\nu_i\right)\dd\tau ,
\end{align*}
where $\mathcal I_{m_*}^\circ$ denotes both labels of the full periodic
solution. In particular the first sum includes the low velocity, recovered
at the section from the signed energy root and then evolved over the period.
The vanishing of the low displacement at the section does not remove its
dissipation. Thus the old
clusters enter the model loss with their actual damping. The
auxiliary evolution uses the target period already at the flight
$k=0$, whereas the tests use the ideal flight itself. Define
$\hat Z_i,\hat h_i$ for $i\in\mathcal O$ by central evaluation
and subtraction. For $i\notin\mathcal O$ take zero deviations in the new
model. Use zero central pairs for the remaining passive labels and
$\hat y_s=P_{M,k}(\hat\fq_s)$ for the active coordinates.
The active deviations are zero, so the ideal energy at $\hat\fq_s$
gives exactly the signed root for $\hat\cT_s$.
For $M\ge1$ the incoming model at $s_M$ is still the old orbit.

Prepare one list of $n_M^-+W$ updates with the source period,
writing $\fq^\natural(r)$ for the parameter after $r$ updates.
For the candidate $n=n_M^+$ retain just its first $n$ steps.
With $r=s-s_M$ and $k=r-n$, the actual split in the auxiliary
evolution is
\[
 \begin{array}{ll}
  0\le r<n & \text{source period at mark } M,\\
  n\le r<n+1+n_{M+1}^- & \text{target period at mark } M+1 .
 \end{array}
\]
Thus $\hat\fq_{(M,-n+r)}=\fq^\natural(r)$ for $0\le r\le n$.
The update starting at $r=n$ and the next $n_{M+1}^-$ updates
use the target period. Only the retained list and this finite
continuation enter the model for that candidate.

For $i\in\mathcal O$ the
initial sup norm on the new edge is $O(\ve_l^{7/2}+\mathfrak h_l)$
by \eqref{eq:oldsize} and \eqref{eq:hsmall}. The bound
$\rho_\omega\le\rho_*$ holds throughout $B_i$ by \textup{(K2)},
since $j\ge l+K+3$ and $1+\mathfrak b_i/\omega_i\le a^2$ for large $R$.
As long as the sup norms remain at most $\ve_l^2$ and the
parameters stay in $\mathcal Q$, one step changes the model
energy by $O(\vr_j)$ and $X,V$ by at most
$C\lambda_j^{-1}\sum_l\lambda_l\ve_l^4$. Indeed each old
transfer differs from $I$ by $O(\rho_\omega)$. The total
variation of the model parameters is $O(H_{j+1}\vr_j)=o(1)$.
At each old frequency the full transfer differs from
$\ee^{-\dm_\omega T_*}U_{m_*}(\rho_\omega;\hat\fq_s)$ by
$O(\dm_\omega)$, by variation of constants in the reduced equation.
The sum of these errors is $O(H_{j+1}\vr_j)=o(1)$ for each old
label, uniformly on its cluster. The invariant forms of
Lemma~\ref{lem:old} thus give a uniform product bound, with
only one change of mark. This improves the sup norm bound to
$\ve_l^3$ and rules out a first exit, since the initial parameter
is $o(1)$ from $\fq^0$ by smallness of the old labels and the
total loss bound on the old orbit.

For $M\ge1$ the two models at $s_M$ have the same energy
and the same full pairs on $\mathcal O$. The outgoing model
omits the other incoming passive squares and the signed corrections
to the incoming active squares. The former are bounded by
$C(\ve_l^2+\mathfrak h_l^2)$ per label and the latter by
$C\mathfrak h_l$, since the central active pairs are bounded.
The parameter jump therefore costs at most
\[
 C\sum_{i=(l,d)\notin\mathcal O}(\ve_l^2+\mathfrak h_l)
 \le C\delta_M\sum_l\ve_l^{7/4}=o(1)\delta_M,
\]
using $\mathfrak h_l\le\ve_l^4$ and $\ve_l^{1/4}\le\delta_M$ on
this set by Lemma~\ref{lem:weights}(iv). This proves
\eqref{eq:modelsize}. The list $\fq^\natural(r)$ is independent
of $n_M^+$, so the phase argument of Step~2 applies.

\paragraph{The box and the history error.}
In Step~3 fix the support $\mathcal L_{M+1}$ and impose
\eqref{eq:box1}, \eqref{eq:box2} on the central coordinates and
\eqref{eq:box3} on the energies. At each node use one energy and all
the central pairs except the low pair. The energy and the pairs
identified by label have a single value at a middle. This gives the
same finite-dimensional compact convex box. For nonemptiness take
the independent coordinates of the old orbit through $s_M$ and
those of the model thereafter, or just the model if $M=0$.
At $s_M$ for $M\ge1$ use \eqref{eq:modeljump} in the
outgoing reading with the parameter jump just proved. The
newly introduced pair, if present, vanishes on the old orbit,
and the removal bound \eqref{eq:zends} applies to any newly
passive pair. The pairs in $\mathcal O$ and the energy agree
exactly. Thus the same choice $\hat C\ge C_*+1$ suffices.
Recompute the deviations and low velocities from these coordinates
as for every point of the box. This recovers the old orbit through
$s_M$ when $M\ge1$, since the reconstruction up to a node uses only
the prescribed coordinates up to that node. The new model itself
need not be a history.

This reconstruction is well defined by induction. Initially the
deviations vanish. At each successive node \eqref{eq:hsmall} for
the prefix already constructed, the box bounds and
$\abs{\hat\cT_s-E}=O(D_R)$ give the augmented \eqref{eq:near}
and a uniformly positive radicand. In fact
\[
 N_4(\bZ_s)+\sum_i\lambda_l^2\norm{h_i(s)}
 \le 2\sum_l\lambda_l^4\ve_l^2+\mathcal H_R=o(1).
\]
The root, the next transverse arc and
the transfers are continuous functions of the inputs, using sup
norms on the finitely many clusters. Thus the deviations given
by \eqref{eq:hist} are continuous functions of the independent
coordinates. They impose no further constraints on the box.

For $i\in\mathcal O$ let $\hat{\mathsf T}_\omega(s)$ be the product
of full transfers up to $s$, first on the old orbit through
$s_M$, then on the auxiliary periodic steps. By \eqref{eq:orbith}
on the old orbit, for all $s\ge s_M$ the model deviations satisfy
\[
 \hat h_i(s,\omega)=
   \bigl(\hat{\mathsf T}_\omega(s)-\hat{\mathsf T}_{\omega_i}(s)\bigr)
       \hat Z_i(0)\qquad(i\in\mathcal O).
\]
Thus \eqref{eq:hsmall} applies also to these deviations. This
identity only uses the auxiliary evolution on $\mathcal O$.

At $s_M$ for $M\ge1$ the trial state uses one history, while the
comparison model depends on the reading. On edge $M-1$ it uses the
old orbit for every label, extended by zero on newly added labels.
On edge $M$ it retains the old deviations on $\mathcal O$ alone.
At earlier middles both model readings use the old orbit.
We now prove, in each reading, that
\begin{equation}\label{eq:hbox}
 \sum_{i=(l,d)}\lambda_l\norm{h_i(s)-\hat h_i(s)}\le o(1)\ww_s^M
 \qquad(0\le s\le s_{M+1}).
\end{equation}
Write $\ww_s=\ww_s^M$. As $\lambda_l\ge1$, the left side
controls the unweighted sum in \eqref{eq:Deltah}.
Assume the weaker bound $\ww_r$ at all earlier nodes $r<s$,
in both readings where applicable. Then \eqref{eq:Deltah} and
the box inequalities give $\Delta_r\le C'\ww_r$ there, with
$C'$ fixed after $C_4,\hat C$. At a middle the larger of the
two applicable distances is also an upper bound.
For $M\ge1$ the initial differences of all central pairs are
bounded by $C'\ww_0$ by the root formula at zero.
For $s<s_M$, and for $s=s_M$ on edge $M-1$ when $M\ge1$,
use \eqref{eq:hdiff},
\eqref{eq:wmono} and Lemma~\ref{lem:weights}(iii) to get the bound
\[
 C'\sum_i\lambda_l\mathfrak h_l
    \Bigl(\ww_0+\sum_{r<s}\ell_r\ww_r\Bigr)
 \le o(1)\ww_s .
\]
In the new reading at $s_M$ and subsequently, the model
deviations for $i\notin\mathcal O$ vanish. The corresponding
weighted norms on the trial path sum to at most
$\sum_{i\notin\mathcal O}\lambda_l\mathfrak h_l=o(1)\delta_M$
by Lemma~\ref{lem:weights}(iv). For $i\in\mathcal O$ the two model
deviations at $s_M$ agree. This takes care of both readings
there and of all labels if $M=0$.

It remains to consider $s>s_M$ and $i\in\mathcal O$. For
$s_M\le r<s$ compare the actual step issuing from $r$ with the
model period for that step. Use $d_r$ on edge $M$, including its
outgoing value at $s_M$. We can take $a_r$ to be the bound in
Step~5,
\[
 \mathcal E_r=C\ee^{-\mu d_r}+C'\ww_r ,
\]
with $C$ independent of $C_4,\hat C$. On a return compare the
coefficient, duration and active central pairs first with the
reference arc at $\hat\fq_r$. The arc estimates, $\vr_j\le\ww_r$,
the box and the induction hypothesis give errors $O(C'\ww_r)$.
Comparison with the corresponding periodic orbit then costs
$O(\ee^{-\mu d_r})$ by \eqref{eq:refdecay} and smooth dependence of
the return. Extend the periodic orbit by zero in the missing active
label on a switch. The uniform time derivative bounds give the
same errors after changing the intervals to unit length. On the
flight $d_r=0$ and boundedness suffices.
Geometric summation and Lemma~\ref{lem:weights}(ii) give
\[
 \sum_{s_M\le r<s_{M+1}}\mathcal E_r\le C+C'B_M,\qquad
 \sum_{s_M\le r<s}\ell_r\mathcal E_r\le C/\lambda_j
\]
for sufficiently large $R$ since $B_M=o(1)$ uniformly in $M$.
The mixed estimate for the two concatenations therefore gives
\[
 \norm{h_i(s)-\hat h_i(s)}
 \le C'\mathfrak h_l\Bigl(\ww_0+
      \sum_{r<s_M}\ell_r\ww_r+\lambda_j^{-1}\Bigr)
 \le C''\mathfrak h_l\ww_s ,
\]
by \eqref{eq:wmono} and $\lambda_j^{-1}\le\vr_j\le a\ww_s$
on the added edge. The factor $a$ allows for the terminal middle
$s_{M+1}$, where $j(s_{M+1})$ may be $j+1$.
Multiplication by $\lambda_l$ and summation
close the induction with the stronger bound \eqref{eq:hbox}.

In \eqref{eq:Deltah} the passive central differences now cost
$C\sum_l\lambda_l\ve_l^{3/2}\ww_s=o(1)\ww_s$. The sharper
parameter comparison retains the coefficient one of the energy
difference, and the active central changes in the corrections
carry $\mathfrak h_l$. We obtain
\[
 \Delta(\bZ_s,\hat\bZ_s)\le(2\hat C+C_4+1)\ww_s,\qquad
 \abs{\fq_s-\hat\fq_s}\le(C_4+o(1))\ww_s .
\]
This gives \eqref{eq:close} and hence \eqref{eq:That} for the
reduced central transfers in the ranges used there. Thus every
path passes the tests with the loss of margin allowed in Step~3.

\paragraph{Loss and the fixed point.}
Use the map of Step~4 with the full cluster losses in
\eqref{eq:Tsharp}. For $M\ge1$ the old model up to $s_M$ is an
orbit. By the comparison of losses in part (e) and
Lemma~\ref{lem:weights}(iii), for $s\le s_M$ we have
\[
 \abs{\cT_s^\sharp-\hat\cT_s}
 \le C'\sum_{r<s}\vr_{j(r)}\ww_r=o(1)\ww_s .
\]
For $M=0$ this is just equality of the initial energies.
For each new step $s=(M,k)$ compare the loss with $\hat L^\circ_s$.
On the common time interval the active central velocities differ
from the periodic ones by at most $\mathcal E_s$ as above, and the
difference of durations is at most $\mathcal E_s$. Hence the active
central loss differs by at most $C\vr_j \mathcal E_s$, including the extra
part of the longer interval. On each active cluster the change
in passing from the central rate to the integral is at most
\[
 C\dm_i(\mathfrak h_l+\mathfrak b_i/\lambda_j)+C \mathfrak b_i/\lambda_j
 \le C\lambda_j^{-1}\lambda_l(\mathfrak h_l+\mathfrak b_i).
\]
Here the last summand on the left uses the oscillation of the
damping itself.

For each $i\in\mathcal O$ compare the two full damped evolutions
at the same $\omega$. Their initial difference is at most
$\ve_l^{1/2}\ww_s+\norm{h_i(s)-\hat h_i(s)}$, and each velocity
is $O(\ve_l)$. On the common interval variation of constants adds
at most $C\rho_i\ve_l \mathcal E_s$ to a constant times this initial bound.
Since $\dm_\omega\le C\vr_j$ here, the total difference for the
old labels, including the extra time interval, is bounded by
\[
 C\vr_j\sum_{i\in\mathcal O}\left(
 \ve_l^{3/2}\ww_s+\ve_l\norm{h_i(s)-\hat h_i(s)}
 +(1+\rho_i)\ve_l^2 \mathcal E_s\right).
\]
All remaining passive labels have $l\ge j-K-2$ and contribute at
most $C\lambda_l\ve_l^2/\lambda_j$ each by the forward transfer
bound. The active labels are also in this high range. Thus by
\eqref{eq:hbox},
\[
 \abs{\loss(\bZ_s)-\hat L^\circ_s}\le
 C\vr_j\ee^{-\mu d_s}+C'\vr_j\ww_s+
 \frac C{\lambda_j}\sum_{i=(l,d),\,l\ge j-K-2}
          \lambda_l(\ve_l^2+\mathfrak h_l+\mathfrak b_i).
\]
The first term sums to at most $C\vr_j$ over the edge and
the second to at most $C'\vr_j B_M=o(1)\vr_j$ by
Lemma~\ref{lem:weights}(ii). In the last sum use
$H_{j+1}\le\lambda_{j+1}\le C_K\lambda_l$ for the indicated
labels. Multiplying by the number of steps thus costs at most
$C_K\lambda_j^{-1}\sum_i\lambda_l^2(\ve_l^2+\mathfrak h_l+\mathfrak b_i)
=o(1)\vr_j$. For every node on the added edge this gives
\[
 \abs{\cT_s^\sharp-\hat\cT_s}\le o(1)\ww_{s_M}+C_5\vr_j
 \le (a+1)(C_5+1)\ww_s ,
\]
since $\ww_{s_M}\le2\vr_j$ and $\vr_j\le a\ww_s$ there.
The constant $C_5$ is independent of $C_4,\hat C$. Thus we
fix $C_5$, then $C_4$, then $\hat C$ as in Step~5, and choose
the lower bound on $R$ last for the fixed family of waits.

On the old steps give the intermediate state $\bZ'_s$ the
coordinate $y_s$ of the trial path and the deviations, energy
and passive central pairs of $\hat\bZ_s$.
Then $\Delta(\bZ_s,\bZ'_s)\le(C_4+o(1))\ww_s$ by
\eqref{eq:box2}, \eqref{eq:box3} and \eqref{eq:hbox}.
The comparison with $\hat\bZ_s$ varies $y$ at fixed deviations
and energy as required by the linearization. On returns the full
central external transfer acts on the central external input,
retaining the extra decay in the residual estimates. On new steps
the four terms of the active residual in Step~5 have the same
weighted bounds by the arc, parameter and model estimates.
The comparison of the prepared lines at the external boundaries
uses only the reduced central transfers.
For the last passive comparison on the added edge the two physical
central transfers differ by $O(\rho_i \mathcal E_s)$ for $i\in\mathcal O$,
by the common damping and the duration estimate. Products of the
input transfers forward in time satisfy the bound of
Corollary~\ref{cor:cost} since each physical factor
$\ee^{-\dm_{i,s}D_s}$ is at most one. This proves invariance of
the box with the same order of constants as in Step~5.

The map is continuous since the reconstruction and losses are
continuous, the normalized lines depend continuously on the
transfers and the finite linear problem has a unique solution.
Brouwer's theorem applies to the finite-dimensional box. At a
fixed point Step~6 gives matching central coordinates, passive
central pairs and energies, so \eqref{eq:orbith} follows by the
low-root argument. This proves the cluster version of
Proposition~\ref{prop:extend} and hence of Corollary~\ref{cor:stages}.

\subsection{The limit in the power domains}
As in Section~\ref{sec:limit}, take a diagonal subsequence of
the finite-stage crossing times. The step duration in physical time
is $D_s/\lambda_{j(s)}$, so
\[
 t(s+1)-t(s)\ge C^{-1}\ell_s>0,\qquad
 0<T_w=\lim_s t(s)\le C\sum_j H_{j+1}/\lambda_j<\infty
\]
by \eqref{eq:time}.
The initial central coordinates converge by
Proposition~\ref{prop:extend} and Lemma~\ref{lem:weights}(ii),
including the low velocity by its root formula and dominated
convergence of the passive sums. The proof of \eqref{eq:initial}
uses just the central transfers, the prepared lines and the
switch endpoint bounds. It therefore gives the same estimate
for these limiting initial pairs.

For $[0,t_*]\subset[0,T_w)$ choose a node $s$ with $t(s)>t_*$.
Eventually $t^{(M)}(s)>t_*$. The arc estimates up to this fixed
node bound $c^{(M)}$ and its physical time derivative independently
of $M$. Along a further diagonal subsequence $c^{(M)}$ converges
locally uniformly to $c$ on $[0,T_w)$. For each fixed $i$, the
linear integral equation then gives uniform convergence of
$Y_i^{(M)}$ on $[0,t_*]\times B_i$ to a pair $Y_i$. All but
finitely many labels are passive throughout this time interval.
For them the node bounds and the uniform subtransfer estimate give
$\abs{Y_i^{(M)}(t,\omega)}\le C(\ve_l+\mathfrak h_l)$ on every
arc up to the chosen node. These majorants remain summable after
multiplication by any fixed power of $\lambda_l$. Thus the
coefficient and energy identities pass to the limit, including
the integrated loss since $\gamma(\omega)\le\Up_l\le\lambda_l$ on
$B_i$. We obtain \eqref{eq:cluster} for the limiting pairs.
Every partial loss is nonnegative and at most the full arc loss,
which is $O(\vr_j)$ on generation $j$. Summing before passage to
the limit gives, as in \eqref{eq:retained},
\[
 E-C D_R\le\cT(t)=E-4\sqrt\beta\int_0^t
  \sum_i\int\gamma(\omega)v_i(r,\omega)^2\dd\nu_i(\omega)\dd r
 \le E \qquad(0\le t<T_w).
\]

Set $f_i(t,\omega)=x_i(t,\omega)/\omega$ on $B_i$. The series
\[
 w(t)=\sum_i f_i(t,A^{1/2})g_i,\qquad
 w'(t)=\sum_i v_i(t,A^{1/2})g_i
\]
converge locally uniformly in every $D(A^q)$ with its graph norm.
The same is true of the differentiated series by
\eqref{eq:cluster} and $\omega+\gamma(\omega)\le C\lambda_l$
on each $B_i$. In particular the projection onto the complement
of $\bigcup_i B_i$ annihilates $w(t),A^{1/2}w(t)$ and $w'(t)$ at
every time. Orthogonality gives
$c=\beta+\norm{A^{1/2}w}^2$ and the equations give
$w''=-2\sqrt\beta\,\gamma(A^{1/2})w'-cAw$.
Repeated differentiation of these two identities, using arbitrarily
high power domains at each preceding order, yields
$w\in C^\infty([0,T_w);D(A^q))$ for every $q\ge0$.

Each time in the interior of a limiting edge eventually belongs to
that same edge in the finite systems. Hence the passive bound holds
for all its passive labels, and extends to both endpoints by continuity.
Put $P(t)=\sum_i\int\abs{Y_i(t,\omega)}^2\dd\nu_i$.
For sufficiently large $R$ we have
$E/2\le\cT(t)\le\max(1,\beta)P(t)+P(t)^2/2$.
Thus $P(t)$ is bounded below
by a fixed positive constant. The passive contribution is $o(1)$
uniformly in the edge. Consequently for all sufficiently large $R$,
\[
 \sum_{i\in\act(m)}\int\abs{Y_i(t,\omega)}^2\dd\nu_i\ge c_0>0
 \qquad(t(s_m)\le t\le t(s_{m+1})).
\]
These intervals cover $[0,T_w)$ and their indices tend to infinity
as $t\uparrow T_w$. Every frequency in an active cluster is at least
$c_1\lambda_{j(m)}$. Thus for every $\sigma>0$,
\[
 \begin{aligned}
 \norm{A^{1/2+\sigma}w(t)}^2+\norm{A^\sigma w'(t)}^2
 &=\sum_i\int\omega^{4\sigma}\abs{Y_i(t,\omega)}^2\dd\nu_i\\
 &\ge c_0(c_1\lambda_{j(m)})^{4\sigma}\longrightarrow\infty .
 \end{aligned}
\]
For each $N$ the projection $Q_N=\mathsf E((N,\infty))$ satisfies
$\norm{Q_N A^{1/2}w(t)}^2+\norm{Q_N w'(t)}^2\ge c_0$ for all
$t$ sufficiently close to $T_w$. A strong energy limit would satisfy
this bound for every $N$, contrary to $Q_N\to0$ strongly by
continuity from above of each finite vector spectral measure.

Finally set $u(t)=\beta^{-1/2}w(\beta^{-1/2}t)$ and
$T=\sqrt\beta\,T_w$. This gives \eqref{eq:abstract} and preserves
both limiting assertions. The doubled energy of $u$ is
$\beta^{-2}\cT(t/\sqrt\beta)$, so its decrease is at most
$C\beta^{-2}D_R$ up to the endpoint. By \eqref{eq:cons} this
is less than $\eta$ for large $R$. The earlier change from $A$
to $B$ preserves the doubled energy, since it preserves both the
velocity and the strain at corresponding times.

To check the spectral solution convention
in Section~\ref{sec:global}, choose representatives $\hat g_i$
supported on $\{\lambda\in B_i\}$. On this set the representatives of
$w,w'$ are $f_i(t,\lambda)\hat g_i$ and $v_i(t,\lambda)\hat g_i$.
Set both to zero off the union. Disjointness and the pointwise
equations \eqref{eq:cluster} give \eqref{d-eq:modal} after rescaling,
outside a single null set for all times.

The data belong to $\mathsf E([1,\infty))H$.
Their combined spectral measure vanishes off the union of the
clusters and on $B_i$ equals
\[
 \bigl(\beta^{-1}\omega^{-2}x_i(0)^2+
             \beta^{-2}v_i(0)^2\bigr)\dd\nu_i(\omega).
\]
Return to the waits of Lemma~\ref{lem:adm} for the functions in
Theorem~\ref{thm:ops}. For $l\ge1$ and every $\omega\in B_i$,
\[
 1\le\omega\le\bar\omega_i+1\le C_a\lambda_l
   \le\lambda_{l-1+j_1},\qquad
 \varphi(\omega)\le\sqrt{I_\gamma(\lambda_l)}H_{l-1}.
\]
The estimate holds on the entire cluster even at jumps of the
weight. For $\gamma=0$ we have $\mathcal I=J(\varphi)$, and
we can also use the family of Lemma~\ref{lem:waits} throughout,
with $I$ in place of $I_\gamma$ in this estimate.
For any $\Theta,q>0$, \eqref{eq:absorb} gives
$\Theta\varphi(\omega)+q\log\omega\le\mu H_{l-1}$ on all
sufficiently late clusters. The central estimate
\eqref{eq:initial} gives the summable majorant
$C\ee^{-\mu H_{l-1}}$ for their contributions to \eqref{eq:dataops},
since $H_{l-1}\ge(\log\lambda_{l-1})^2$.
The remaining finitely many clusters, including the exception $F_1$,
have bounded weights by monotonicity. The same pair and time work
for every choice of exponents.
This proves Theorem~\ref{thm:ops}. \qed

\section{Power damping, logarithmic thresholds and constant friction}\label{sec:powers}

\subsection{The threshold for smooth data}

\begin{proof}[Proof of Corollary~\ref{cor:thr}]
For $\varphi=0$ the inequalities
\[
 \gamma^2\le (1+\gamma)\gamma\le 1+2\gamma^2
\]
reduce divergence of $\mathcal I$ to divergence of
$\int_1^\infty\gamma(\lambda)^2\lambda^{-2}\dd\lambda$.
For $\gamma(\lambda)=\delta\lambda^{2\sigma}$, $\delta>0$, the latter
integrand is $\delta^2\lambda^{4\sigma-2}$. It is harmonic at
$\sigma=1/4$. At $\sigma=0$ we take $\gamma(0)=\delta$ as well.

For $0\le\sigma<1/4$ the integral is finite and the ratio hypothesis in
Theorem~\ref{thm:dich} holds with $\theta=1/2$. Indeed,
$(1+\gamma(\lambda))\lambda^{-1/2}$ is nonincreasing on $[1,\infty)$.
Part~(b) with $\varphi=0$ gives a string solution satisfying
\eqref{eq:blow}. For each $b>0$ use the power $4b$ in \eqref{eq:data}
to see that both data belong to $D(A^b)$.
On each compact interval before its terminal time the constructed
solution belongs to the uniqueness class of Lemma~\ref{lem:local}.
Thus a global solution in that class with the same data would contradict
\eqref{eq:blow} at $q=1/4$ by continuity in $\mathcal D$.

For $1/4\le\sigma\le1/2$ we use Theorem~\ref{thm:global}.
The actual damping satisfies $0\le\gamma(\lambda)\le\delta(1+\lambda)$
for every $\lambda\ge0$. On $[1,\infty)$ take $\varphi=0$ and
$\gamma_*(\lambda)=\delta\sqrt\lambda\le\gamma(\lambda)$.
The function $\lambda/(1+\delta\sqrt\lambda)$ is increasing, so it
equals the running maximum $n(\lambda)$. For $L>1$ we obtain
\begin{equation}\label{eq:power-osgood}
 \int_1^L\frac{\dd W(\lambda)}{n(\lambda)}
 =\frac\delta2\int_1^L \frac{1+\delta\sqrt\lambda}{\lambda^{3/2}}\dd\lambda
 \ge \frac{\delta^2}{2}\log L.
\end{equation}
The data condition with $\varphi=0$ follows from membership in
$\mathcal D$. This gives global existence and uniqueness for all the
operators and laws in the statement, including at $\sigma=1/2$.
At that endpoint $\lambda^\theta/(1+\delta\lambda)$ tends to zero
for every $\theta<1$, so the ratio hypothesis of
Theorem~\ref{thm:dich} fails.

For the classical string, smooth spectral data keep all their power
bounds on compact time intervals. Indeed, on such an interval the
coefficient $c$ is Lipschitz and bounded below by $\mu_0$, and the
modal energy $e=|v|^2+c|x|^2$ satisfies
$e(t)\le e(0)\exp(\mu_0^{-1}\int_0^t|c'(s)|\dd s)$.
Multiplying by arbitrary frequency powers and using dominated
convergence gives graph continuity of both components in every power
domain. The equation with $m(s)=1+s$ then gives all time derivatives
in these domains by induction. The sine expansions and their
derivatives converge uniformly on compact time intervals up to the
spatial boundary by Cauchy--Schwarz.
\end{proof}

\paragraph{A logarithmic change in the damping.}
Let $p\in\RR$, put $R_p=\exp(4|p|)$, and take
$\gamma(\lambda)=\sqrt{\lambda}(1+\log\lambda)^{-p}$ on
$[R_p,\infty)$, extended constantly to the left. The logarithmic
derivatives of $\gamma$ and $\lambda^{3/4}/\gamma$ with respect to
$\log\lambda$ on the tail are
\[
 \frac12-\frac p{1+\log\lambda},\qquad
 \frac14+\frac p{1+\log\lambda}.
\]
Both are nonnegative. The same monotonicities hold below the cutoff.
It follows that $(1+\gamma)\lambda^{-3/4}$ is nonincreasing on
$[1,\infty)$. With $\varphi=0$ the test on the tail is
$\int_{1+\log R_p}^\infty y^{-2p}\dd y$ after $y=1+\log\lambda$.
Hence all smooth spectral data for the string give global solutions
exactly when $p\le1/2$, including equality.

\subsection{One pair of data above the critical Gevrey order}

\begin{proof}[Proof of Corollary~\ref{cor:gevrey}]
Let $0\le\sigma<1/4$ and write $d=1-2\sigma=1/s_c$.
The part of $\mathcal I$ independent of $\varphi$ is finite. On
$[1,\infty)$ we have
\[
 \delta\lambda^{2\sigma}\le 1+\gamma(\lambda)
     \le (1+\delta)\lambda^{2\sigma}.
\]
Therefore $\mathcal I$ diverges precisely when
$\int_1^\infty\varphi(\lambda)\lambda^{2\sigma-2}\dd\lambda$
diverges. For $\varphi(\lambda)=\lambda^d$ the integrand is
$1/\lambda$. For a pair of data in $G^{s_c}$, let $r>0$ be the smaller
of two admissible radii. Since
$\lambda^3\le C_r\exp(r\lambda^d)$ on $[1,\infty)$, their squared
exponential norms with weights $\exp(2r\lambda^d)$ control
\eqref{d-eq:classa} with radius $r$. They also control the graph norms
on $\lambda<1$, including the displacement at frequency zero.
Theorem~\ref{thm:dich}(a) applies.

To obtain all the larger orders at once, choose
\[
 \varphi(\lambda)=\frac{\lambda^d}{(4+\log\lambda)^2}.
\]
It is nondecreasing, since $d(4+\log\lambda)-2\ge0$ for $\lambda\ge1$.
Its contribution to the reduced test is
$\int_1^\infty\dd\lambda/(\lambda(4+\log\lambda)^2)=1/4$.
Take the data and solution of Theorem~\ref{thm:dich}(b) for this one
weight. For every $s>s_c$ and $r>0$ we have
$(4+\log\lambda)^2=o(\lambda^{d-1/s})$, hence
$2r\lambda^{1/s}\le\varphi(\lambda)$ eventually.
The estimate \eqref{eq:data} with $\Theta=q=1$ controls both squared
exponential norms above that cutoff. Only the cutoff depends on $s,r$.
\end{proof}

More generally, for $p\in\RR$ choose $b=\max(4,2p)$ and replace the
denominator by $(b+\log\lambda)^p$. Monotonicity follows from
$d(b+\log\lambda)-p\ge0$. The reduced integral is
$\int_b^\infty y^{-p}\dd y$, so the global side includes $p=1$
and the finite side consists of $p>1$. This test uses $\sigma<1/4$.
At $\sigma=1/4$ the damping term alone already gives divergence.

\subsection{The strong solution obstruction for constant friction}

\begin{proof}[Proof of Corollary~\ref{cor:open}]
Fix $\varepsilon>0$ and set $h=\sqrt{\varepsilon}$.
Apply the construction just given with $\sigma=0$ and
$\delta=1/(2h)$. The resulting solution $U$ with lifetime $T$ solves
\[
 U''+h^{-1}U'+(1+\norm{A^{1/2}U}^2)AU=0.
\]
Set $u(t)=U(t/h)$ on $[0,hT)$. Then $U(t)=u(ht)$ and
\[
 \varepsilon u''+u'+(1+\norm{A^{1/2}u}^2)Au=0,\qquad
 (u(0),u'(0))=(U(0),h^{-1}U'(0)).
\]
The constant factor on the velocity preserves all the exponential
domains just obtained, which imply membership in every power domain.
For each $q>0$, the quantity in \eqref{eq:blow} for $u$ at $t$ is
at least $\min(1,h^{-2})$ times that for $U$ at $t/h$, so the full
left limit is infinite at $hT$. A strong energy limit for $u$ would
yield one for $U$ by the inverse scaling, contrary to the spectral
tail estimate \eqref{eq:tailfloor}.

If a global solution $z$ in \eqref{d-eq:friction} existed with these
data, $Z(t)=z(ht)$ would have the same initial pair as $U$. Projection
onto each sine mode gives the normalized modal equations for $Z$.
The graph embeddings give $(Z,Z')\in C([0,\infty);\mathcal D)$.
Lemma~\ref{lem:local} identifies $Z$ with $U$ on every $[0,T']$
with $0<T'<T$. One can see uniqueness directly at this regularity.
Write $w=Z-U$, $c_f=1+\norm{A^{1/2}f}^2$ and
$Y=\norm{w'}^2+c_Z\norm{A^{1/2}w}^2$. Then
\[
 Y'=-2h^{-1}\norm{w'}^2+c_Z'\norm{A^{1/2}w}^2
        -2(c_Z-c_U)\langle AU,w'\rangle\le C_{T'}Y ,
\]
since $c_Z'$ and $AU$ are bounded on $[0,T']$ and
$|c_Z-c_U|\le C_{T'}\norm{A^{1/2}w}$. Hence $Y(0)=0$ forces $w=0$.
Continuity of $(Z,Z')$ at $T$ contradicts \eqref{eq:blow} for $q=1/4$.
\end{proof}

In the setting of \cite[Section~7, Open problem~1]{GGs}, this argument
uses the strong solution class of formula~(4.3) there. The data are
chosen after $\varepsilon$ is fixed. For a fixed smooth pair,
\cite[Theorem~5.1]{GGs} already gives global solvability in that class
for all sufficiently small positive $\varepsilon$. The argument above
leaves the question of weaker continuations open.


\begin{thebibliography}{99}
\small\raggedright
\setlength{\itemsep}{3.5pt plus 0.5pt minus 0.5pt}
\setlength{\parsep}{0pt}
\setlength{\parskip}{0pt}

\bibitem{BGGH}
P.~Baldi, F.~Giuliani, M.~Guardia and E.~Haus,
\emph{Effective chaos for the Kirchhoff equation on tori},
\href{https://doi.org/10.4171/AIHPC/110}{Ann. Inst. H. Poincar\'e Anal.
Non Lin\'eaire \textbf{42} (2025), 281--330}.
\href{https://arxiv.org/abs/2303.00688v1}{arXiv:2303.00688v1}.

\bibitem{BHT}
A.~H.~Barnett, A.~Hassell and M.~Tacy,
\emph{Comparable upper and lower bounds for boundary values of Neumann
eigenfunctions and tight inclusion of eigenvalues},
\href{https://doi.org/10.1215/00127094-2018-0031}{Duke Math. J.
\textbf{167} (2018), 3059--3114}.
\href{https://arxiv.org/abs/1512.04165v2}{arXiv:1512.04165v2}.

\bibitem{Bernstein}
S.~Bernstein,
\emph{Sur une classe d'\'equations fonctionnelles aux d\'eriv\'ees partielles},
\href{https://www.mathnet.ru/eng/im3874}{Izv. Akad. Nauk SSSR Ser. Mat.
\textbf{4} (1940), 17--26} (Russian, with a French summary).

\bibitem{Fackler}
S.~Fackler,
\href{https://www.uni-ulm.de/fileadmin/website_uni_ulm/mawi.inst.020/fackler/SS15/qm/lnotes_mathematical_found_qm_temp.pdf}
{\emph{Mathematical Foundations of Quantum Mechanics}},
lecture notes, Ulm University, 17 July 2015.

\bibitem{GGs}
M.~Ghisi and M.~Gobbino,
\emph{Hyperbolic-parabolic singular perturbation for Kirchhoff
equations with weak dissipation},
\href{https://rendiconti.dmi.units.it/volumi/42s/040.pdf}{Rend.
Istit. Mat. Univ. Trieste \textbf{42} Suppl. (2010), 67--88}.
\href{https://arxiv.org/abs/0912.3694v1}{arXiv:0912.3694v1}.

\bibitem{GG}
M.~Ghisi and M.~Gobbino,
\emph{Kirchhoff equations from quasi-analytic to spectral-gap data},
\href{https://doi.org/10.1112/blms/bdq109}{Bull. Lond. Math. Soc.
\textbf{43} (2011), 374--385}.
\href{https://arxiv.org/abs/1003.5995v1}{arXiv:1003.5995v1}.

\bibitem{GG16}
M.~Ghisi and M.~Gobbino,
\emph{Kirchhoff equations with strong damping},
\href{https://doi.org/10.1007/s00028-015-0308-0}{J. Evol. Equ.
\textbf{16} (2016), 441--482}.
\href{https://arxiv.org/abs/1408.3908v1}{arXiv:1408.3908v1}.

\bibitem{GGforce}
M.~Ghisi and M.~Gobbino,
\emph{A road map to the blow-up for a Kirchhoff equation with external force},
\href{https://doi.org/10.1088/1361-6544/ad0e1c}{Nonlinearity
\textbf{37} (2024), 015012}.
We use the journal version of (2.9)--(2.10).

\bibitem{GGagain}
M.~Ghisi and M.~Gobbino,
\emph{Almost global existence for Kirchhoff equations around global solutions},
\href{https://doi.org/10.1137/23M1556393}{SIAM J. Math. Anal.
\textbf{56} (2024), 1936--1958}.
\href{https://arxiv.org/abs/2302.09873v1}{arXiv:2302.09873v1}.

\bibitem{GGgap}
M.~Ghisi and M.~Gobbino,
\emph{Global solutions to the Kirchhoff equation with spectral gap data in
the energy space},
\href{https://doi.org/10.1007/s00030-024-00933-8}{NoDEA Nonlinear
Differential Equations Appl. \textbf{31} (2024), Paper No.~48}.

\bibitem{GGbilliards}
M.~Ghisi and M.~Gobbino,
\emph{Billiards, refraction, and blow-up for Kirchhoff equations},
\href{https://arxiv.org/abs/2609.14502v1}{arXiv:2609.14502v1} (2026).

\bibitem{Grubb}
G.~Grubb,
\emph{Regularity of spectral fractional Dirichlet and Neumann problems},
\href{https://doi.org/10.1002/mana.201500041}{Math. Nachr.
\textbf{289} (2016), 831--844}.
\href{https://arxiv.org/abs/1412.3744v4}{arXiv:1412.3744v4}.

\bibitem{Hirosawa}
F.~Hirosawa,
\emph{A class of non-analytic functions for the global solvability of
Kirchhoff equation},
\href{https://arxiv.org/abs/1409.0623v1}{arXiv:1409.0623v1} (2014).

\bibitem{HS}
I.~Holopainen and T.~Sahlsten,
\href{https://www.mv.helsinki.fi/home/iholopai/RiemannGeo.pdf}
{\emph{Riemannian geometry}}, lecture notes, University of Helsinki, 2023.

\bibitem{K}
G.~Kirchhoff,
\href{https://archive.org/details/VorlesungenUberMathematischePhysik/page/n453/mode/1up}
{\emph{Vorlesungen \"uber mathematische Physik. Mechanik}},
3rd ed., B.~G.~Teubner, Leipzig, 1883, pp.~444--445.

\bibitem{LY}
Y.~Li and Z.~Yang,
\emph{Optimal attractors of the Kirchhoff wave model with structural
nonlinear damping},
\href{https://doi.org/10.1016/j.jde.2019.11.084}{J. Differential
Equations \textbf{268} (2020), 7741--7773}.

\bibitem{LX}
J.~Liu and D.~Xiang,
\emph{Almost global solutions of the Kirchhoff equation},
\href{https://doi.org/10.1016/j.matpur.2026.103977}{J. Math. Pures Appl.
\textbf{216} (2026), 103977}.
\href{https://arxiv.org/abs/2505.01248v1}{arXiv:2505.01248v1}.

\bibitem{M10}
R.~Manfrin,
\emph{On the global solvability of the Cauchy problem for damped
Kirchhoff equations},
\href{https://doi.org/10.36045/bbms/1284570730}{Bull. Belg. Math.
Soc. Simon Stevin \textbf{17} (2010), 411--440}.

\bibitem{MN}
T.~Matsuyama and L.~Neyt,
\emph{A lower bound for the life span of solutions to the Kirchhoff
equation with Gevrey data},
\href{https://arxiv.org/abs/2201.02814v1}{arXiv:2201.02814v1} (2022).

\bibitem{MNwithdrawn}
T.~Matsuyama and L.~Neyt,
\emph{The global solvability of the Kirchhoff equation with Sobolev data},
\href{https://arxiv.org/abs/2207.02076v3}{arXiv:2207.02076v3},
withdrawn 5 September 2022.

\bibitem{MRshort}
T.~Matsuyama and M.~Ruzhansky,
\emph{Almost global well-posedness of Kirchhoff equation with Gevrey data},
\href{https://doi.org/10.1016/j.crma.2017.04.001}{C. R. Math. Acad. Sci.
Paris \textbf{355} (2017), 522--525}.

\bibitem{MR}
T.~Matsuyama and M.~Ruzhansky,
\emph{On the Gevrey well-posedness of the Kirchhoff equation},
\href{https://doi.org/10.1007/s11854-019-0017-7}{J. Anal. Math.
\textbf{137} (2019), 449--468}.
The revised preprint
\href{https://arxiv.org/abs/1508.05305v3}{arXiv:1508.05305v3}
(21 October 2015) supersedes the
\href{https://arxiv.org/abs/1508.05305v2}{withdrawal notice in v2}
(29 August 2015).

\bibitem{MM}
L.~A.~Medeiros and M.~Milla Miranda,
\emph{On a nonlinear wave equation with damping},
\href{https://doi.org/10.5209/rev_REMA.1990.v3.n2.18030}{Rev.
Mat. Univ. Complut. Madrid \textbf{3} (1990), 213--231}.

\bibitem{N}
K.~Nishihara,
\emph{On a global solution of some quasilinear hyperbolic equation},
\href{https://doi.org/10.3836/tjm/1270151737}{Tokyo J. Math.
\textbf{7} (1984), 437--459}.

\bibitem{N89}
K.~Nishihara,
\emph{Global existence and asymptotic behaviour of the solution of
some quasilinear hyperbolic equation with linear damping},
\href{https://doi.org/10.24546/0100499587}{Funkcial. Ekvac.
\textbf{32} (1989), 343--355}.

\bibitem{Panizzi}
S.~Panizzi,
\emph{Spectral gap solutions of the dissipative Kirchhoff equation},
\href{https://doi.org/10.1142/S025295990400007X}{Chin. Ann. Math.
Ser. B \textbf{25} (2004), 73--86}.

\bibitem{Pohozaev}
S.~I.~Poho\v{z}aev,
\emph{On a class of quasilinear hyperbolic equations},
\href{https://doi.org/10.1070/SM1975v025n01ABEH002203}{Math. USSR-Sb.
\textbf{25} (1975), 145--158}.

\bibitem{R}
W.~Rudin, \emph{Real and Complex Analysis},
3rd ed., McGraw--Hill, 1987, pp.~377--380.

\bibitem{Salo}
M.~Salo,
\href{https://users.jyu.fi/~salomi/teaching/aom2022/Topics_geometry_lectures.pdf}
{\emph{Topics in differential geometry -- Analysis on manifolds}},
lecture notes, University of Jyv\"askyl\"a, 2022.

\bibitem{X}
J.~Xu,
\emph{Finite-time blow-up for the unforced classical Kirchhoff string},
\href{https://hexagonmath.org/pdf/2612.07938v1}{Hexagon 2612.07938v1}
(25 December 2026).
\href{https://github.com/x-jn/kirchhoff-blowup/tree/4b330a2d82b80b1d2d35148af923ff28271aed96}
{Paper, interval certificates and Lean sources at
\texttt{x-jn/kirchhoff-blowup@4b330a2d82b8}}.

\bibitem{Xv2}
J.~Xu,
\emph{Finite-time blow-up for the unforced classical Kirchhoff equation
on smooth bounded domains},
\href{https://hexagonmath.org/pdf/2612.07938v2}{Hexagon 2612.07938v2}
(26 December 2026).
\href{https://github.com/x-jn/kirchhoff-blowup/tree/78f1f4e147152ae08450b23452da69b071dfae82}
{Paper and Lean sources at \texttt{x-jn/kirchhoff-blowup@78f1f4e14715}}.

\bibitem{X2}
J.~Xu,
\emph{Gevrey data and finite-time blow-up for the unforced classical
Kirchhoff string},
\href{https://hexagonmath.org/pdf/2612.08078v1}{Hexagon 2612.08078v1}
(26 December 2026).
\href{https://github.com/x-jn/kirchhoff-gevrey/tree/ce2beb3e420baa4b9fc26f1520cacfe27ef0c743}
{Paper and Lean sources at \texttt{x-jn/kirchhoff-gevrey@ce2beb3e420b}}.

\bibitem{XR}
J.~Xu,
\emph{Optimal blow-up rates and spectral regularity for the classical
Kirchhoff string},
\href{https://hexagonmath.org/pdf/2612.08138v1}{Hexagon 2612.08138v1}
(26 December 2026).
\href{https://github.com/x-jn/kirchhoff-sharp-rates/tree/975eb03a286ab8f9da112fa3f8f11676f4ff1ddd}
{Paper and Lean sources at \texttt{x-jn/kirchhoff-sharp-rates@975eb03a286a}}.

\bibitem{ZY}
C.~Zhou and Z.~Yang,
\emph{Dynamics of the Kirchhoff-type wave equations with degenerate
energy fractional damping},
\href{https://doi.org/10.1007/s00245-025-10332-9}{Appl. Math. Optim.
\textbf{92} (2025), Paper No.~54}.
\end{thebibliography}
\end{document}